\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem,needspace}
\usepackage{tikz-cd,indentfirst}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}

\makeatletter
\AddToHook{begindocument/end}{%
  \NewCommandCopy\PaperLabel\label
  \NewCommandCopy\PaperDisplayLabel\ltx@label
  \NewCommandCopy\PaperRef\ref
  \NewCommandCopy\PaperCite\cite
  \NewCommandCopy\PaperBibitem\bibitem
  \NewCommandCopy\PaperBibliography\thebibliography
}
\NewDocumentCommand{\StartPaper}{m}{%
  \setcounter{section}{0}%
  \setcounter{subsection}{0}%
  \setcounter{equation}{0}%
  \setcounter{table}{0}%
  \setcounter{figure}{0}%
  \def\theHtable{#1.\arabic{table}}%
  \def\theHfigure{#1.\arabic{figure}}%
  \def\label##1{\PaperLabel{#1:##1}}%
  \def\ltx@label##1{\PaperDisplayLabel{#1:##1}}%
  \NewDocumentCommand{\PaperScopedRef}{s m}{%
    \IfBooleanTF{##1}{\PaperRef*{#1:##2}}{\PaperRef{#1:##2}}}%
  \let\ref\PaperScopedRef
  \NewDocumentCommand{\PaperScopedCite}{o m}{%
    \let\PaperKeys\@empty
    \@for\PaperKey:=##2\do{%
      \ifx\PaperKeys\@empty
        \edef\PaperKeys{#1:\PaperKey}%
      \else
        \edef\PaperKeys{\PaperKeys,#1:\PaperKey}%
      \fi}%
    \IfNoValueTF{##1}
      {\edef\PaperCall{\noexpand\PaperCite{\PaperKeys}}}
      {\edef\PaperCall{\noexpand\PaperCite[\unexpanded{##1}]{\PaperKeys}}}%
    \PaperCall}%
  \let\cite\PaperScopedCite
  \NewDocumentCommand{\PaperScopedBibitem}{o m}{%
    \IfNoValueTF{##1}{\PaperBibitem{#1:##2}}{\PaperBibitem[##1]{#1:##2}}}%
  \let\bibitem\PaperScopedBibitem
  \renewcommand{\thebibliography}[1]{%
    \PaperBibliography{##1}%
    \phantomsection
    \addcontentsline{toc}{section}{\refname}}%
}
\makeatother

\theoremstyle{plain}
\newtheorem{ringeltheorem}{Theorem}[section]
\newtheorem{ringelproposition}[ringeltheorem]{Proposition}
\newtheorem{ringellemma}[ringeltheorem]{Lemma}
\newtheorem{ringelcorollary}[ringeltheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ringeldefinition}[ringeltheorem]{Definition}
\newtheorem{ringelremark}[ringeltheorem]{Remark}
\DeclareMathOperator{\ringelEnd}{End}
\DeclareMathOperator{\ringelHom}{Hom}
\DeclareMathOperator{\ringelExt}{Ext}
\DeclareMathOperator{\ringelMat}{Mat}
\DeclareMathOperator{\ringelGL}{GL}
\DeclareMathOperator{\ringelRep}{Rep}
\DeclareMathOperator{\ringelcoker}{coker}
\DeclareMathOperator{\ringelim}{im}
\DeclareMathOperator{\ringelsupp}{supp}
\DeclareMathOperator{\ringelPic}{Pic}
\DeclareMathOperator{\ringelrank}{rank}
\DeclareMathOperator{\ringelCore}{Core}
\DeclareMathOperator{\ringelHull}{Hull}
\DeclareMathOperator{\ringelmodu}{mod}
\theoremstyle{plain}
\newtheorem{fahrtheorem}{Theorem}[section]
\newtheorem{fahrlemma}[fahrtheorem]{Lemma}
\newtheorem{fahrproposition}[fahrtheorem]{Proposition}
\newtheorem{fahrcorollary}[fahrtheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{fahrdefinition}[fahrtheorem]{Definition}
\theoremstyle{remark}
\newtheorem{fahrremark}[fahrtheorem]{Remark}
\theoremstyle{plain}
\newtheorem{chenmaxtheorem}{Theorem}[section]
\newtheorem{chenmaxlemma}[chenmaxtheorem]{Lemma}
\newtheorem{chenmaxproposition}[chenmaxtheorem]{Proposition}
\newtheorem{chenmaxcorollary}[chenmaxtheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{chenmaxdefinition}[chenmaxtheorem]{Definition}
\newtheorem{chenmaxquestion}[chenmaxtheorem]{Question}
\newtheorem{chenmaxexample}[chenmaxtheorem]{Example}
\theoremstyle{remark}
\newtheorem{chenmaxremark}[chenmaxtheorem]{Remark}
\DeclareMathOperator{\chenmaxHom}{Hom}
\DeclareMathOperator{\chenmaxEnd}{End}
\DeclareMathOperator{\chenmaxim}{im}
\DeclareMathOperator{\chenmaxid}{id}
\DeclareMathOperator{\chenmaxrad}{rad}
\DeclareMathOperator{\chenmaxsupp}{supp}
\theoremstyle{plain}
\newtheorem{chenfactheorem}{Theorem}[section]
\newtheorem{chenfaclemma}[chenfactheorem]{Lemma}
\newtheorem{chenfacproposition}[chenfactheorem]{Proposition}
\newtheorem{chenfaccorollary}[chenfactheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{chenfacdefinition}[chenfactheorem]{Definition}
\theoremstyle{remark}
\newtheorem{chenfacremark}[chenfactheorem]{Remark}
\DeclareMathOperator{\chenfacHom}{Hom}
\DeclareMathOperator{\chenfacEnd}{End}
\DeclareMathOperator{\chenfacsoc}{soc}
\DeclareMathOperator{\chenfacrad}{rad}
\DeclareMathOperator{\chenfacim}{im}
\DeclareMathOperator{\chenfacDer}{Der}
\DeclareMathOperator{\chenfacInn}{Inn}
\DeclareMathOperator{\chenfacdiag}{diag}
\DeclareMathOperator{\chenfacad}{ad}
\theoremstyle{plain}
\newtheorem{drozdtheorem}{Theorem}[section]
\newtheorem{drozdlemma}[drozdtheorem]{Lemma}
\newtheorem{drozdproposition}[drozdtheorem]{Proposition}
\DeclareMathOperator{\drozdNat}{Nat}
\DeclareMathOperator{\drozdEnd}{End}
\DeclareMathOperator{\drozdim}{im}
\DeclareMathOperator{\drozdrank}{rank}
\DeclareMathOperator{\drozdid}{id}

\title{Counterexamples to six assertions in algebra and representation theory}
\author{Qiyue Tang}
\date{December 6, 2026}
\hypersetup{pdftitle={Counterexamples to six assertions in algebra and representation theory},pdfauthor={Qiyue Tang}}
\begin{document}
\maketitle
\begin{abstract}
We disprove Ringel's brick-tame dichotomy (2009) over algebraically closed fields of characteristic zero and Fahr's two conjectures on Fibonacci Gabriel--Roiter measures (2008). We give negative answers to Chen's questions on Gabriel--Roiter maximality and on factors over representation-directed algebras with commutativity relations (2006). We disprove local--global uniqueness for integral polynomial functors of degree four, confirming Drozd's expectation (2002).
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textbf{Mathematics Subject Classification (2020).}
Primary 16G20, 16G60. Secondary 16G70, 18A25.
\par\textbf{Keywords.} Brick-tame algebras, Gabriel--Roiter measures, almost split sequences, polynomial functors, local--global principle.}
\endgroup
\tableofcontents
\clearpage\part{Ringel's brick-tame dichotomy (2009)}
\begingroup
\StartPaper{ringel}
\let\theorem\ringeltheorem
\let\endtheorem\endringeltheorem
\let\proposition\ringelproposition
\let\endproposition\endringelproposition
\let\lemma\ringellemma
\let\endlemma\endringellemma
\let\corollary\ringelcorollary
\let\endcorollary\endringelcorollary
\let\definition\ringeldefinition
\let\enddefinition\endringeldefinition
\let\remark\ringelremark
\let\endremark\endringelremark
\let\End\ringelEnd
\let\Hom\ringelHom
\let\Ext\ringelExt
\let\Mat\ringelMat
\let\GL\ringelGL
\let\Rep\ringelRep
\let\coker\ringelcoker
\let\im\ringelim
\let\supp\ringelsupp
\let\Pic\ringelPic
\let\rank\ringelrank
\let\Core\ringelCore
\let\Hull\ringelHull
\let\modu\ringelmodu
\newcommand{\kk}{k}
\newcommand{\PP}{\mathbb P}
\renewcommand{\AA}{\mathbb A}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Kron}{\mathcal K}
\newcommand{\LL}{\mathcal L}
% BEGIN ORIGINAL BODY ringel
\section{Introduction}\label{sec:introduction}

Throughout the paper, $k$ is an algebraically closed field of characteristic zero. Algebras are associative, unital and finite-dimensional, and $\modu B$ denotes the category of finite-dimensional left modules over an algebra $B$. A nonzero module $M$ is a \emph{brick} if $\End_B(M)=k$. Bricks are also called Schur representations. Unsubscripted $\Hom$ denotes $k$-linear maps.

Drozd's tame--wild theorem separates finite-dimensional algebras according to the classification of their indecomposable modules \cite{Drozd80}. Restricting to bricks gives a different classification problem. Bodnarchuk and Drozd constructed classes of wild matrix problems whose bricks admit rational one-parameter descriptions, and formulated brick-tameness in this setting \cite{BD10}. Their 2009 preprint records a conjecture of Ringel asserting a dichotomy between brick-tameness and the existence of fully faithful exact embeddings of arbitrary module categories. Chindris, Kinser and Weyman subsequently stated its finite-dimensional algebra version as Conjecture~33(i) of \cite{CKW12v1}, using the term Schur-representation-tame.

We recall the definitions used here. For a basic algebra $B$ and a dimension vector $\mathbf d$, let $\Rep(B,\mathbf d)$ be its affine variety of representations on fixed vertex spaces. An \emph{algebraic family} over a variety $T$ is a morphism $T\to\Rep(B,\mathbf d)$. A \emph{rational family} is a morphism from a nonempty open subset of $\AA^1_k$ to this variety. Equivalently, its matrices have entries in $k[t,f(t)^{-1}]$ for some nonzero polynomial $f$. A rational family of bricks has brick fibres with distinct isomorphism classes. The algebra $B$ is \emph{brick-tame} if, for each $\mathbf d$, finitely many such families and finitely many individual modules cover the bricks of dimension vector $\mathbf d$ up to isomorphism. This is the rational-family convention of \cite[Definition~3.3]{BD10}. The algebra $B$ is \emph{strictly wild} if, for every finite-dimensional $k$-algebra $C$, there is a fully faithful exact $k$-linear functor
\[
 \modu C\longrightarrow\modu B.
\]
The conjecture in \cite[Conjecture~33(i)]{CKW12v1} asserts that every $B$ is brick-tame or strictly wild.

Br\"ustle, de la Pe\~na and Skowro\'nski proved that every wild strongly simply connected algebra is strictly wild \cite[Corollary~3]{BPS11}. Since tame algebras are brick-tame, their theorem establishes the proposed dichotomy for strongly simply connected algebras, as observed in \cite[Example~34]{CKW12v1}.

Ringel's examples in \cite{Ringel13} illustrate the distinction between ordinary wildness and the behaviour of bricks: one example is wild and has only finitely many bricks, while another is strictly wild and has no wild tilted factor algebra. Carroll and Chindris studied Schur-tame algebras through their representation varieties and moduli spaces \cite{CC15}. In particular, the semistable moduli space associated with a stable irreducible component is a point or a rational projective curve. Mousavand and Paquette's work on generic bricks of biserial algebras records the general brick-tame/strictly-wild converse as an open conjecture \cite[Section~4.3]{MP25}. Their survey \cite[Definition~7.6]{MPsurvey25} continues to express brick-tameness by polynomial one-parameter families.

The example below has finitely many algebraic curve families of bricks in each dimension, and one of these families has elliptic parameters. The curve bound excludes strict wildness. The elliptic parameters obstruct rational-family coverage.

Define the following linear map, with integer coefficients:
\begin{equation}\label{eq:theta}
 \Theta:\Mat_2(k)\longrightarrow\Mat_2(k),\qquad
 \Theta\begin{pmatrix}a&b\\c&d\end{pmatrix}
 =\begin{pmatrix}a-2c+2d&b-c+2d\\c-b&c\end{pmatrix}.
\end{equation}
Section~\ref{sec:algebra} constructs from $\Theta$ a nine-dimensional local algebra $\Lambda$ and a six-dimensional $\Lambda$-module $P$. Our example is the one-point extension
\begin{equation}\label{eq:main-algebra}
 A=\begin{pmatrix}\Lambda&P\\0&k\end{pmatrix}.
\end{equation}
The same construction over $\mathbb Q$ defines an algebra $A_{\mathbb Q}$, and $A=A_{\mathbb Q}\otimes_{\mathbb Q}k$.

\begin{theorem}\label{thm:main}
The algebra $A_{\mathbb Q}$ has dimension $16$. For every algebraically closed field $k$ of characteristic zero, the algebra $A=A_{\mathbb Q}\otimes_{\mathbb Q}k$ has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each dimension vector, its bricks are covered up to isomorphism by finitely many algebraic families over curves and finitely many individual modules.
\item A nonempty open subset of the smooth projective curve with affine equation
\[
 E:\quad Y^2=X^3-2X
\]
parametrizes pairwise nonisomorphic bricks of dimension vector $(2,6)$, where the source vertex is listed first. Each rational family of $A$-modules contains only finitely many isomorphism classes from this elliptic family.
\item The algebra $A$ is neither brick-tame nor strictly wild.
\end{enumerate}
\end{theorem}

One-point extensions admit a description by module maps and their stabilizers. Recent work of Wang develops this description for bricks supported at both vertices and studies brick-finiteness under a finiteness condition on the extension module \cite{Wang26}. In our example, locality of $\Lambda$ forces every brick supported at both vertices to be generated by the new source. Its endomorphisms can therefore be computed on the source space. The resulting kernel problem involves two Kronecker pencils and the tensor $\Theta$. Geometric squares and elliptic data also occur in the study of noncommutative quadrics \cite{BR20}; the tensor in \eqref{eq:theta} supplies the specific correspondence needed here.

The two degree-two maps on $E$ are defined by the divisors $2O$ and $O+Q_0$, where $O$ is the point at infinity and $Q_0=(2,2)$. Their deck involutions compose to translation by a point of infinite order. The determinantal presentation of $\OO_E(O+T_0)$, where $T_0=(0,0)$, defines an exact endofunctor of the Kronecker category. This functor preserves every Kronecker slope. After separating the boundary Kronecker cases, source endomorphisms reduce a brick to a two-level coefficient flag with a single slope. The nonregular slopes reduce to the ordinary Kronecker problem. At the regular slope, the spectral supports are paths on the elliptic correspondence. Unramified paths yield interval representations; ramified paths reduce to finite Dynkin algebras whose brick-finiteness follows from \cite{GLS20,DIJ19}.

The proof of non-brick-tameness uses an explicit graph construction. Two subspaces of its kernel recover the elliptic parameter from the module. The proof of non-strict-wildness uses the two-parameter brick family of the three-arrow Kronecker algebra and an orbit-dimension argument.

\section{The algebra and its source-generated bricks}\label{sec:algebra}

Let $L_0,H,V$ be two-dimensional vector spaces with fixed bases, and set
\[
 P=L_0\oplus H\oplus V.
\]
We use these bases to interpret matrices as maps between the three summands. For $B,D\in\Mat_2(k)$ put
\begin{equation}\label{eq:local-generators}
 j_B=\begin{pmatrix}0&B&0\\0&0&\Theta(B)\\0&0&0\end{pmatrix},
 \qquad
 c_D=\begin{pmatrix}0&0&D\\0&0&0\\0&0&0\end{pmatrix}
 \quad\text{in }\End_k(P),
\end{equation}
and define
\begin{equation}\label{eq:lambda}
 \Lambda=k\id_P+\{j_B:B\in\Mat_2(k)\}
                  +\{c_D:D\in\Mat_2(k)\}.
\end{equation}
The coefficient matrix of $\Theta$, in row-major order, is
\[
 \begin{pmatrix}
 1&0&-2&2\\0&1&-1&2\\0&-1&1&0\\0&0&1&0
 \end{pmatrix},
 \qquad \det\Theta=-2.
\]
In particular, $\Theta$ is invertible. Matrix multiplication gives
\begin{equation}\label{eq:local-products}
 j_Bj_{B'}=c_{B\Theta(B')},\qquad
 j_Bc_D=c_Dj_B=c_Dc_{D'}=0.
\end{equation}
Thus \eqref{eq:lambda} is an algebra of dimension $1+4+4=9$. Its radical is
\[
 J=\{j_B\}+\{c_D\},\qquad J^3=0,
 \qquad J^2=\{c_D:D\in\Mat_2(k)\}.
\]
For the last equality, choose $B'$ with $\Theta(B')=1_2$ in \eqref{eq:local-products}. Since $J$ is nilpotent and $\Lambda/J=k$, the algebra $\Lambda$ is local. We regard $P$ as its six-dimensional left module through the displayed matrices.

Let $A$ be \eqref{eq:main-algebra}, with multiplication determined by this left action on $P$ and the scalar right action of $k$. It has dimension $9+6+1=16$. The ideal
\[
 \begin{pmatrix}J&P\\0&0\end{pmatrix}
\]
has fourth power zero and quotient $k\times k$. It is therefore
$\operatorname{rad}A$, so $A$ is basic with two simple modules.
All the displayed structure constants lie in $\mathbb Q$.

An $A$-module is a triple $(X,R,\varphi)$, where $X\in\modu\Lambda$, $R$ is a finite-dimensional vector space, and
\[
 \varphi:P\otimes_k R\longrightarrow X
\]
is $\Lambda$-linear. A morphism $(X,R,\varphi)\to(X',R',\varphi')$ is a pair $(f,g)$ satisfying
\[
 f\varphi=\varphi'(1_P\otimes g),
 \qquad f\in\Hom_\Lambda(X,X'),\quad g\in\Hom_k(R,R').
\]
Write $E_*=(P,k,\id_P)$ for the projective module at the new source. For a $\Lambda$-submodule $U\subset P\otimes R$, set
\begin{equation}\label{eq:module-U}
 M_U=\bigl((P\otimes R)/U,\ R,\ \text{quotient map}\bigr).
\end{equation}
Its dimension vector, in source--old order, is $(\dim R,6\dim R-\dim U)$.

\begin{lemma}\label{lem:source-generated}
Every brick of $A$ supported at both vertices has surjective $\varphi$, and hence is some $M_U$. Every brick is either a module of this form or one of the two simple modules. For every $U$,
\begin{equation}\label{eq:source-end}
 \End_A(M_U)
 \simeq\{g\in\End_k(R):(1_P\otimes g)U\subset U\}.
\end{equation}
Moreover, $M_U\simeq M_{U'}$ if and only if a source isomorphism $g:R\to R'$ satisfies $(1_P\otimes g)U=U'$.
\end{lemma}
\begin{proof}
Let $S_\Lambda$ denote the unique simple $\Lambda$-module. Every nonzero finite-dimensional $\Lambda$-module has a quotient isomorphic to $S_\Lambda$ and a submodule isomorphic to $S_\Lambda$.

Suppose $X,R\ne0$ and $Y=\im\varphi\ne X$. Choose a surjection $X/Y\to S_\Lambda$ and an injection $S_\Lambda\to X$. Their composite with $X\to X/Y$ is a nonzero map $f:X\to X$ satisfying $f\varphi=0$. Then $(f,0)$ is a nonzero endomorphism of the triple. Its source component is zero, so it is not a scalar endomorphism. This excludes a brick unless $\varphi$ is surjective.

If $R=0$ and $\dim X>1$, the composite of a simple quotient of $X$ with a simple submodule of $X$ has rank one and is a nonscalar endomorphism. Thus the only pure old-vertex brick is $S_\Lambda$. If $X=0$, the brick condition is $\End_k(R)=k$, so $\dim R=1$.

For surjective $\varphi$, an endomorphism is uniquely determined by $g$, because its map on $X$ must be the map induced by $1_P\otimes g$. This induced map exists exactly when $g$ preserves the kernel $U$, proving \eqref{eq:source-end}. The same argument for an isomorphism and its inverse proves the final assertion.
\end{proof}

\section{The elliptic curve and the Kronecker transform}\label{sec:geometry}

Let $\Kron$ be the category of representations of the quiver with two
arrows from the first vertex to the second. We write a nonzero object as
$v=(v_1,v_2):T\rightrightarrows C$ and put
$\mu(v)=\dim C/\dim T$, with value $\infty$ when $T=0$ and $C\ne0$.
Let $1_n$ denote the identity matrix of order $n$. For $n\ge0$, let
\[
 P_n=\left(\begin{pmatrix}1_n\\0\end{pmatrix},
              \begin{pmatrix}0\\1_n\end{pmatrix}\right),\qquad
 I_n=\left(\begin{pmatrix}1_n&0\end{pmatrix},
              \begin{pmatrix}0&1_n\end{pmatrix}\right).
\]
Their dimension vectors are $(n,n+1)$ and $(n+1,n)$. For $\ell\ge1$,
write $R_\ell(\zeta)=(1_\ell,J_\ell(\zeta))$ when $\zeta\in k$, and
$R_\ell(\infty)=(J_\ell(0),1_\ell)$, where $J_\ell(\zeta)$ is a
Jordan block. Direct sums of the $R_\ell(\zeta)$ are called
\emph{regular representations}. A nonzero object has a \emph{single slope} if all its nonzero
indecomposable summands have the same slope.

\begin{lemma}\label{lem:kron-facts}
The indecomposable objects of $\Kron$ are $P_n,I_n$ and
$R_\ell(\zeta)$. Their Hom dimensions are
\[
\begin{array}{c|ccc}
\dim\Hom_\Kron(-,-)&P_m&I_m&R_\ell(\zeta)\\\hline
P_n&\max\{m-n+1,0\}&n+m&\ell\\
I_n&0&\max\{n-m+1,0\}&0\\
R_r(\xi)&0&r&\delta_{\xi\zeta}\min\{r,\ell\}.
\end{array}
\]
Here $\delta_{\xi\zeta}$ is $1$ when $\xi=\zeta$ and $0$ otherwise.
For objects of single slopes, Hom vanishes from the smaller slope
to the larger slope.
For nonzero objects $K,K'$ of single slopes with
$0<\mu(K')<\mu(K)<\infty$, write
$\dim K=(r,s)$ and $\dim K'=(r',s')$. Then
\[
 \Ext^1_\Kron(K,K')=0,\qquad
 \dim\Hom_\Kron(K,K')
 =rr'+ss'-2rs'>0.
\]
The bricks of $\Kron$ are $P_n,I_n$ and $R_1(\zeta)$.
\end{lemma}

\begin{proof}
We use the Kronecker normal form, as in \cite{ASS06}.
Here are the Hom computations. Realize $P_n$ as
\[
 k[z]_{\le n-1}\rightrightarrows k[z]_{\le n},
 \qquad f\longmapsto f,\quad f\longmapsto zf,
\]
where the first space is zero for $n=0$. A morphism
$P_n\to P_m$ is multiplication by a polynomial of degree at most
$m-n$: the two arrow equations successively force the images of
$1,z,\ldots,z^n$ to be $h,zh,\ldots,z^nh$. If $n=0$, its target
map is determined freely by $h\in k[z]_{\le m}$. This gives
$\max\{m-n+1,0\}$ in all cases. Transposition, with interchange
of vertices, gives the $I_n$--$I_m$ formula.

For a morphism $P_n\to I_m$, write its source matrix as
$A\in\Mat_{m+1,n}(k)$ and its target matrix as
$B\in\Mat_{m,n+1}(k)$. The equations give
\[
 B_{ij}=A_{ij},\qquad B_{i,j+1}=A_{i+1,j}
 \quad(1\le i\le m,\ 1\le j\le n).
\]
Thus $A_{i,j+1}=A_{i+1,j}$; its $m+n$ anti-diagonals are free,
and they determine $B$. When $n=0$ or $m=0$, the surviving
vertex map has respectively $m$ or $n$ free entries.
For a morphism $I_n\to P_m$, the second projection of $I_n$
kills its first source basis vector. Since the second arrow of
$P_m$ is injective, its source image is zero; the first arrow
then kills the first target image. Repeating with the successive
source basis vectors makes both maps zero. If $m=0$, the
surjectivity of the first projection gives the same conclusion.

For $P_n\to R_\ell(\zeta)$ with $\zeta\in k$, let
$b_0,\ldots,b_n$ be the columns of the target map. The first
arrow identifies the source columns with $b_0,\ldots,b_{n-1}$,
and the second gives $b_{j+1}=J_\ell(\zeta)b_j$. Hence $b_0$
is the only free vector, giving dimension $\ell$.
At $\zeta=\infty$ the recursion is
$b_j=J_\ell(0)b_{j+1}$ and $b_n$ is free.
In the reverse direction $R_\ell(\zeta)\to P_n$, the two
shift equations force the last row of the source map to be zero,
then the preceding rows successively to be zero; both maps vanish.
At infinity the same argument starts with the first row.
Duality gives the entries involving $I_m$ and regular blocks.

Between two finite regular blocks the first arrow identifies the
two vertex maps. The second asks for
$J_\ell(\zeta)A=AJ_r(\xi)$. If $\xi\ne\zeta$, the difference
of the two nilpotent multiplication operators, plus the nonzero
scalar $\zeta-\xi$, is invertible, so $A=0$.
If $\xi=\zeta$, this is a $k[z]$-module map
$k[z]/(z^r)\to k[z]/(z^\ell)$, determined by the image of $1$
in the kernel of $z^r$; the dimension is $\min\{r,\ell\}$.
The same calculation applies to two infinity blocks. Between a
finite and an infinity block one obtains an equation
$A=N A J$, with $N$ nilpotent, or its transpose; iteration forces
$A=0$. This proves the table.

For $K=(v_1,v_2)$ and $K'=(w_1,w_2)$, the kernel and cokernel of
\[
 \Hom_k(k^r,k^{r'})\oplus\Hom_k(k^s,k^{s'})
 \longrightarrow\Hom_k(k^r,k^{s'})^2,
 \qquad (a,b)\longmapsto(bv_i-w_i a)_{i=1,2},
\]
are respectively $\Hom_\Kron(K,K')$ and $\Ext^1_\Kron(K,K')$.
For the cokernel description, choose splittings at the two
vertices of an extension. Its off-diagonal arrow blocks form
an arbitrary pair in the target space, and changing the
splittings adds the displayed image.
Thus their dimension difference is $rr'+ss'-2rs'$.
For each pair of distinct decreasing slopes in the stated positive
finite range, the table equals this positive expression. Additivity proves the assertion for direct
sums of one slope. Finally, $\End(P_n)=\End(I_n)=k$ and
$\dim\End(R_\ell(\zeta))=\ell$; a decomposable object has a
nonscalar projection endomorphism.
\end{proof}

We now use the fixed map $\Theta$ in \eqref{eq:theta}. Let $E$ be
the smooth projective curve with affine equation
\begin{equation}\label{eq:elliptic-curve}
 E:\quad Y^2=X^3-2X,
 \qquad O=\infty,\quad Q_0=(2,2),\quad T_0=(0,0).
\end{equation}
Products and powers of line bundles below mean tensor products and
tensor powers. Set
\[
 \LL_x=\OO_E(2O),\qquad \LL_y=\OO_E(O+Q_0),\qquad
 \LL=\OO_E(O+T_0),\qquad
 a=\LL\LL_x^{-1},\quad b=\LL_y\LL_x^{-1}.
\]

\begin{lemma}\label{lem:elliptic-data}
The point $Q_0$ has infinite order and $T_0$ is nonzero of order
two. Consequently
\begin{equation}\label{eq:linebundle-avoidance}
 ab^n\ne\OO_E,\qquad a^{-1}b^{n+1}\ne\OO_E
 \quad(n\ge0).
\end{equation}
The functions
\[
 \eta=\frac{Y+2}{X-2},\qquad \rho=\frac YX,
 \qquad \sigma=\eta-\rho
\]
have pole divisors $O+Q_0$, $O+T_0$, and $Q_0+T_0$, respectively.
The maps defined by $(1,X)$ and $(1,\eta)$ give a closed embedding
\[
 i:E\longrightarrow\PP^1_x\times\PP^1_y
\]
whose image has bidegree $(2,2)$. Their deck involutions are
$\iota_x(e)=-e$ and $\iota_y(e)=Q_0-e$.
Writing
\[
 \mathbf x=(1,X),\quad \mathbf y=(1,\eta)^{\mathsf T},
 \quad \mathbf p=(1,\rho),\quad
 \mathbf q=(1,\sigma)^{\mathsf T},
\]
we have, for every $B\in\Mat_2(k)$,
\begin{equation}\label{eq:scalar-tensor}
 \mathbf p\Theta(B)\mathbf y=\mathbf xB\mathbf q.
\end{equation}
At $2Q_0=(9/4,-21/8)$ the functions $(\eta,\rho,\sigma)$ have
values $(-5/2,-7/6,-4/3)$, so $1+\rho\sigma=23/9$.
\end{lemma}

\begin{proof}
The discriminant of \eqref{eq:elliptic-curve} is $512$. Thus $E$ is a
smooth plane cubic, of genus \mbox{$\tfrac{(3-1)(3-2)}{2}=1$}.
The tangent formula gives $2Q_0=(9/4,-21/8)$ and
\[
 X(2e)=\frac{(X(e)^2+2)^2}{4X(e)(X(e)^2-2)}.
\]
For a rational point with $m=v_2(X(e))<0$, where $v_2$ is the
$2$-adic valuation on $\QQ$, the numerator has valuation $4m$
and the denominator has valuation $2+3m$, so it is nonzero. Hence
$v_2(X(2e))=m-2$. Starting at $2Q_0$, the successive doubles have
valuations $-2,-4,-6,\ldots$ and are distinct. Thus $Q_0$ has
infinite order. The identity $\operatorname{div}(X)=2T_0-2O$
shows that $T_0$ is nonzero two-torsion. Under the isomorphism
$E\to\Pic^0(E)$, $e\mapsto\OO_E(e-O)$, the classes $a,b$
correspond to $T_0,Q_0$.
If $a=b^j$, then $b^{2j}=\OO_E$, forcing $j=0$ and then
$a=\OO_E$, a contradiction. This proves
\eqref{eq:linebundle-avoidance}. These relations among rational
points remain unchanged under an extension of characteristic-zero
fields.

The only apparent additional pole of $\eta$ is at $-Q_0$.
There it extends with value $-5/2$, by the tangent slope.
At $T_0$, the coordinate $Y$ is a uniformizer and
$X=-Y^2/2+\cdots$, so $\rho$ has a simple pole. At $O$, use
$t=-X/Y$. Then $\rho=-t^{-1}$ and
\[
 \sigma=\frac{2(X+Y)}{X(X-2)}=-2t+O(t^2).
\]
Thus the poles at $O$ cancel in $\sigma$; its poles at $Q_0,T_0$
are simple. This proves the stated pole divisors, and each pair
consisting of $1$ and the indicated function generates its line
bundle.

A fiber divisor of $(1,X)$ is linearly equivalent to $2O$, and
a fiber divisor of $(1,\eta)$ to $O+Q_0$. The group law therefore
gives the two deck involutions. Two distinct points identified by
both maps would satisfy $-e=Q_0-e$, which would give $Q_0=O$.
Simultaneous ramification would give $2e=O$ and $2e=Q_0$,
also impossible. The product map is injective on points and on
tangent spaces. It is proper with finite fibers, hence finite.
At every point one coordinate is a local parameter, so the map
from the completed local ring of the product onto that of $E$
is surjective. Surjectivity descends to the finite local-ring
map by faithful flatness of completion. The product map is
therefore a closed embedding.
Both projections have degree two, giving bidegree $(2,2)$.

Substitution in the curve equation gives
\[
 X=\eta\rho-\eta+\rho-2,
 \qquad X\sigma=2+2\eta.
\]
For $B=\left(\begin{smallmatrix}a_0&b_0\\c_0&d_0\end{smallmatrix}\right)$,
the left side of \eqref{eq:scalar-tensor} is
\[
 a_0+(\eta-\rho)b_0+
 (\eta\rho-\eta+\rho-2)c_0+(2+2\eta)d_0
 =a_0+\sigma b_0+Xc_0+X\sigma d_0.
\]
This is its right side. Evaluation at $2Q_0$ gives the last claim.
\end{proof}

For $v:T\rightrightarrows C$, write
$v(t)=e_1\otimes v_1(t)+e_2\otimes v_2(t)$, using the standard
basis $e_1,e_2$ of $k^2$. Define $G$ by
\begin{equation}\label{eq:transform-definition}
 G(v):k^2\otimes T\rightrightarrows k^2\otimes C,
 \qquad
 G_i(v)(e_j\otimes t)=(\Theta(E_{ij})\otimes\id_C)v(t),
\end{equation}
where $E_{ij}$ is a matrix unit. On morphisms, $G$ tensors each
vertex map with $\id_{k^2}$. It is exact since exactness in
$\Kron$ is vertexwise. If $p:k^2\otimes C\to S$,
$q:T\to k^2\otimes D$, and $x:D\rightrightarrows S$, then
\begin{equation}\label{eq:transform-intertwiner}
 p\Theta(B)v=xBq\quad\hbox{for all }B
 \quad\Longleftrightarrow\quad
 (\widehat q,p):G(v)\longrightarrow x,
\end{equation}
where $q=(q_1,q_2)^{\mathsf T}$ and
$\widehat q=(q_1\ q_2)$. Indeed, the equation at $B=E_{ij}$ is
$pG_i(v)(e_j\otimes t)=x_iq_j(t)$.

For $u=(u_1,u_2)$ and $y=(y_0,y_1)$, the symbol of $G$ is
\begin{align}
 B_\Theta(u,y)_{\alpha j}
 &=\sum_{i,\beta}u_i y_{\beta-1}
       \Theta(E_{ij})_{\alpha\beta},\notag\\
 B_\Theta(u,y)
 &=\begin{pmatrix}
 u_1y_0-u_2(2y_0+y_1)&u_1y_1+2u_2(y_0+y_1)\\
 u_2(y_0+y_1)&-u_1y_0
 \end{pmatrix}.\label{eq:symbol}
\end{align}
The output coordinate is the fixed rotation
$u=(x_2,-x_1)$ of the endpoint row $x=(x_1,x_2)$; in particular
$u=(X,-1)$ when $x=(1,X)$. Direct calculation gives
\begin{equation}\label{eq:determinant-curve}
 \det B_\Theta((X,-1),(1,\eta))
 =(X-2)\eta^2-4\eta-(X^2+2X+2).
\end{equation}
Putting $Y=\eta(X-2)-2$ yields
\[
 Y^2-X^3+2X
 =(X-2)\bigl((X-2)\eta^2-4\eta-(X^2+2X+2)\bigr).
\]
The bihomogeneous determinant vanishes on $i(E)$ and has the
same bidegree $(2,2)$ as this image. It is nonzero, so its divisor
is exactly $i(E)$.

\begin{lemma}\label{lem:determinantal-bundles}
On $\PP^1_x\times\PP^1_y$ there are exact sequences
\begin{align}
0\longrightarrow\OO(-1,-1)^2
 &\xrightarrow{B_\Theta}\OO^2
 \longrightarrow i_*\LL\longrightarrow0,
 \label{eq:determinantal-resolution}\\
0\longrightarrow\OO(-1,-1)^2
 &\xrightarrow{B_\Theta^{\mathsf T}}\OO^2
 \longrightarrow i_*\LL^{\mathrm t}\longrightarrow0,
 \label{eq:transpose-resolution}
\end{align}
where
$\LL^{\mathrm t}=\OO_E(Q_0+T_0)=\LL_x\LL_y\LL^{-1}$.
\end{lemma}

\begin{proof}
The matrix is invertible away from $i(E)$, so the first map is
injective. It has rank one at each point of $i(E)$: rank zero
would make all first derivatives of its determinant vanish,
contrary to smoothness. A unit entry permits local row and column
operations reducing it to $\operatorname{diag}(1,f)$, where $f$
is a local equation of $i(E)$. Its cokernel is consequently
$i_*M$ for a line bundle $M$ on $E$.
Equation \eqref{eq:scalar-tensor} gives
$\mathbf pB_\Theta((X,-1),(1,\eta))=0$. The generating row
$(1,\rho)$ therefore induces a surjection $M\to\LL$, which is
an isomorphism of line bundles. Similarly, direct substitution
gives
\[
 B_\Theta((X,-1),(1,\eta))
       \begin{pmatrix}1\\-\sigma/2\end{pmatrix}=0.
\]
The pair $(1,-\sigma/2)$ generates $\OO_E(Q_0+T_0)$, identifying
the transpose cokernel. Finally,
$2T_0\sim2O$ gives
$\OO_E(Q_0+T_0)=\LL_x\LL_y\LL^{-1}$.
\end{proof}

\begin{proposition}\label{prop:transform}
For every $n\ge0$,
\[
 G(P_n)\cong P_n\oplus P_n,
 \qquad G(I_n)\cong I_n\oplus I_n.
\]
The functor $G$ takes regular representations to regular
representations. Hence it preserves each Kronecker slope and
doubles every dimension vector.
\end{proposition}

\begin{proof}
Let $\pi_x:E\to\PP^1_x$ and $\pi_y:E\to\PP^1_y$ be the
projections. They are finite flat of degree two: over a local
discrete valuation ring their finite direct images are
torsion-free, hence free. Pushing
\eqref{eq:determinantal-resolution} and its $(0,-1)$ twist to
$\PP^1_x$ gives
\begin{equation}\label{eq:pushforward-initial}
 \pi_{x*}\LL=\OO^2,
 \qquad \pi_{x*}(\LL\LL_y^{-1})=\OO(-1)^2.
\end{equation}
Here $H^0(\PP^1,\OO(-1))=H^1(\PP^1,\OO(-1))=0$ and
$H^1(\PP^1,\OO(-2))=k$ give the two identifications.

We record the induced arrow maps. Write
$B_\Theta=y_0B_0(u)+y_1B_1(u)$. On the standard two-open cover
of $\PP^1_y$, a \v{C}ech representative
$e/(y_0y_1)$, $e\in k^2$, of $H^1(\OO(-2)^2)$ has lifts
$B_1e/y_0$ and $-B_0e/y_1$ in the middle term of the twisted
resolution. Multiplication by $y_0$ and $y_1$ therefore induces,
respectively, $B_1$ and $-B_0$. For a pencil
$y_0v_1+y_1v_2$, the pushed map is
$B_1\otimes v_1-B_0\otimes v_2$. By
\eqref{eq:transform-definition}, this is $G(-v_2,v_1)$, with
the fixed permutation of tensor factors. An invertible change
of the two arrows preserves the isomorphism class of $P_n$:
it preserves indecomposability and the dimension vector, which
characterize $P_n$ by Lemma~\ref{lem:kron-facts}.

The usual presentation of $P_n$ is
\[
 0\longrightarrow\OO_{\PP^1_y}(-1)^n
 \longrightarrow\OO_{\PP^1_y}^{n+1}
 \longrightarrow\OO_{\PP^1_y}(n)\longrightarrow0.
\]
The first map is $y_0(P_n)_1+y_1(P_n)_2$ and has rank $n$
at every point. The second map is the row
$\bigl((-1)^j y_0^j y_1^{n-j}\bigr)_{j=0}^n$; it annihilates
the first map and is surjective because its entries have no
common zero. These facts prove the exactness of the sequence.
Pull it back to $E$, tensor with $\LL$, and push by $\pi_x$.
Exactness and \eqref{eq:pushforward-initial} give
\begin{equation}\label{eq:transformed-evaluation}
 0\longrightarrow\OO(-1)^{2n}
 \longrightarrow\OO^{2n+2}
 \longrightarrow V_n\longrightarrow0,
 \qquad V_n=\pi_{x*}(\LL\LL_y^n).
\end{equation}
The first map represents $G(P_n)$ by the preceding arrow
calculation. The bundle $V_n$ has rank two and degree $2n$.
The projection formula and \eqref{eq:linebundle-avoidance} give
\[
 H^0(\PP^1,V_n(-n-1))
 =H^0(E,\LL\LL_y^n\LL_x^{-n-1})
 =H^0(E,ab^n)=0.
\]
A nontrivial degree-zero line bundle has no nonzero section,
because a nonzero section would have an effective divisor of
degree zero and would trivialize the bundle.

Put $W_n=V_n(-n)$. It has degree zero, and twisting
\eqref{eq:transformed-evaluation} gives
\[
 \chi(W_n)=(2n+2)(1-n)-2n(-n)=2.
\]
It therefore has a nonzero section. Such a section cannot vanish
at a point $z$: it would then lie in
$H^0(W_n(-z))=H^0(W_n(-1))=0$. It defines a line subbundle
$\OO\subset W_n$ with quotient a degree-zero line bundle on
$\PP^1$, hence $\OO$. Since $H^1(\PP^1,\OO)=0$, this extension
splits. Thus $V_n=\OO(n)^2$. Taking global sections in
\eqref{eq:transformed-evaluation} identifies its middle term
with $H^0(V_n)\otimes\OO$. Its map to $V_n$ is the evaluation
map; after choosing the splitting, it is the direct sum of two
evaluation presentations of $\OO(n)$. Therefore
$G(P_n)\cong P_n^2$, including $n=0$.

Let $\mathbb D$ be vector-space duality with interchange of the
vertices of $\Kron$. If
$G_i(v)=\sum_\beta M_{i\beta}\otimes v_\beta$, then
$\mathbb DG\mathbb D$ has coefficients
$M_{i\beta}^{\mathsf T}$. Its symbol is exactly
$B_\Theta^{\mathsf T}$. Apply the same argument to
\eqref{eq:transpose-resolution}. The relevant degree-zero line
bundle is
\[
 \LL^{\mathrm t}\LL_y^n\LL_x^{-n-1}
 =a^{-1}b^{n+1},
\]
which has no section by \eqref{eq:linebundle-avoidance}.
Thus $\mathbb DG\mathbb D(P_n)=P_n^2$; dualizing yields
$G(I_n)=I_n^2$.

For a regular block $(1_\ell,\zeta1_\ell+N)$, order a basis
along the Jordan filtration of the nilpotent matrix $N$.
The determinant of the transformed homogeneous pencil is
\[
 \det B_\Theta(u,(1,\zeta))^\ell.
\]
It is nonzero as a polynomial in $u$, since $i(E)$ contains no
fiber of its projection to $\PP^1_y$. The same argument at
$\zeta=\infty$ uses the chart $(N,1_\ell)$. A square pencil
with nonzero determinant has only regular Kronecker summands:
every $P_n$ or $I_n$ block would contribute a generic kernel or
cokernel. Additivity proves the regular assertion and the
statement about slopes.
\end{proof}

\section{An elliptic family of bricks}\label{sec:elliptic-family}

We use the curve and the scalar identity of Lemma~\ref{lem:elliptic-data}.
For a point $e=(X,Y)$ where the displayed functions are defined, put
\[
 x_e=(1\ X),\qquad y_e=\binom{1}{\eta},\qquad
 p_e=(1\ \rho),\qquad q_e=\binom{1}{\sigma}.
\]
Let $E^\circ$ be the open subset where these functions are finite and
$p_eq_e=1+\rho\sigma\ne0$. It is nonempty: at
$2Q_0=(9/4,-21/8)$ their values are
\[
 \eta=-\frac52,\qquad \rho=-\frac76,\qquad
 \sigma=-\frac43,\qquad 1+\rho\sigma=\frac{23}{9}.
\]
Define submodules of $P$ by
\[
 K_e=\ker(x_e:L_0\to k),\qquad
 R_e=L_0\oplus H\oplus ky_e.
\]
The subspace $K_e$ is annihilated by $J$, and $R_e$ is stable under
the matrices in \eqref{eq:local-generators}. Hence the quotient
$N_e=R_e/K_e$ is a $\Lambda$-module. Identifying its three layers with
$k\oplus H\oplus k$, we obtain
\[
 j_B|_{N_e}=\begin{pmatrix}0&x_eB&0\\0&0&\Theta(B)y_e\\0&0&0\end{pmatrix},
 \qquad
 c_D|_{N_e}=\begin{pmatrix}0&0&x_eDy_e\\0&0&0\\0&0&0\end{pmatrix}.
\]
Put
\begin{equation}\label{eq:alpha}
 \alpha_e=\begin{pmatrix}0&p_e&0\\0&0&q_e\\0&0&0\end{pmatrix}
 \quad\text{on }N_e.
\end{equation}
The products $\alpha_ej_B$ and $j_B\alpha_e$ have respective top-right
entries $p_e\Theta(B)y_e$ and $x_eBq_e$, which agree by
\eqref{eq:scalar-tensor}. Both products with $c_D$ vanish.
Thus $\alpha_e\in\End_\Lambda(N_e)$. Moreover,
$\alpha_e^3=0$ and $\alpha_e^2\ne0$ on $E^\circ$.

For $u\in R_e$, write $\bar u$ for its class in $N_e$. Define
\begin{equation}\label{eq:graph-kernel}
 U_e=\{(u_1,u_2)\in R_e^2:\bar u_2=\alpha_e\bar u_1\}
       \subset P\otimes k^2,
 \qquad M_e=M_{U_e}.
\end{equation}
The graph of $\alpha_e$ has dimension four, and the kernel of
$R_e^2\to N_e^2$ has dimension two. Therefore $\dim U_e=6$ and
$M_e$ has dimension vector $(2,6)$.

\begin{proposition}\label{prop:elliptic-bricks}
The modules $M_e$, for $e\in E^\circ$, form an algebraic family
of pairwise nonisomorphic bricks in $\Rep(A,(2,6))$.
\end{proposition}
\begin{proof}
A source matrix $g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
preserves $U_e$ precisely when it preserves the graph in $N_e^2$.
Applying it to $(u,\alpha_eu)$ gives the condition
\[
 c\id_{N_e}+(d-a)\alpha_e-b\alpha_e^2=0.
\]
The three operators $\id_{N_e},\alpha_e,\alpha_e^2$ are linearly
independent. Indeed, multiplying a linear relation by $\alpha_e^2$
first kills the coefficient of the identity; multiplying the remaining
relation by $\alpha_e$ kills the coefficient of $\alpha_e$, and then
$\alpha_e^2\ne0$ kills the last coefficient. Thus $b=c=0$ and $d=a$.
Equation~\eqref{eq:source-end} gives $\End_A(M_e)=k$.

For a subspace $U\subset P\otimes k^2=P^2$, define
\begin{align*}
 \Core(U)&=\{z\in P:(z,0)\in U\text{ and }(0,z)\in U\},\\
 \Hull(U)&=\operatorname{pr}_1(U)+\operatorname{pr}_2(U).
\end{align*}
Equivalently, $\Core(U)$ is the largest subspace $K\subset P$ with
$K\otimes k^2\subset U$, and $\Hull(U)$ is the smallest subspace
$R'\subset P$ with $U\subset R'\otimes k^2$. These descriptions
show that both are unchanged by a source change in $\GL_2(k)$.
For \eqref{eq:graph-kernel}, the condition $(0,z)\in U_e$ forces
$\bar z=0$, while every $z\in K_e$ satisfies both conditions.
The first projection $U_e\to R_e$ is surjective. Consequently
\begin{equation}\label{eq:core-hull}
 \Core(U_e)=K_e,\qquad \Hull(U_e)=R_e.
\end{equation}
An isomorphism $M_e\simeq M_{e'}$ therefore gives
$\ker x_e=\ker x_{e'}$ and $ky_e=ky_{e'}$. The degree-two maps
$(x,y):E\hookrightarrow\PP^1\times\PP^1$ of
Lemma~\ref{lem:elliptic-data} form an embedding, so $e=e'$.

Let $l_1,l_2$, $h_1,h_2$, and $v_1,v_2$ denote the fixed bases
of $L_0,H,V$, respectively, and put $k_e=-Xl_1+l_2$ and
$y_e=v_1+\eta v_2$. A basis of $U_e$ is
\[
 (k_e,0),\quad(0,k_e),\quad(l_1,0),\quad
 (h_1,l_1),\quad(h_2,\rho l_1),\quad
 (y_e,h_1+\sigma h_2).
\]
Append the six fixed vectors
\[
 (v_2,0),\quad(0,l_1),\quad(0,h_1),\quad(0,h_2),\quad
 (0,v_1),\quad(0,v_2).
\]
These twelve vectors form a basis of $P^2$ for every $e\in E^\circ$.
Indeed, the first $l_2,h_1,h_2,v_1$ coordinates and the second
$l_2$ coordinate first determine five coefficients belonging to
$U_e$; the first $l_1$ coordinate then determines the sixth.
The remaining six coordinates determine those of the appended
vectors. Every pivot is $1$. Thus the change-of-basis matrix and
its inverse have entries regular on $E^\circ$. The appended
vectors give a fixed basis of the quotient. The matrices of $A$
induced on this quotient are regular functions of
$X,\eta,\rho,\sigma$, proving the family assertion.
\end{proof}

\begin{proposition}\label{prop:not-brick-tame}
Every rational family of $A$-modules contains only finitely many
isomorphism classes among the modules in Proposition~\ref{prop:elliptic-bricks}.
In particular, $A$ is not brick-tame.
\end{proposition}
\begin{proof}
Only dimension vector $(2,6)$ can occur in an intersection. Let
$\mathcal M(t)$ be a family on an open subset $T\subset\AA^1$ and
suppose that it contains infinitely many distinct modules $M_e$.
Surjectivity of the source-generated map
$P\otimes k^2\to\mathcal M(t)_{\mathrm{old}}$ is an open rank
condition and holds at every such point. It therefore holds on a
nonempty open subset $T_1$. Its kernels $U(t)$ have dimension six
and vary algebraically on $T_1$.

Kernels and images of finite matrices compute $\Core(U(t))$ and
$\Hull(U(t))$. Their ranks are constant outside finitely many points;
on that open set their bases and their Grassmannian coordinates are
rational functions of $t$. At infinitely many parameters,
\eqref{eq:core-hull} gives
\[
 \dim\Core(U(t))=1,\quad \Core(U(t))\subset L_0,\qquad
 \dim\Hull(U(t))=5,\quad L_0\oplus H\subset\Hull(U(t)).
\]
These equalities and containments therefore hold on a nonempty open
$T_2\subset T_1$. To see this explicitly for the dimensions, the
generic dimension of a kernel is its minimum and that of an image is
its maximum; the opposite inequalities are determinantal closed
conditions holding on an infinite, hence dense, subset of $T_1$.
The containments are likewise equations in Grassmannian charts.

Taking the annihilator of the core line and the top quotient of the
hull gives a rational map
\[
 T_2\longrightarrow\PP(L_0^*)\times\PP(V),\qquad
 t\longmapsto\bigl(\Core(U(t))^\perp,
              \Hull(U(t))/(L_0\oplus H)\bigr).
\]
At every parameter corresponding to an $M_e$, its value is
$(x(e),y(e))$. The bihomogeneous equation of the embedded curve $E$
vanishes at infinitely many parameters and thus vanishes identically.
We obtain a rational map $\PP^1\dashrightarrow E$. Since $E$ is
projective and smooth, this map extends over the finitely many missing
points: at a local discrete valuation ring, properness supplies the
unique limit. If the resulting morphism $f:\PP^1\to E$ were nonconstant, it
would be finite and separable. Writing $\operatorname{Ram}(f)$
for its ramification divisor, the Riemann--Hurwitz formula would read
\[
 -2=\deg(f)\bigl(2g(E)-2\bigr)+\deg(\operatorname{Ram}(f))
    =\deg(\operatorname{Ram}(f))\ge0,
\]
which is impossible. The map is constant. Hence $T_2$ contributes
at most one elliptic label; the finitely many points outside $T_2$
contribute finitely many more, contradicting the assumption.

The open curve $E^\circ$ has infinitely many $k$-points. A finite
list of rational families and individual modules cannot cover its
pairwise distinct bricks. This proves the final assertion.
\end{proof}

\section{Submodules of the source projective}\label{sec:submodules}

By Lemma~\ref{lem:source-generated}, it remains to study the modules
$M_U=(E_*\otimes R)/(U,0)$, where $U\subset P\otimes R$ is a
$\Lambda$-submodule. For a subspace $Y\subset k^2\otimes R$, define its
\emph{coefficient support} by
\[
 \supp Y=\sum_{\ell\in(k^2)^*}(\ell\otimes\id_R)(Y)\subset R.
\]
Thus $\supp Y$ is the smallest subspace $R'\subset R$ such that
$Y\subset k^2\otimes R'$.

\begin{lemma}\label{lem:submodule-coordinates}
Every $\Lambda$-submodule $U\subset P\otimes R$ admits the following coordinates. There is
a decomposition $R=C\oplus W\oplus D$ and subspaces
\[
 K_0\subset L_0\otimes D,\qquad Z\subset H\otimes W,
 \qquad T\subset V\otimes C,
\]
with $\supp Z=W$ and $\supp T=C$. Put
\[
 S=(L_0\otimes D)/K_0,\qquad K=(H\otimes W)/Z,
\]
and denote the quotient maps by $x:L_0\otimes D\to S$ and
$\pi:H\otimes W\to K$, and the inclusion of $T$ by $v$.
The remaining data are maps
\begin{gather*}
 p:H\otimes C\longrightarrow S,\qquad f:Z\longrightarrow S,\qquad
 q:T\longrightarrow H\otimes D,\\
 g:T\longrightarrow K,\qquad h:T\longrightarrow S.
\end{gather*}
Choose a lift $\gamma:T\to H\otimes W$ of $g$. In coordinates
$(L_0\otimes R,H\otimes R,V\otimes R)$, the subspace $U$ is generated by
\begin{equation}\label{eq:submodule-generators}
 \begin{gathered}
 U_0=L_0\otimes(C\oplus W)\oplus K_0,\\
 (p(u),u,0)\quad(u\in H\otimes C),\qquad
 (f(\zeta),\zeta,0)\quad(\zeta\in Z),\\
 (h(\tau),\gamma(\tau)+q(\tau),v(\tau))\quad(\tau\in T).
 \end{gathered}
\end{equation}
Here the first coordinates are lifted to $L_0\otimes D$.
These data define a $\Lambda$-submodule if and only if
\begin{equation}\label{eq:submodule-relation}
 p(\Theta(B)\otimes\id_C)v
   =x(B\otimes\id_D)q\qquad(B\in\Mat_2(k)).
\end{equation}
\end{lemma}

\begin{proof}
Define
\begin{align*}
 U_0&=U\cap(L_0\otimes R),\\
 U_1&=\im\bigl(U\cap((L_0\oplus H)\otimes R)\longrightarrow H\otimes R\bigr),\\
 U_2&=\im\bigl(U\longrightarrow V\otimes R\bigr),
 \qquad C_i=\supp U_i\quad(i=1,2).
\end{align*}
The matrices $B$ and $\Theta(B)$ both range over $\Mat_2(k)$.
Applying the maps $j_B$ to elements with middle or top component gives
\[
 H\otimes C_2\subset U_1,\qquad
 L_0\otimes C_1\subset U_0,\qquad C_2\subset C_1.
\]
Indeed, for any subspace $Y\subset k^2\otimes R$, the span of
$(B\otimes\id_R)Y$, over all $B\in\Mat_2(k)$, is
$k^2\otimes\supp Y$; this follows by applying the matrix units to
each coefficient of $Y$.
Moreover, a source map $a:R\to R$ satisfying
$(1_P\otimes a)U\subset U$ sends each $U_i$ into itself, since it
commutes with the layer projections. Applying the coefficient
functionals shows that $a(C_i)\subset C_i$.
Choose $R=C\oplus W\oplus D$ with $C=C_2$ and $C_1=C\oplus W$.
The preceding containments yield
\[
 U_0=L_0\otimes(C\oplus W)\oplus K_0,\qquad
 U_1=H\otimes C\oplus Z,\qquad U_2=T.
\]
The definitions of $C_1,C_2$ give the asserted supports.

The first extension of these three subspaces is a graph
$U_1\to(L_0\otimes R)/U_0=S$, whose restrictions are $p$ and $f$.
For a lift of $T$, subtract the graph generators belonging to
$H\otimes C$. Its remaining middle component has a unique component
$q$ in $H\otimes D$ and a class $g$ modulo $Z$ in $H\otimes W$.
Choose the representative $\gamma$ of this class and call the resulting
bottom class $h$. This proves \eqref{eq:submodule-generators} for
arbitrary $U$.

Applying $j_B$ to its last generator gives middle component
$(\Theta(B)\otimes\id_C)v(\tau)$ and bottom component
$(B\otimes\id_W)\gamma(\tau)+(B\otimes\id_D)q(\tau)$.
The first bottom term lies in $L_0\otimes W\subset U_0$.
Subtracting the corresponding $p$-graph generator gives precisely
\eqref{eq:submodule-relation}. The images under $j_B$ of the middle
generators lie in $L_0\otimes(C\oplus W)$. The maps $c_B$ send the top
generators into $L_0\otimes C$ and kill the others. These observations
also prove sufficiency.
\end{proof}

Write
\[
 c=\dim C,\quad w=\dim W,\quad d=\dim D,\quad
 t=\dim T,\quad s=\dim S,\quad m=\dim Z.
\]
In the standard bases of the two-dimensional factors, write
\[
 v=(v_1,v_2):T\rightrightarrows C,\qquad
 x=(x_1,x_2):D\rightrightarrows S,\qquad
 p=(p_1\ p_2),\qquad q=\binom{q_1}{q_2}.
\]
The combined map $v:T\to V\otimes C$ is injective, its coefficient
images span $C$, and $x:L_0\otimes D\to S$ is surjective.
With $\widehat q=(q_1\ q_2):H\otimes T\to D$, the four equations
\eqref{eq:submodule-relation}, evaluated at $B=E_{ij}$, become
\[
 x_iq_j=p(\Theta(E_{ij})\otimes\id_C)v.
\]
By \eqref{eq:transform-intertwiner}, they say exactly that
\begin{equation}\label{eq:core-arrow}
 F=(\widehat q,p):G(v)\longrightarrow x
\end{equation}
is a morphism in $\Kron$.

\begin{lemma}\label{lem:nilpotent-blocks}
For $z\in\Hom(D,C)$, set
\begin{equation}\label{eq:phi-definition}
 \Phi(z)=p(\id_H\otimes z)q=p_1zq_1+p_2zq_2.
\end{equation}
If $M_U$ is a brick, then $\Phi:\Hom(D,C)\to\Hom(T,S)$ is injective.
More generally, define
\[
 \begin{aligned}
 \mathcal B:\Hom(W,C)&\longrightarrow\Hom(Z,S),
 &\mathcal B(\beta)&=p(\id_H\otimes\beta)|_Z,\\
 \mathcal A:\Hom(D,W)&\longrightarrow\Hom(T,K),
 &\mathcal A(\alpha)&=\pi(\id_H\otimes\alpha)q.
 \end{aligned}
\]
For $\beta\in\Hom(W,C)$ and $\alpha\in\Hom(D,W)$, the source endomorphism
\[
 n=\begin{pmatrix}0&\beta&z\\0&0&\alpha\\0&0&0\end{pmatrix}
 \quad\text{on }C\oplus W\oplus D
\]
preserves $U$ if and only if
\begin{equation}\label{eq:three-nilpotent-equations}
 \begin{gathered}
 \mathcal B(\beta)=0,\qquad \mathcal A(\alpha)=0,\\
 p(\id_H\otimes\beta)\gamma+\Phi(z)
      +f(\id_H\otimes\alpha)q=0.
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
The map $n$ sends every bottom lift in $L_0\otimes D$ into
$L_0\otimes(C\oplus W)\subset U_0$ and preserves $U_0$.
Its image of a $Z$-generator has middle component
$(\id_H\otimes\beta)\zeta$; subtracting its $p$-graph generator
gives the equation $\mathcal B(\beta)=0$.
Its image of a top generator has zero top component and middle component
\[
 (\id_H\otimes\beta)\gamma(\tau)
 + (\id_H\otimes z)q(\tau)
 + (\id_H\otimes\alpha)q(\tau).
\]
This belongs to $U_1$ precisely when $\mathcal A(\alpha)=0$.
Under this condition its last term lies in $Z$, so subtracting the
$p$- and $f$-graph generators gives the last equation in
\eqref{eq:three-nilpotent-equations}. The $H\otimes C$ generators
give no further equation.
By \eqref{eq:source-end}, a nonzero $n$ preserving $U$ induces a
nonzero nilpotent endomorphism of $M_U$. Setting $\alpha=\beta=0$
therefore proves the asserted injectivity for a brick.
\end{proof}

\begin{lemma}\label{lem:hall-balance}
Suppose that $M_U$ is a brick and $c,d>0$. Then $s,t>0$ and
$st=cd$. More precisely, if $v_\mu$ and $x_\mu$ denote the summands
of slope $\mu$ in the Kronecker decompositions of $v$ and $x$, then
\begin{equation}\label{eq:slope-balance}
 \dim v_\mu=\frac cs\dim x_\mu
 \qquad\text{for every }\mu.
\end{equation}
Both pencils have only positive finite slopes.
\end{lemma}

\begin{proof}
Here the dimension of a pencil is its ordered pair of vertex dimensions,
and its slope is target dimension divided by source dimension.
Injectivity of $\Phi$ gives $cd\le ts$, so $s,t>0$.
The full coefficient support of $v$ excludes $P_0=(0,1)$, and the
injectivity of $v:T\to V\otimes C$ excludes $I_0=(1,0)$.
The surjectivity of $x$ excludes $P_0$ from $x$.
Indeed, a $P_0$ summand is a nonzero target summand outside the
span of the two arrow images, whereas an $I_0$ summand is a
nonzero source summand killed by both arrows.
The following argument includes any $I_0$ summands of $x$.

Order the union of the slopes of the two pencils as
$\mu_1>\cdots>\mu_N\ge0$, and write
$v=\bigoplus_i v_i$, $x=\bigoplus_i x_i$, inserting zero summands
when necessary. Denote their source spaces by $T_i,D_i$, of dimensions
$t_i,d_i$. Proposition~\ref{prop:transform} sends each positive
finite slope to itself. By Lemma~\ref{lem:kron-facts}, a map from
a lower slope to a higher slope is zero.
Applying this to \eqref{eq:core-arrow} shows that
\[
 \operatorname{pr}_{D_1\oplus\cdots\oplus D_k}
 q_j\big|_{T_{k+1}\oplus\cdots\oplus T_N}=0
 \qquad(j=1,2).
\]
Extend a map $z:D_1\oplus\cdots\oplus D_k\to C$ by zero on the
remaining $D_i$. Then $\Phi(z)$ vanishes on
$T_{k+1}\oplus\cdots\oplus T_N$. Injectivity of $\Phi$ therefore
restricts to an injection
\[
 \Hom(D_1\oplus\cdots\oplus D_k,C)
 \lhook\joinrel\longrightarrow
 \Hom(T_1\oplus\cdots\oplus T_k,S).
\]
Consequently
\begin{equation}\label{eq:hall-prefix}
 c\sum_{i\le k}d_i\le s\sum_{i\le k}t_i
 \qquad(1\le k\le N).
\end{equation}
Put $\lambda=c/s$ and
$\Delta_k=\sum_{i\le k}(t_i-\lambda d_i)$, with $\Delta_0=0$.
Each $\Delta_k$ is nonnegative.
Since $t_i-\lambda d_i=\Delta_i-\Delta_{i-1}$, the target dimensions
and telescoping give
\begin{equation}\label{eq:hall-summation}
 \begin{aligned}
 0=c-\lambda s
   &=\sum_{i=1}^N\mu_i(t_i-\lambda d_i)\\
   &=\mu_N\Delta_N+\sum_{k=1}^{N-1}(\mu_k-\mu_{k+1})\Delta_k.
 \end{aligned}
\end{equation}
If $\mu_N>0$, all coefficients on the right are positive, so every
$\Delta_k$ vanishes. If $\mu_N=0$, the same equation gives $\Delta_k=0$ for
$k<N$. Since $v$ has no $I_0$ summand, $t_N=0$, and hence
$\Delta_N=\Delta_{N-1}-\lambda d_N=-\lambda d_N\ge0$ forces $d_N=0$.
Thus slope zero does not occur and again every $\Delta_k=0$.
We obtain $t_i=\lambda d_i$ for each $i$; multiplying by $\mu_i$
gives the corresponding equality of target dimensions.
Summing yields $t=\lambda d$ and $st=cd$.
\end{proof}

\begin{proposition}\label{prop:middle-elimination}
If $M_U$ is a brick and $c,d>0$, then $W=0$.
\end{proposition}

\begin{proof}
Suppose $w>0$. By Lemmas~\ref{lem:nilpotent-blocks} and
\ref{lem:hall-balance}, $\Phi$ is an isomorphism.
For any $\beta\in\ker\mathcal B$ and
$\alpha\in\ker\mathcal A$, its surjectivity supplies $z$ satisfying
the last equation in \eqref{eq:three-nilpotent-equations}.
A brick has no nonzero such nilpotent source map. Thus
$\mathcal B$ and $\mathcal A$ are injective, and
\[
 cw\le sm,\qquad dw\le t(2w-m).
\]
Set $\lambda=c/s=t/d>0$ and $\nu=m/w$. These inequalities give
\[
 \lambda\le\nu\le2-\lambda^{-1}.
\]
It follows that $(\lambda-1)^2/\lambda\le0$, whence
$\lambda=\nu=1$. Therefore $c=s$, $t=d$, $m=w$, and
$\mathcal A$, $\mathcal B$, $\Phi$ are all isomorphisms.

Apply source changes of basis to the generators
\eqref{eq:submodule-generators}, extending each off-diagonal block
by zero on the other summands. For $\beta:W\to C$, the map
$1+\beta\in\GL(R)$ fixes $p,q,g$ and changes
\[
 f\longmapsto f-\mathcal B(\beta),\qquad
 h\longmapsto h-p(\id_H\otimes\beta)\gamma.
\]
Indeed, subtract the $p$-graph generator of the new $H\otimes C$
component of each middle or top generator. Choose $\beta$ to make
$f=0$. Next, $1+\alpha$, for $\alpha:D\to W$, fixes $p,q,f$ and
changes $g$ to $g+\mathcal A(\alpha)$. Choose $\alpha$ to make
$g=0$. The new lift $\gamma$ lies in $Z$; subtracting its
$Z$-generator makes $\gamma=0$ and leaves its bottom class unchanged,
since $f=0$. Finally, $1+z$, for $z:D\to C$, fixes $p,q,f,g$ and
changes $h$ to $h-\Phi(z)$. Choose $z$ to make $h=0$.
All three changes preserve $U_0$ and its quotient $S$.

The resulting kernel decomposes inside
$P\otimes R=P\otimes(C\oplus D)\oplus P\otimes W$ as
\[
 U=\bigl(U\cap(P\otimes(C\oplus D))\bigr)
       \oplus(L_0\otimes W\oplus Z).
\]
The corresponding direct summands of $M_U$ have source spaces
$C\oplus D$ and $W$, so both are nonzero. Their projections contradict
$\End_A(M_U)=k$.
\end{proof}

\begin{lemma}\label{lem:boundary-kronecker}
The bricks with $c=0$ or $d=0$ reduce to ordinary Kronecker bricks.
In every fixed total dimension they are covered, up to isomorphism,
by finitely many points and rational algebraic families.
\end{lemma}

\begin{proof}
If $c=0$ and $w,d>0$, then $T=0$. Every source block
$\alpha:D\to W$ preserves $U$: it kills the middle coefficient
space and sends bottom lifts into $L_0\otimes W\subset U_0$.
A nonzero such block contradicts brickness.
If $d=0$ and $c,w>0$, then $S=0$. Every block $\beta:W\to C$
preserves $U$, because its middle image lies in $H\otimes C$ and
every bottom vector belongs to $U_0$. This is the same contradiction.

There remain three cases. If $C=W=0$, then $R=D$ and $U=K_0$ is
a subspace of $L_0\otimes R$. A source map preserves $U$ if and only
if it extends uniquely to an endomorphism of the quotient pencil
$x:R\rightrightarrows S$. Uniqueness follows from the surjectivity
of $x:L_0\otimes R\to S$, including when $S=0$.
If $W=D=0$, then $R=C$ and
$U=(L_0\oplus H)\otimes R\oplus T$; its source stabilizer is
$\End_\Kron(v)$, because $v:T\to V\otimes R$ is injective.
If $C=D=0$, then $R=W$ and $U=L_0\otimes R\oplus Z$; its
stabilizer is the endomorphism ring of the inclusion pencil
$Z\rightrightarrows R$. These identifications respect isomorphisms,
since their invertible maps are exactly the invertible source maps
carrying one kernel to another.

Lemma~\ref{lem:kron-facts} classifies the Kronecker bricks as
the discrete objects $P_n,I_n$ and the family $R_1(\zeta)$,
$\zeta\in\PP^1$.
For total module dimension $N$, the source dimension is at most $N$,
and every auxiliary vertex space has dimension at most $2N$.
Only finitely many Kronecker dimension vectors occur. Their canonical
matrices vary algebraically on the two affine charts of $\PP^1$.
The inclusion and quotient descriptions above reconstruct $U$ and
$M_U$ on finitely many nonzero-minor charts; the imposed rank and
support conditions restrict these charts to open subsets.
This gives the stated finite algebraic families.
\end{proof}

\section{Reduction to one Kronecker slope}\label{sec:slopes}

We consider the remaining case $R=C\oplus D$, with $c,d>0$.
The graph data are $v,x,p,q,h$, and $F:G(v)\to x$ is the morphism
\eqref{eq:core-arrow}. Define
\[
 \End(F)=\{(a,b)\in\End_\Kron(v)\oplus\End_\Kron(x):
                    bF=FG(a)\}.
\]
Write $a=(a_T,a_C)$ and $b=(b_D,b_S)$ for their vertex maps.
An isomorphism from $F:G(v)\to x$ to $F':G(v')\to x'$ means
Kronecker isomorphisms $a:v\to v'$ and $b:x\to x'$ satisfying
$bF=F'G(a)$.

\begin{lemma}\label{lem:full-end}
For arbitrary two-level data, $\End_A(M_U)$ consists of the pairs
$((a,b),z)$, where $(a,b)\in\End(F)$, $z:D\to C$, and
\begin{equation}\label{eq:full-end-equation}
 b_Sh-ha_T-\Phi(z)=0.
\end{equation}
The corresponding source map is
$\left(\begin{smallmatrix}a_C&z\\0&b_D\end{smallmatrix}\right)$.
If $M_U$ is a brick, a source change of basis makes $h=0$; in these
coordinates there is a ring isomorphism
\begin{equation}\label{eq:full-end-identification}
 \End_A(M_U)\cong\End(F).
\end{equation}
For normalized kernels with invertible $\Phi$, two modules are
isomorphic if and only if their arrows $F$ are isomorphic.
\end{lemma}

\begin{proof}
A source map preserving $U$ preserves the intrinsic coefficient
support $C=C_1=C_2$, so it has the displayed triangular form.
Preservation of $U_0=L_0\otimes C\oplus K_0$ is equivalent to
the existence of a unique $b_S$ satisfying
\[
 b_Sx=x(\id_{L_0}\otimes b_D).
\]
Preservation of the projected top space gives a unique $a_T$ with
$(\id_V\otimes a_C)v=va_T$.
Applying the source map to a middle graph generator and reducing
modulo $U_0$ gives
\[
 b_Sp=p(\id_H\otimes a_C).
\]
For a top generator $(h(\tau),q(\tau),v(\tau))$, subtract the top
generator indexed by $a_T\tau$. Its $H\otimes D$ component vanishes
exactly when
\[
 (\id_H\otimes b_D)q=qa_T.
\]
The remaining middle component is $(\id_H\otimes z)q(\tau)$.
Subtracting its $p$-graph generator leaves bottom class
$(b_Sh-ha_T-\Phi(z))(\tau)$.
These four arrow conditions say $(a,b)\in\End(F)$, and the last
condition is \eqref{eq:full-end-equation}. Conversely they make every
generator of $U$ map into $U$, so \eqref{eq:source-end} proves the
description.

For a brick, Lemma~\ref{lem:hall-balance} gives $st=cd$, and
Lemma~\ref{lem:nilpotent-blocks} makes $\Phi$ an isomorphism.
The source map $1+z$ changes $h$ to $h-\Phi(z)$, so it makes $h=0$
for a unique $z$. Then \eqref{eq:full-end-equation} forces the upper
source block of every endomorphism to vanish. The remaining source
maps are block diagonal, and their composition is the composition
in $\End(F)$. This proves the ring isomorphism.

The same generator calculation applies to a source isomorphism
$M_U\to M_{U'}$, with the target data marked by primes.
Its diagonal blocks induce invertible Kronecker
maps $a:v\to v'$ and $b:x\to x'$ with $bF=F'G(a)$.
Conversely, such a pair induces the source map
$\operatorname{diag}(a_C,b_D)$, which carries the normalized
generators of $U$ onto those of $U'$.
One can also recover its upper block: the bottom equation is
$p'(\id_H\otimes z)q=0$. Since
$(\id_H\otimes b_D)q=q'a_T$, it reads
$\Phi'(zb_D^{-1})a_T=0$ and therefore gives $z=0$.
\end{proof}

\begin{lemma}\label{lem:one-slope}
For a brick in the preceding case, $v$ and $x$ have a single common
Kronecker slope.
\end{lemma}

\begin{proof}
Normalize $h=0$ and write the distinct slopes in decreasing order,
$\mu_1>\cdots>\mu_N>0$. Decompose
$v=\bigoplus_i v_i$ and $x=\bigoplus_i x_i$ by slope.
Lemma~\ref{lem:hall-balance} gives, for $\lambda=c/s$,
\begin{equation}\label{eq:component-dimensions}
 \dim v_i=\lambda\dim x_i.
\end{equation}
Thus both objects at each index are nonzero.
The slope vanishing in Lemma~\ref{lem:kron-facts} and
Proposition~\ref{prop:transform} make $F$ block lower triangular:
\[
 F_{ij}:G(v_j)\longrightarrow x_i,
 \qquad F_{ij}=0\quad(i<j).
\]

For $i>j$, put $H_{ij}=\dim\Hom_\Kron(x_j,x_i)$.
The Kronecker formulas give $H_{ij}>0$ and
\[
 \Ext^1_\Kron(v_j,v_i)=\Ext^1_\Kron(x_j,x_i)
   =\Ext^1_\Kron(G(v_j),x_i)=0.
\]
The possible pairs of indecomposable blocks of strictly decreasing
slope have the following Hom dimensions:
\[
 \begin{array}{c|c}
 \text{pair}&\text{Hom dimension}\\ \hline
 (P_n,P_m),\ n<m&m-n+1\\
 (I_n,I_m),\ n>m&n-m+1\\
 (P_n,I_m)&n+m\\
 (P_n,R_\ell(\zeta)),\ (R_\ell(\zeta),I_m)&\ell.
 \end{array}
\]
Here $\ell\ge1$, $\zeta\in\PP^1$, and $n,m\ge1$ by the endpoint exclusions in
Lemma~\ref{lem:hall-balance}. Additivity gives positivity for the
whole slope groups. The hereditary Euler form is
\[
 \langle(r,s),(r',s')\rangle=rr'+ss'-2rs'.
\]
Using the Ext vanishings, \eqref{eq:component-dimensions}, and the
fact that $G$ doubles both vertex dimensions, we obtain
\begin{equation}\label{eq:cross-slope-dimensions}
 \begin{aligned}
 \dim\Hom_\Kron(v_j,v_i)&=\lambda^2H_{ij},\\
 \dim\Hom_\Kron(x_j,x_i)&=H_{ij},\\
 \dim\Hom_\Kron(G(v_j),x_i)&=2\lambda H_{ij}.
 \end{aligned}
\end{equation}

Let $\mathfrak n_v$ and $\mathfrak n_x$ denote the strictly
lower triangular Kronecker endomorphisms of $v$ and $x$. Consider
the linear map
\begin{equation}\label{eq:global-slope-map}
 \begin{split}
 \mathcal D_F:\mathfrak n_v\oplus\mathfrak n_x
    &\longrightarrow\bigoplus_{i>j}\Hom_\Kron(G(v_j),x_i),\\
 (a,b)&\longmapsto bF-FG(a).
 \end{split}
\end{equation}
A nonzero element of its kernel gives a nonzero nilpotent element
of $\End(F)$ and hence of $\End_A(M_U)$ by
\eqref{eq:full-end-identification}. In terms of source maps this
element cannot vanish: $a_C=0$ implies $a_T=0$ by injectivity of
$v$, while $b_D=0$ implies $b_S=0$ by surjectivity of $x$.
Therefore $\mathcal D_F$ is injective.
By \eqref{eq:cross-slope-dimensions}, its source dimension minus
its target dimension is
\[
 (\lambda-1)^2\sum_{i>j}H_{ij}.
\]
If $N\ge2$, positivity of the sum forces $\lambda=1$.
In that case $\mathcal D_F$ is an isomorphism.

For $i>j$, define
\begin{equation}\label{eq:diagonal-slope-map}
 \begin{split}
 \mathcal D_{ij}:\Hom_\Kron(v_j,v_i)\oplus\Hom_\Kron(x_j,x_i)
   &\longrightarrow\Hom_\Kron(G(v_j),x_i),\\
 (a,b)&\longmapsto bF_{jj}-F_{ii}G(a).
 \end{split}
\end{equation}
Its two spaces have equal dimension by
\eqref{eq:cross-slope-dimensions} with $\lambda=1$.
The $(i,j)$ block of \eqref{eq:global-slope-map} is
\begin{equation}\label{eq:slope-span-expansion}
 \mathcal D_{ij}(a_{ij},b_{ij})+
 \sum_{j<k<i}\bigl(b_{ik}F_{kj}-F_{ik}G(a_{kj})\bigr).
\end{equation}
Every variable in the sum has span smaller than $i-j$.
Ordering the pairs $(i,j)$ by increasing span therefore makes
$\mathcal D_F$ block triangular, with square diagonal blocks
$\mathcal D_{ij}$. Its determinant is the product of their
determinants. Thus every $\mathcal D_{ij}$ is an isomorphism.

Choose Kronecker maps $a,b$ supported in a single block $(i,j)$,
$i>j$. They satisfy $a^2=b^2=0$, and the corresponding changes of
basis act on the arrow by
\begin{equation}\label{eq:slope-unipotent-action}
 F\longmapsto(1+b)F\,G(1+a)^{-1}
     =F+bF-FG(a).
\end{equation}
The last equality uses $G(a)^2=0$ and $bFG(a)=0$: the latter
product contains the block $F_{ji}=0$.
The $(i,j)$ block changes by $\mathcal D_{ij}(a,b)$.
The other changes have the form $(i,\ell)$ with $\ell<j$ or
$(k,j)$ with $k>i$, so they have greater span.
Diagonal blocks remain fixed; hence the maps $\mathcal D_{ij}$
remain the same throughout the procedure.
Starting with span one, use their surjectivity successively to
make all off-diagonal blocks zero. The changes in
\eqref{eq:slope-unipotent-action} are induced on the original
module by the invertible source maps on $C$ and $D$ belonging to
$1+a$ and $1+b$, and they preserve $h=0$.

We reach $F=\bigoplus_iF_{ii}$. The generators of $U$ then split
over the source decomposition
$R=\bigoplus_i(C^{(i)}\oplus D_i)$, where $C^{(i)}$ is the target space
of $v_i$ and $D_i$ the source space of $x_i$.
Every resulting summand of $M_U$ is nonzero because its source
space is nonzero. For $N\ge2$ this contradicts brickness.
Consequently $N=1$.
\end{proof}

\begin{proposition}\label{prop:single-slope}
Every brick of $A$, apart from the two simple modules, is isomorphic
either to a module in a boundary Kronecker case of
Lemma~\ref{lem:boundary-kronecker}, or to a two-level module with
$R=C\oplus D$, $c,d>0$, in which $h=0$, $\Phi$ is invertible,
and $v,x$ have one common positive finite slope.
In each fixed total dimension, the cases whose common slope is
different from $1$, together with the boundary cases, are covered
up to isomorphism by finitely many points and rational algebraic
families.
\end{proposition}

\begin{proof}
The alternatives follow from Lemma~\ref{lem:source-generated},
Proposition~\ref{prop:middle-elimination}, and
Lemmas~\ref{lem:full-end} and~\ref{lem:one-slope}.
For a slope different from $1$, there is one indecomposable
Kronecker representation of that slope, namely $K_n=P_n$ or
$K_n=I_n$ for some $n\ge1$. Hence
\[
 v=K_n\otimes k^{r_0},\qquad x=K_n\otimes k^{s_0},
 \qquad r_0,s_0>0.
\]
Lemma~\ref{lem:kron-facts} gives $\End_\Kron(K_n)=k$.
Fix an isomorphism $G(K_n)\cong K_n\oplus K_n$, supplied by
Proposition~\ref{prop:transform}. Additivity and $k$-linearity of
$G$ give
\[
 G(v)\cong K_n\otimes(k^2\otimes k^{r_0}),\qquad
 \Hom_\Kron(G(v),x)\cong
       \Hom_k(k^2\otimes k^{r_0},k^{s_0}).
\]
Thus $F$ is a pair of matrices
\[
 F_1,F_2:k^{r_0}\longrightarrow k^{s_0}.
\]
Under this identification, every endomorphism of $F$ is a pair
$A_0\in\Mat_{r_0}(k)$, $B_0\in\Mat_{s_0}(k)$ satisfying
\[
 B_0F_1=F_1A_0,\qquad B_0F_2=F_2A_0.
\]
Indeed, the vertex-pair endomorphisms of $v$ and $x$ are
$\id_{K_n}\otimes A_0$ and $\id_{K_n}\otimes B_0$, and $G$ sends
the former to $\id_{K_n}\otimes(\id_{k^2}\otimes A_0)$ under the
chosen decomposition. Evaluating $bF=FG(a)$ on each of the two
copies of $k^{r_0}$ gives the displayed equations.
The invertible pairs act by
$F_\ell\mapsto B_0F_\ell A_0^{-1}$, $\ell=1,2$.
Thus both the endomorphism and isomorphism problems are those of
an ordinary Kronecker representation of dimension $(r_0,s_0)$.

For either $K_n$, the dimensions satisfy $ts=cd$.
The additional requirement on the matrices is the invertibility
of $\Phi$, whose entries are polynomial expressions in $F_1,F_2$.
It is an open condition. Conversely, every such pair satisfying
this condition gives a kernel by
Lemma~\ref{lem:submodule-coordinates}, with $h=0$, and
Lemma~\ref{lem:full-end} identifies its endomorphism ring with
that of $(F_1,F_2)$. Applying the Kronecker brick classification
therefore gives at most one isomorphism class for every dimension
vector other than $(1,1)$, while the case $(r_0,s_0)=(1,1)$ is
covered by an open subfamily of $R_1(\zeta)$, $\zeta\in\PP^1$.

To obtain algebraic module families, fix $n,r_0,s_0$ and choose
fixed matrices for $v,x$
and for the isomorphism $G(K_n)\cong K_n^{\oplus2}$.
Then $p,q$ depend linearly on the entries of $F_1,F_2$.
Choose bases of $K_0,T$ and fixed linear sections of the bottom
quotient. The generators \eqref{eq:submodule-generators}, with
$W=0$ and $h=0$, have constant rank because their successive
bottom, middle and top projections have fixed ranks.
On a chart where a chosen maximal minor of the generator matrix
is nonzero, invert that minor to solve for the pivot coordinates.
The remaining coordinates give a basis of the quotient.
Applying each algebra generator and reducing in this basis uses
only matrix multiplication and the inverse of the chosen minor.
Thus the matrices of $M_U$ are regular on the chart. There are
finitely many choices of the minor, and their charts cover the
parameter space.
The condition $\det\Phi\ne0$ restricts these charts to open
subsets. The usual two affine charts of $\PP^1$ suffice for the
Kronecker regular simple parameters.

Finally, if $\dim M_U=N$, then $c+d\le N$.
For $K_n=P_n$ this source dimension is
$(n+1)r_0+ns_0$, and for $K_n=I_n$ it is
$nr_0+(n+1)s_0$. Since $n,r_0,s_0$ are positive integers,
only finitely many triples occur. Combine this with
Lemma~\ref{lem:boundary-kronecker} to obtain the assertion.
\end{proof}

\section{Regular pencils}\label{sec:regular}

We treat the slope-$1$ case of
Proposition~\ref{prop:single-slope}. Thus $R=C\oplus D$,
$c,d>0$, the pencils $v:T\rightrightarrows C$ and
$x:D\rightrightarrows S$ are regular, and $h=0$.
Lemma~\ref{lem:full-end} identifies $\End_A(M_U)$ with
$\End(F)$ for $F=(\widehat q,p):G(v)\to x$; the map $\Phi$
is invertible.

\subsection{Fixed charts and the local relation}

Fix a total dimension bound $N$. Choose $N+1$ distinct elements
of $\QQ\subset k$. For a regular pencil of size at most $N$,
$\det(v_1+\lambda v_2)$ is a nonzero polynomial of degree at
most $N$, so one of these fixed values of $\lambda$ makes the
first arrow invertible. Choose $\mu$ independently for $x$.
Put
\[
 S_\lambda=\begin{pmatrix}1&\lambda\\0&1\end{pmatrix},
 \qquad R_\mu=\begin{pmatrix}1&0\\\mu&1\end{pmatrix},
 \qquad v'=S_\lambda v,\quad x'=xR_\mu.
\]
Writing $B=R_\mu B'$ transforms the core relation into
\[
 p\widetilde\Theta(B')v'=x'B'q,
 \qquad
 \widetilde\Theta(B')=\Theta(R_\mu B')S_\lambda^{-1}.
\]
This is an invertible change of coordinates of the same tensor.
There are only $(N+1)^2$ choices. On their determinant opens,
the first arrows identify $T=C$ and $D=S$, giving
\begin{equation}\label{eq:regular-normalization}
 v=(\id_C,Y),\qquad x=(\id_D,X).
\end{equation}
Here $X$ and $Y$ denote endomorphisms of $D$ and $C$,
respectively. The endpoint correspondence is the image of $E$
under the corresponding projective changes of coordinates;
its deck involutions and ramification are unchanged.

In the original affine chart, consider a
scalar pair $(\xi,\zeta)$. The four equations at the matrix
units are the kernel equation for
\begin{equation}\label{eq:four-relation-matrix}
 \mathcal R(\xi,\zeta)=
 \begin{pmatrix}
 1&0&-1&0\\
 \zeta&-1&0&-1\\
 -2-\zeta&1+\zeta&-\xi&0\\
 2+2\zeta&0&0&-\xi
 \end{pmatrix}
\end{equation}
on the column $(p_1,p_2,q_1,q_2)^{\mathsf T}$.
Its determinant is
$ (\xi-2)\zeta^2-4\zeta-(\xi^2+2\xi+2)$.
The first two equations determine $q_1,q_2$; the last two then
say $(p_1,p_2)B_\Theta((\xi,-1),(1,\zeta))=0$.
Thus $\mathcal R$ is invertible off $E$ and has rank three on
$E$. The other output chart eliminates $q$ using the second
output coordinate. The same conclusion holds in every fixed
chart, by the invertible tensor coordinate change above.

Decompose $C$ and $D$ into the generalized eigenspaces of $Y$
and $X$, denoted by $C_\zeta$ and $D_\xi$, respectively. On a rectangle
$\Hom_k(C_\zeta,D_\xi)$, put
$N_X=X|_{D_\xi}-\xi\id_{D_\xi}$ and
$N_Y=Y|_{C_\zeta}-\zeta\id_{C_\zeta}$.
Left multiplication by $N_X$ and right multiplication by $N_Y$
commute. They are nilpotent, so every series in these two
operators is a finite sum after evaluation. Off $E$, the
constant determinant of the relation matrix is nonzero, and
all four rectangle maps vanish. At $e=(\xi,\zeta)\in E$, expand the relation matrix as
$\mathcal R(\xi+s,\zeta+t)$. A nonzero $3$-minor permits
row and column operations over $k[[s,t]]$ that put the matrix into
$\operatorname{diag}(1,1,1,f)$, where $f$ is a local equation
of $E$. Indeed, the $3\times3$ pivot is invertible, and its
Schur complement is the determinant divided by a unit.
Substituting the commuting operators leaves one map
$F_e:C_\zeta\to D_\xi$ with
\begin{equation}\label{eq:formal-edge-relation}
 f(L_{N_X},R_{N_Y})F_e=0.
\end{equation}
Here $L$ and $R$ denote left and right multiplication.

These operations preserve all morphisms. If vertex maps
intertwine $X,X'$ and $Y,Y'$, they intertwine every polynomial,
and hence every evaluated series, in the left and right
operators. They therefore intertwine the original four maps
exactly when they intertwine the transformed column. The
column operations are invertible, so the converse holds as
well. Consequently the reduced edge data have exactly the
original Hom spaces, in particular the same endomorphism ring.

\subsection{Spectral paths}

Make a bipartite graph whose vertices are the eigenvalues of
$X$ and $Y$, with edge $e=(\xi,\zeta)\in E$ when $F_e\ne0$.
Each vertex has degree at most two. Consecutive distinct edges
at an $x$-vertex are exchanged by $\iota_x$, and those at a
$y$-vertex by $\iota_y$. A nonbacktracking cycle would therefore
give a periodic point of
\[
 \iota_y\iota_x(e)=e+Q_0.
\]
It would imply $mQ_0=O$ for a positive integer $m$, contradicting
Lemma~\ref{lem:elliptic-data}. Every finite connected component
is a path. Distinct components give a direct sum of the
reduced data, so the support of a brick is connected.
Both $C$ and $D$ are nonzero; thus this path has an edge.

The branch conditions are $2e=O$ for $\pi_x$ and $2e=Q_0$ for
$\pi_y$. A branch edge is incident to an endpoint. Moreover,
an orbit under the two involutions contains at most one branch
point. If $2e=O$, its orbit is $\{e+jQ_0:j\in\ZZ\}$.
Another $x$-branch point would give $2jQ_0=O$, forcing $j=0$;
a $y$-branch point would give $(2j-1)Q_0=O$, which is
impossible. If $2e=Q_0$, the same orbit description holds,
and the two conditions become $2jQ_0=O$ and
$(2j+1)Q_0=O$. Thus a support path has at most one ramified
endpoint.

Suppose first that every edge is unramified for both
projections. At each edge, a formal implicit-function
coordinate rewrites \eqref{eq:formal-edge-relation} as
\[
 F_e N_Y=g_e(N_X)F_e,
 \qquad g_e(0)=0,\quad g'_e(0)\ne0.
\]
Choose a local parameter at one vertex and transport it across
the successive edges using $g_e$ and its formal inverse.
There is no consistency condition because the support is a
path. The resulting nilpotent operators at the vertices
intertwine every edge and hence define an endomorphism of the
data. For a brick this endomorphism is scalar; being nilpotent,
it is zero. Every transported parameter has nonzero linear
term, so its vanishing forces the original vertex nilpotent
part to vanish as well.

The remaining data form a representation of an oriented path
with one vector space at each vertex and one map at each edge.
The interval classification for type $A$ quivers
\cite{ASS06} says that its indecomposables have
one-dimensional spaces along an interval and nonzero maps
inside that interval. A brick is indecomposable. Since its
support is the whole selected path, it is one-dimensional at
each vertex and every edge map is nonzero. Successive changes
of basis, starting at one endpoint, make all edge maps equal
to $1$.

\subsection{The ramified endpoint}

Suppose that the first endpoint is ramified. If it is an
$x$-vertex, independent formal coordinates put its edge
relation into
\begin{equation}\label{eq:branch-edge}
 X_0F_e=F_eY_0^2.
\end{equation}
Indeed, the other projection is unramified, and the first has
ramification index two. Its local expression is a square
times a unit; the unit has a formal square root over $k$.
If the endpoint is a $y$-vertex, the reversed equation gives
the same argument with left and right interchanged.
Transport $Y_0$ along the remaining unramified edges, obtaining
nilpotent parameters $\epsilon_i$ at all other vertices.
The tuple with $X_0$ at the endpoint and $\epsilon_i^2$
elsewhere is a nilpotent endomorphism, by
\eqref{eq:branch-edge} and the ordinary intertwining relations.
Brickness forces
\begin{equation}\label{eq:branch-squarezero}
 X_0=0,\qquad \epsilon_i^2=0.
\end{equation}
All these changes preserve Hom spaces by the preceding
naturality argument.

Number the $r$ vertices from the ramified endpoint. The residual relations define a finite-dimensional
algebra with vertex ring $k$ at vertex $1$ and
$k[\epsilon_i]/(\epsilon_i^2)$ at each vertex $i\ge2$.
The supported data form a full subcategory of its module category.
The arrows on the path have its given orientation. The first
arrow has no additional relation; every other arrow commutes
with the two adjacent $\epsilon$ operators.
For $r\ge2$, let $\mathsf C$ be the $r\times r$ matrix given by
\[
 \begin{gathered}
 \mathsf C_{ii}=2,\qquad \mathsf C_{12}=-2,\qquad
 \mathsf C_{21}=-1,\\
 \mathsf C_{i,i+1}=\mathsf C_{i+1,i}=-1\quad(2\le i<r),
 \qquad \mathsf D=\operatorname{diag}(1,2,\ldots,2),
 \end{gathered}
\]
with all remaining entries of the matrix $\mathsf C$ zero.
This algebra is $H(\mathsf C,\mathsf D,\Omega)$ of
\cite[Section~3.2]{GLS20},
where $\Omega$ is the path orientation. To check the defining
relations, put
$f_{ij}=|\mathsf C_{ij}|/
\gcd(|\mathsf C_{ij}|,|\mathsf C_{ji}|)$ for adjacent
vertices, and put $\epsilon_1=0$. An arrow $a:j\to i$ satisfies
\[
 \epsilon_i^{f_{ji}}a=a\epsilon_j^{f_{ij}},
 \qquad \epsilon_i^{\mathsf D_{ii}}=0.
\]
On the first edge $(f_{12},f_{21})=(2,1)$, so this is
$0=0$ in either orientation. On all other edges both exponents
are one, giving precisely commutation.

The symmetric matrix $\mathsf D\mathsf C$ has diagonal
$2,4,\ldots,4$ and
adjacent entries $-2$. Its leading principal determinants
satisfy
\[
 \Delta_0=1,\quad\Delta_1=2,\qquad
 \Delta_j=4\Delta_{j-1}-4\Delta_{j-2}=2^j\quad(j\ge2).
\]
They are positive. Sylvester's criterion makes $\mathsf D\mathsf C$
positive definite, so $\mathsf C$ is of finite Dynkin type.
By \cite[Theorem~1.2(a)]{GLS20}, there are finitely many
indecomposable rigid locally free modules in finite Dynkin type. Here locally free
means free over each vertex ring, and rigid means
$\Ext^1(M,M)=0$.
By \cite[Lemma~6.2 and Corollary~6.3]{GLS20}, the indecomposable
$\tau$-rigid modules are exactly these modules, where
$\tau$-rigid means $\Hom(M,\tau M)=0$ for the
Auslander--Reiten translate $\tau$.
Thus the algebra has finitely many indecomposable
$\tau$-rigid modules. By \cite[Corollary~2.9 and
Theorem~4.2]{DIJ19}, this implies that it has finitely many
isomorphism classes of bricks. For $r=1$ the algebra is $k$
and the same conclusion holds directly.

For a fixed dimension bound the path length is bounded.
There are finitely many branch points, and each subsequent
edge label is determined by one of the two deck involutions.
Hence only finitely many ramified supports occur. On each
support the formal coordinate changes, evaluated on the
nilpotent operators, give an equivalence preserving all
morphisms with the stated residual category. Every inverse
series evaluates to a finite polynomial; at a square-zero
vertex only its linear term survives. The finite list of
bricks of the residual algebra therefore gives a finite list
for that support.

\begin{proposition}\label{prop:regular-curves}
For each fixed dimension vector, the bricks in the regular
case of Proposition~\ref{prop:single-slope} are covered, up to
isomorphism, by finitely many algebraic families over curves
and finitely many points. The curves can be chosen as open
subsets of $E$.
\end{proposition}

\begin{proof}
The number of vertices in a support is at most
$\dim C+\dim D=\dim R$, hence at most the total module
dimension. There are finitely many possible lengths,
orientations, and fixed pencil charts. In the unramified case,
choose the first edge $e\in E$. Every later edge is obtained
from it by a fixed alternating word in $\iota_x,\iota_y$.
Thus only finitely many words of the bounded lengths are
needed.

For one word, exclude the parameters where an edge is
ramified, a chosen coordinate is undefined, or distinct
required vertices coincide. These are algebraic conditions
on $E$. Each is either identically satisfied, in which case
the proposed support is discarded, or has finitely many
solutions. The coincidence conditions do not impose a
nontrivial identity along an admissible path: after cancelling
the alternating involutions, such an identity would make a
nonzero multiple of $Q_0$ vanish. We obtain an open subset of
$E$ on which the required thin path is defined.

The kernels of the scalar rank-three matrices
\eqref{eq:four-relation-matrix} form a line bundle on each
endpoint chart of $E$. Pull these line bundles back by the
finitely many deck words. On a finite affine cover, choose a
nonvanishing algebraic section of each pulled-back kernel.
Its four entries give the original $p_1,p_2,q_1,q_2$ block
on the corresponding edge. Put these blocks into the
rectangles of $p,q$, and put the algebraic eigenvalue labels
on the diagonals of $X,Y$; all other blocks are zero.
Every thin interval with those labels is isomorphic to this
one, since vertex rescaling removes its nonzero edge scalars.
The inverses of the fixed pencil coordinate changes are
regular on the chosen determinant opens.

Restrict further to $\det\Phi\ne0$ and
$\dim\End(F)=1$. These are open conditions: $\Phi$ is a
square matrix with polynomial entries in the data, and the
endomorphism space is the kernel of a matrix of linear
equations whose coefficients vary algebraically. The identity
endomorphism ensures that its dimension is always at least
one, so dimension one is the maximal-rank locus.

The submodule formulas of
Lemma~\ref{lem:submodule-coordinates}, with $W=0$ and $h=0$,
now reconstruct $U$ algebraically. Choose sections of the
quotient maps and bases of their kernels on nonzero-minor
charts. On each such chart these are regular matrix
operations. The quotient $(P\otimes R)/U$ is a vector
bundle of the prescribed rank; a further finite affine
trivialization gives matrices for the action of $A$.
We consequently obtain morphisms from the parameter curves
to the fixed representation variety $\Rep(A,\mathbf d)$,
where $\mathbf d$ is the chosen dimension vector.
There are finitely many charts because all bundles involved
have finite rank and each parameter curve is quasi-compact.
Every regular brick with unramified support is covered by
one of them, by the preceding normal forms.
The ramified supports give the finite lists already proved,
and hence contribute only points.
\end{proof}

\section{The curve bound and strict wildness}\label{sec:conclusion}

\begin{proposition}\label{prop:global-curve-bound}
For every dimension vector, the bricks of $A$ are covered up to
isomorphism by finitely many algebraic families over curves and
finitely many individual modules.
\end{proposition}
\begin{proof}
The two simple modules are isolated cases. Every other brick has the
form $M_U$ by Lemma~\ref{lem:source-generated}. The three boundary
cases in Lemma~\ref{lem:boundary-kronecker} reduce to the ordinary
Kronecker category; its bricks of any bounded dimension are covered
by finitely many points and rational curves.

When $c,d>0$, Proposition~\ref{prop:middle-elimination} gives $W=0$.
Lemma~\ref{lem:full-end} clears the remaining graph map and identifies
the full endomorphism algebra with that of the arrow $F:G(v)\to x$.
Proposition~\ref{prop:single-slope} reduces nonregular slopes to finitely
many Kronecker problems. Proposition~\ref{prop:regular-curves} gives
the curve bound at the regular slope. For a fixed source dimension,
all the spaces in Lemma~\ref{lem:submodule-coordinates} have bounded
dimensions. There are therefore only finitely many dimension choices,
Kronecker indices, and path types in these reductions. Their finite
lists of families give the assertion.
\end{proof}

\begin{lemma}\label{lem:functor-algebraic}
Let $B$ be a basic finite-dimensional $k$-algebra and $C$ a
finite-dimensional $k$-algebra. Every exact $k$-linear
functor $F:\modu C\to\modu B$ is naturally isomorphic to
$Q\otimes_C-$ for a finite-dimensional $B$--$C$-bimodule $Q$ which
is projective as a right $C$-module. If $C$ is a path algebra, this
functor takes a polynomial family of representations on fixed vertex
spaces to a polynomial family of $B$-modules on fixed vertex spaces,
after fixed choices of bases.
\end{lemma}
\begin{proof}
Put $Q=F(C)$. For $c\in C$, right multiplication
$r_c:C\to C$, $a\mapsto ac$, is a left $C$-module endomorphism.
Applying $F$ defines the right action of $c$ on $Q$. It commutes with the left $B$-action.
For $M\in\modu C$ and $m\in M$, the map $u_m:C\to M$, $a\mapsto am$, is $C$-linear.
The formula
\[
 Q\otimes_C M\longrightarrow F(M),\qquad
 q\otimes m\longmapsto F(u_m)(q)
\]
is balanced, because $u_{cm}=u_m\circ r_c$. It is natural in $M$
and is an isomorphism for finite free modules. Every finite-dimensional
$C$-module has a finite presentation $C^a\to C^b\to M\to0$.
Both functors preserve its cokernel, so the displayed map is an
isomorphism for every $M$.

Let $D_k=\Hom_k(-,k)$. The natural identification
\[
 D_k(Q\otimes_C M)\simeq\Hom_C(M,D_kQ)
\]
and exactness show that $D_kQ$ is an injective left $C$-module.
Finite-dimensional duality takes injectives to projectives; hence
$Q$ is projective on the right.

For the last assertion, assume that $C$ is a path algebra.
Let $e_i$ be the vertex idempotents of $B$ and $f_j$ those of $C$.
Each right module $e_iQ$ is projective and admits a fixed decomposition
\[
 e_iQ\simeq\bigoplus_j(f_jC)^{m_{ij}}.
\]
It follows that $e_i(Q\otimes_C M)\simeq\bigoplus_j(f_jM)^{m_{ij}}$.
The maps giving the left $B$-action are matrices of right $C$-module
homomorphisms, whose entries are elements of the finite path algebra
$C$. Evaluating those elements on a polynomial representation gives
polynomial matrices on these fixed spaces. This proves the last
assertion.
\end{proof}

\begin{proposition}\label{prop:not-strictly-wild}
The algebra $A$ is not strictly wild.
\end{proposition}
\begin{proof}
Let $C$ be the path algebra of the quiver with two vertices and three
arrows from the first to the second. It has dimension five. The
representations on vertex spaces $(k,k)$ whose three arrow maps are
\[
 1,\quad u,\quad v\qquad((u,v)\in\AA^2)
\]
are bricks: an endomorphism consists of two scalars, and the first
arrow forces them to agree. An isomorphism between two such modules
likewise forces both parameters to agree.

Suppose there were a fully faithful exact $k$-linear functor
$\modu C\to\modu A$. Lemma~\ref{lem:functor-algebraic} gives a
polynomial family
\[
 \rho:\AA^2\longrightarrow\Rep(A,\mathbf d)
\]
in one fixed dimension vector $\mathbf d$. Full faithfulness preserves
the endomorphism algebras and reflects isomorphisms: inverse
isomorphisms in the target lift to inverse maps by fullness and
faithfulness. Thus the fibres $\rho(u,v)$ are pairwise nonisomorphic
bricks.

Let $G_{\mathbf d}=\prod_i\GL_{d_i}(k)$, and write
$g=\dim G_{\mathbf d}$. The action morphism
\[
 G_{\mathbf d}\times\AA^2\longrightarrow\Rep(A,\mathbf d),
 \qquad (h,u,v)\longmapsto h\cdot\rho(u,v)
\]
has every nonempty fibre of dimension one. The parameters are unique
in each fibre, and the remaining choices form a coset of the
automorphism group $k^\times$ of a brick. The dimension formula for
morphisms therefore gives an image closure of dimension $g+1$.

For any algebraic family over a curve, restrict to its brick locus.
This locus is open: the endomorphism dimension is the nullity of a
matrix of linear equations and is upper semicontinuous. The
saturation of that locus under $G_{\mathbf d}$ has dimension at most
$g$, since the source has dimension at most $g+1$ and every nonempty
fibre contains a one-dimensional scalar stabilizer. The orbit of an
individual brick has dimension $g-1$.
Proposition~\ref{prop:global-curve-bound} supplies finitely many such
curve families and points covering all bricks of dimension
$\mathbf d$. The closure of the union of their $G_{\mathbf d}$-saturations
has dimension at most $g$,
and cannot contain the image of dimension $g+1$ obtained above.
This contradiction excludes the functor from $C$. The definition of
strict wildness requires such a functor from every finite-dimensional
algebra, so $A$ is not strictly wild.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:algebra} constructs the sixteen-dimensional algebra
over $\mathbb Q$. Proposition~\ref{prop:global-curve-bound} proves
\textup{(i)}. Proposition~\ref{prop:elliptic-bricks} and
Proposition~\ref{prop:not-brick-tame} prove \textup{(ii)} and
non-brick-tameness. Proposition~\ref{prop:not-strictly-wild} supplies
the remaining assertion in \textup{(iii)}.
The arithmetic calculation in Lemma~\ref{lem:elliptic-data} applies
over $\mathbb Q$, and its points and identities remain unchanged
under every characteristic-zero field extension. All subsequent
arguments apply over the algebraically closed field $k$ fixed at
the start. Thus the theorem holds for every such $k$.
\end{proof}

% END ORIGINAL BODY ringel
\endgroup
\clearpage\part{Fahr's Fibonacci measure conjectures (2008)}
\begingroup
\StartPaper{fahr}
\setlist{itemsep=3pt,topsep=5pt}
\let\theorem\fahrtheorem
\let\endtheorem\endfahrtheorem
\let\lemma\fahrlemma
\let\endlemma\endfahrlemma
\let\proposition\fahrproposition
\let\endproposition\endfahrproposition
\let\corollary\fahrcorollary
\let\endcorollary\endfahrcorollary
\let\definition\fahrdefinition
\let\enddefinition\endfahrdefinition
\let\remark\fahrremark
\let\endremark\endfahrremark
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathcal F}
\newcommand{\J}{\mathcal J}
\newcommand{\im}{\operatorname{im}}
% BEGIN ORIGINAL BODY fahr
\section{Introduction}

The Gabriel--Roiter measure records the lengths occurring in chains of
indecomposable submodules. Its origin is Roiter's proof of the first
Brauer--Thrall conjecture \cite{Roiter1968} and Gabriel's formulation of its
induction scheme in \cite{Gabriel1973}. Ringel developed the measure
for algebras of infinite representation type in \cite{Ringel2005} and gave
a systematic account of its representation-theoretic applications in
\cite{Ringel2006}. In particular, he distinguished an increasing sequence
of take-off measures and a decreasing sequence of landing measures.
The remaining finite-module measures lie between these sequences and
constitute the central part. Extending the measure to infinite modules
by taking suprema of finite-chain values leads to questions about the
boundary values of this interval.

Let \(k\) be a field. For an integer \(r\ge1\), let \(K_r\) be the quiver with two vertices \(s,t\) and \(r\) arrows from
\(s\) to \(t\). We write dimension vectors in the order
\((\dim M_s,\dim M_t)\). A finite representation means a
finite-dimensional representation, and \(|M|\) denotes its composition
length. Throughout, \(\mu(M)\) is the set-valued Gabriel--Roiter measure;
its definition for arbitrary representations is recalled in
Section~\ref{sec:preliminaries}.

Over an algebraically closed field, Fahr constructed uncountably many infinite
Gabriel--Roiter measures for \(K_3\) and proposed an explicit largest
central measure in his 2008 dissertation \cite{Fahr2008}. Put
\begin{equation}\label{eq:F}
 \varphi=\frac{1+\sqrt5}{2},\qquad
 f_j=3j-\lfloor j\varphi\rfloor,\qquad
 \F=\{1\}\cup\{f_j:j\ge1\}.
\end{equation}
This is Fahr's \(\mathcal F\)-Gabriel--Roiter measure
\cite[Definition~7.1, p.~46]{Fahr2008}. Its first terms are
\[
 \F=\{1,2,3,5,6,7,9,10,12,13,14,16,17,18,20,21,\ldots\}.
\]
The proposed dimension vectors are
\[
 \bigl(j,2j-\lfloor j\varphi\rfloor\bigr)
 =
 \left(j,\left\lceil\frac{3-\sqrt5}{2}j\right\rceil\right).
\]
They lie immediately above the lower positive boundary of
\(x^2+y^2-3xy=0\), and their total dimensions are \(f_j\).
Fahr's Theorem~7.3 computes the measure assuming the existence of a
Gabriel--Roiter filtration with these dimension vectors.
Conjecture~1 on p.~47 identifies \(\F\) as the largest central measure.
Conjecture~2 on the same page proposes its realization by a direct limit
of monomorphisms
\[
 M\longrightarrow\tau M\longrightarrow\tau^2M\longrightarrow\cdots,
 \qquad \dim M=(1,1),
\]
where \(M\) is indecomposable and regular and \(\tau\) is the
Auslander--Reiten translate.

Subsequent work over algebraically closed fields described the behavior
of the measure along regular components. Chen constructed Gabriel--Roiter inclusions and sequences
of direct successors for wild Kronecker quivers, and studied the
relation between measures and dimension vectors in specified regular
components of \(K_3\) \cite{Chen2011}. Bissinger proved that, for nonzero
finite-dimensional regular representations \(X,Y\) of a finite
connected acyclic wild quiver,
\[
 \mu(X)<\mu(\tau^mY)
 \quad\text{for all sufficiently large }m
\]
\cite[Corollary~12.4, p.~79]{Bissinger2017}.
He also discussed Fahr's proposed upper value
\cite[p.~89]{Bissinger2017}.

We prove the following theorem.

\begin{theorem}\label{thm:main}
Let \(k\) be a field. For every representation \(M\) of \(K_3\) over \(k\),
of finite or infinite dimension,
\[
 \mu(M)\ne\F.
\]
\end{theorem}

The obstruction is finite. Set
\begin{equation}\label{eq:J}
 \J=\{1,2,3,5,6,7,9,10,12,13,14,16,17,18,20\}.
\end{equation}
We prove that no chain of indecomposable representations has this length
set. The terms of lengths \(18\) and \(20\) would have dimensions
\((13,5)\) and \((14,6)\). Their quotient would be a representation of
dimension \((1,1)\) with a nonzero arrow. Every such extension of an
indecomposable representation of dimension \((13,5)\) splits.
We establish the splitting by two cokernel constructions and an
explicit section of the extension. Section~\ref{sec:general} extends the obstruction to every
\(K_r\) with \(r\ge3\).

\section{Measures and representations}\label{sec:preliminaries}

We use \(\N=\{1,2,\ldots\}\). For distinct subsets \(I,J\subseteq\N\), set
\[
 I<J
 \quad\Longleftrightarrow\quad
 \min\bigl((I\setminus J)\cup(J\setminus I)\bigr)\in J.
\]
This is the Gabriel--Roiter order. For a representation \(M\), let
\(\mathcal C(M)\) consist of the empty set and all sets
\[
 \{|M_1|,\ldots,|M_a|\}
\]
arising from strict chains
\(M_1\subsetneq\cdots\subsetneq M_a\subseteq M\) of nonzero finite
indecomposable subrepresentations. The set-valued measure is
\begin{equation}\label{eq:measure}
 \mu(M)=\sup\mathcal C(M)
\end{equation}
in the Gabriel--Roiter order
\cite[Definition~3.1 and \S6.7.1]{Fahr2008}.
This order on subsets of \(\N\) is complete. One can construct the
supremum of a nonempty family by choosing each membership digit
successively: retain a digit \(1\) whenever some member of the family
has the already chosen prefix followed by \(1\), and otherwise retain
\(0\). Every finite chosen prefix is shared by a member of the family.
The resulting set is an upper bound; a smaller set first differs by a
missing chosen digit, and a member with that finite prefix exceeds it.
This proves the least-upper-bound property used in
\eqref{eq:measure}. If \(M\) is finite, \(\mathcal C(M)\) is a finite
collection of subsets of \(\{1,\ldots,|M|\}\), so its supremum is a
maximum.

For \(I\subseteq\N\), write
\[
 \nu(I)=\sum_{i\in I}2^{-i}.
\]
The numerical convention for the measure of an arbitrary representation
is
\[
 \mu_{\mathrm{num}}(M)=\sup\{\nu(C):C\in\mathcal C(M)\}.
\]
It is the finite-submodule supremum convention in
\cite[\S6.7.1]{Fahr2008}.
Indeed, every finite chain lies in its last term, and the measure of a
finite subrepresentation is a maximum of its chain values.

\begin{lemma}\label{lem:prefix}
Let \(F\subseteq\N\) be infinite, let \(L\in F\), and put
\(J=F\cap\{1,\ldots,L\}\). If \(C\subseteq\N\) satisfies
\(J<C\le F\), then
\[
 C\cap\{1,\ldots,L\}=J.
\]
If \(M\) contains no chain with length set \(J\), then
\(\mu(M)\ne F\). If \(\N\setminus F\) is also infinite, then
\(\mu_{\mathrm{num}}(M)\ne\nu(F)\).
\end{lemma}

\begin{proof}
Suppose that \(C\) and \(J\) differ at or before \(L\), and let \(d\)
be the first difference. If \(d\in J\setminus C\), then \(C<J\).
If \(d\in C\setminus J\), then \(d\notin F\) and \(C>F\).
Both conclusions contradict \(J<C\le F\).

Now suppose that \(\mu(M)=F\). Since \(J<F\), the definition of
supremum gives some \(C\in\mathcal C(M)\) with \(J<C\le F\).
The first assertion shows that truncating the corresponding chain at
length \(L\) gives a chain with length set \(J\), a contradiction.

For the numerical assertion, comparison of a finite set \(C\) with
\(F\) agrees strictly with comparison of their binary sums.
Indeed, if the first difference is \(d\in F\setminus C\), then
\[
 \nu(F)-\nu(C)
 \ge 2^{-d}-\sum_{\substack{i>d\\i\in C}}2^{-i}>0,
\]
because \(C\) is finite. If instead \(d\in C\setminus F\), then
\[
 \nu(C)-\nu(F)
 \ge 2^{-d}-\sum_{\substack{i>d\\i\in F}}2^{-i}>0,
\]
because \(F\) omits an integer larger than \(d\).
The same strict comparison holds between two finite sets.
Since \(\nu(J)<\nu(F)\), the equality
\(\mu_{\mathrm{num}}(M)=\nu(F)\) would give a finite chain set \(C\) with
\(\nu(J)<\nu(C)\le\nu(F)\). Hence \(J<C\le F\), and the preceding
argument again gives the forbidden chain.
\end{proof}

Write a finite representation of \(K_r\) as
\[
 R=(V,W;A_1,\ldots,A_r),\qquad A_i:V\longrightarrow W.
\]
A subrepresentation is a pair of subspaces \(V'\subseteq V\),
\(W'\subseteq W\) satisfying \(A_i(V')\subseteq W'\) for all \(i\).
A morphism is a pair of linear maps commuting with all arrows.
The exact sequence
\[
 0\longrightarrow(0,W)\longrightarrow R\longrightarrow(V,0)
 \longrightarrow0
\]
shows that \(|R|=\dim V+\dim W\): the two end terms are sums of the
simple representations \((0,k)\) and \((k,0)\), respectively.
An indecomposable representation is nonzero and is not a direct sum
of two nonzero representations.

\begin{lemma}\label{lem:elementary}
Let \(R=(V,W;A_1,\ldots,A_r)\) be finite, nonsimple and indecomposable.
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(W=\sum_iA_i(V)\), and this property passes to every quotient
of \(R\).
\item The joint arrow map
\[
 \sigma_R:V\longrightarrow W^r,\qquad
 v\longmapsto(A_1v,\ldots,A_rv)
\]
is injective. In particular, \(\dim V\le r\dim W\).
If equality holds and \(\dim W=b\), then \(R\) is a direct sum of
\(b\) representations of dimension \((r,1)\).
\item If \(R'\subsetneq R\) is nonsimple and indecomposable, then
\(\dim R'_s<\dim R_s\).
\end{enumerate}
\end{lemma}

\begin{proof}
Put \(W_0=\sum_iA_i(V)\) and choose a complement \(W_1\) in \(W\).
Then
\[
 R=(V,W_0;A_i)\oplus(0,W_1).
\]
If \(W_1\ne0\), indecomposability forces \(V=0\) and
\(\dim W=1\), which would make \(R\) simple. Thus \(W_1=0\).
For a quotient by a subrepresentation \((V',W')\), the images of the
induced arrows span \(W/W'\), proving (i).

Put \(V_0=\bigcap_i\ker A_i\), and choose \(V=V_0\oplus V_1\).
Then
\[
 R=(V_0,0)\oplus(V_1,W;A_i|_{V_1}).
\]
The same argument gives \(V_0=0\), proving injectivity.
If \(\dim V=r\dim W\), use \(\sigma_R\) to identify \(V\) with
\(W^r\). Each \(A_i\) becomes the \(i\)-th coordinate projection.
Choose a basis \(w_1,\ldots,w_b\) of \(W\). The summand
\((kw_j)^r\) of \(W^r\), together with \(kw_j\subset W\), gives a
subrepresentation of dimension \((r,1)\), and these \(b\)
subrepresentations form a direct sum.

For (iii), suppose the source dimensions are equal. The source
inclusion is then an isomorphism. After identifying the source spaces,
every arrow image of \(R\) lies in \(R'_t\). Part (i) implies
\(R'_t=W\), so the original inclusion is an isomorphism, a
contradiction.
\end{proof}

Every nonsimple indecomposable has nonzero spaces at both vertices:
a representation supported at one vertex is a direct sum of simples.
It follows from Lemma~\ref{lem:elementary}(iii) that the \(j\)-th
nonsimple term in a strict chain of indecomposables has source
dimension at least \(j\).

\section{A splitting lemma}\label{sec:splitting}

We first spell out the source-reflection construction of
Bernstein--Gelfand--Ponomarev \cite{BGP1973} in the form needed here.

\begin{lemma}\label{lem:reflection}
Let \(R=(V,W;A_1,\ldots,A_r)\) be indecomposable, with injective joint
arrow map \(\sigma_R:V\to W^r\). Let
\[
 E=W^r/\sigma_R(V),\qquad \pi:W^r\longrightarrow E,
 \qquad b_i=\pi\iota_i:W\longrightarrow E,
\]
where \(\iota_i\) is the \(i\)-th coordinate inclusion.
Then the reflected representation \((W,E;b_1,\ldots,b_r)\), with source
\(W\) and sink \(E\), is indecomposable. The original representation is
recovered by taking the kernel of
\[
 \pi(w_1,\ldots,w_r)=\sum_i b_i(w_i)
\]
and restricting the coordinate projections
\(\operatorname{pr}_i:W^r\to W\) to that kernel.
\end{lemma}

\begin{proof}
The kernel statement follows from the exact sequence
\[
 0\longrightarrow V\xrightarrow{\sigma_R}W^r
 \xrightarrow{\pi}E\longrightarrow0
\]
and the identities \(\operatorname{pr}_i\sigma_R=A_i\).

Suppose the reflected representation decomposes into two nonzero
summands. Then
\[
 W=W_1\oplus W_2,\qquad E=E_1\oplus E_2,\qquad
 b_i(W_j)\subseteq E_j.
\]
The surjection \(\pi\) is the direct sum of surjections
\[
 \pi_j:W_j^r\longrightarrow E_j,\qquad
 \pi_j(w_1,\ldots,w_r)=\sum_i b_i(w_i).
\]
If \(W_j=0\), surjectivity would imply \(E_j=0\), contrary to
nonzero summands. Hence \(W_1,W_2\ne0\). Taking kernels and using the
first paragraph gives
\[
 R\cong
 (\ker\pi_1,W_1;\operatorname{pr}_i)\oplus
 (\ker\pi_2,W_2;\operatorname{pr}_i).
\]
Both summands are nonzero, contradicting indecomposability.
\end{proof}

\begin{proposition}\label{prop:split}
Let \(r\ge3\), set \(b=2r-1\) and \(n=rb-2\), and let
\(X=(U,W;A_1,\ldots,A_r)\) be an indecomposable representation of
dimension \((n,b)\). For every
\[
 Q=(k,k;q_1,\ldots,q_r),\qquad (q_1,\ldots,q_r)\in k^r\setminus\{0\},
\]
every short exact sequence
\[
 0\longrightarrow X\longrightarrow Y\longrightarrow Q
 \longrightarrow0
\]
splits.
\end{proposition}

\begin{proof}
We first construct two quotient spaces. By
Lemma~\ref{lem:elementary}, the map
\[
 \sigma:U\longrightarrow W^r,\qquad
 u\longmapsto(A_1u,\ldots,A_ru)
\]
is injective. Set
\[
 E=W^r/\sigma(U),\qquad \pi:W^r\longrightarrow E,\qquad
 b_i=\pi\iota_i.
\]
Then \(\dim E=rb-n=2\).
Lemma~\ref{lem:reflection} shows that \((W,E;b_i)\) is
indecomposable. It is nonsimple, so its joint arrow map
\[
 \beta:W\longrightarrow E^r,\qquad
 w\longmapsto(b_1w,\ldots,b_rw)
\]
is injective. Now set
\[
 T=E^r/\beta(W),\qquad \rho:E^r\longrightarrow T,\qquad
 c_i=\rho\jmath_i:E\longrightarrow T,
\]
where \(\jmath_i\) is the \(i\)-th coordinate inclusion.
Here \(\dim T=2r-b=1\).
A second application of Lemma~\ref{lem:reflection} shows that
\((E,T;c_i)\) is nonsimple and indecomposable. Therefore
\begin{equation}\label{eq:common-kernel}
 \bigcap_i\ker c_i=0.
\end{equation}
The constructions give
\begin{align}
 \ker\pi&=\sigma(U),&
 \pi(w_1,\ldots,w_r)&=\sum_i b_i(w_i),\label{eq:pi}\\
 \ker\rho&=\beta(W),&
 \rho(e_1,\ldots,e_r)&=\sum_i c_i(e_i).\label{eq:rho}
\end{align}

For the given nonzero tuple \(q=(q_i)\), consider
\[
 B_q:W\longrightarrow E,\qquad B_q(w)=\sum_iq_i b_i(w).
\]
We claim that \(B_q\) is surjective. Otherwise choose a nonzero
linear functional \(f:E\to k\) vanishing on its image.
The functional
\[
 H:E^r\longrightarrow k,\qquad
 H(e_1,\ldots,e_r)=\sum_iq_i f(e_i)
\]
vanishes on \(\beta(W)\). Equation~\eqref{eq:rho} therefore gives a
linear functional \(g:T\to k\) with \(H=g\rho\).
Evaluation on the \(i\)-th coordinate yields
\begin{equation}\label{eq:functionals}
 q_i f=g c_i\qquad(1\le i\le r).
\end{equation}
If \(g=0\), a nonzero \(q_i\) forces \(f=0\). Hence \(g\ne0\);
as \(\dim T=1\), \(g\) is an isomorphism.
Equation~\eqref{eq:functionals} now shows that
\(\ker f\subseteq\bigcap_i\ker c_i\).
But \(\dim E=2\) and \(f\ne0\), so \(\ker f\) has dimension one.
This contradicts \eqref{eq:common-kernel}, proving the claim.

Split the underlying vector-space sequences of the given extension.
We may write \(Y_s=U\oplus k\), \(Y_t=W\oplus k\), and its arrows as
\[
 D_i(u,z)=(A_i u+h_i z,q_i z),\qquad h_i\in W.
\]
Put \(h=(h_1,\ldots,h_r)\).
Surjectivity of \(B_q\) gives \(w\in W\) satisfying \(B_q(w)=\pi(h)\).
By \eqref{eq:pi},
\[
 (q_1w-h_1,\ldots,q_rw-h_r)\in\ker\pi=\sigma(U).
\]
Choose \(u_0\in U\) with
\[
 A_i u_0=q_iw-h_i\qquad(1\le i\le r).
\]
Define
\[
 s_s:k\longrightarrow U\oplus k,\quad z\longmapsto(u_0z,z),
 \qquad
 s_t:k\longrightarrow W\oplus k,\quad z\longmapsto(wz,z).
\]
For every \(i\),
\[
 D_i s_s(z)=(q_iwz,q_i z)=s_t(q_i z).
\]
Thus \((s_s,s_t)\) is a morphism \(Q\to Y\) whose composite with
\(Y\to Q\) is the identity. It is a section, and the extension splits.
\end{proof}

\section{The obstruction for three arrows}\label{sec:three}

\begin{proposition}\label{prop:forbidden}
There is no strict chain of finite indecomposable representations of
\(K_3\) whose length set is \(\J\) from \eqref{eq:J}.
\end{proposition}

\begin{proof}
Suppose that such a chain exists, and let \(X\subsetneq Y\) be its
terms of lengths \(18\) and \(20\).
There are thirteen nonsimple terms through \(X\) and fourteen through
\(Y\). Write \(\dim X=(a,18-a)\).
The source-growth statement after Lemma~\ref{lem:elementary} gives
\(a\ge13\), and injectivity of the joint arrow map gives
\(a\le3(18-a)\). Hence
\[
 13\le a\le\frac{54}{4},
\]
so \(a=13\) and \(\dim X=(13,5)\).

Write \(\dim Y=(c,20-c)\). The same arguments give
\(14\le c\le15\).
If \(c=15\), then \(\dim Y=(15,5)\), the equality case in
Lemma~\ref{lem:elementary}(ii). It decomposes into five nonzero
representations, a contradiction. Therefore
\[
 \dim Y=(14,6),\qquad \dim(Y/X)=(1,1).
\]
By Lemma~\ref{lem:elementary}(i), the quotient \(Y/X\) is generated at
the sink by its arrow images. Its arrow tuple is consequently
nonzero. Proposition~\ref{prop:split} implies that
\[
 0\longrightarrow X\longrightarrow Y\longrightarrow Y/X
 \longrightarrow0
\]
splits. Both end terms are nonzero, so \(Y\) is decomposable.
This is the required contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since \(1<\varphi<2\), the successive differences of \(f_j\) are
either \(1\) or \(2\). Thus \(f_j\) is strictly increasing and
unbounded. The values through \(j=14\) are
\[
\begin{array}{c|rrrrrrr}
 j&1&2&3&4&5&6&7\\ \hline
 \lfloor j\varphi\rfloor&1&3&4&6&8&9&11\\
 f_j&2&3&5&6&7&9&10
\end{array}
\qquad
\begin{array}{c|rrrrrrr}
 j&8&9&10&11&12&13&14\\ \hline
 \lfloor j\varphi\rfloor&12&14&16&17&19&21&22\\
 f_j&12&13&14&16&17&18&20
\end{array}
\]
These floors follow, for example, from
\(1618/1000<\varphi<1619/1000\): multiplying the two rational bounds
by each \(j\le14\) gives the same integer floor.
The bounds themselves follow by squaring
\(2236/1000<\sqrt5<2238/1000\).
Consequently \(\J=\F\cap\{1,\ldots,20\}\).
Proposition~\ref{prop:forbidden} and Lemma~\ref{lem:prefix} now give
\(\mu(M)\ne\F\) for every representation \(M\).

Also \(f_j/j\to3-\varphi>1\), so \(\N\setminus\F\) is infinite.
Indeed, a cofinite set has its increasing enumeration asymptotic to
\(j\), whereas \(f_j\) has the displayed larger slope.
The numerical assertion
\(\mu_{\mathrm{num}}(M)\ne\nu(\F)\) follows from the last part of
Lemma~\ref{lem:prefix}.
\end{proof}

\begin{corollary}\label{cor:fahr}
Fahr's Conjectures~1 and~2 in \cite[p.~47]{Fahr2008} are false.
\end{corollary}

\begin{proof}
Conjecture~1 asserts that the specific set \(\F\) is a realized
infinite Gabriel--Roiter measure with the stated maximality property.
Conjecture~2 asserts a realization by the specified direct limit.
Theorem~\ref{thm:main} excludes the set-valued equality
\(\mu(M)=\F\). Its proof also gives
\(\mu_{\mathrm{num}}(M)\ne\nu(\F)\), excluding the numerical
formulation used in \cite[\S6.7.1]{Fahr2008}.
\end{proof}

\section{Generalized Kronecker quivers}\label{sec:general}

Fahr also noted analogous boundary-slope sequences for Kronecker
quivers with more arrows \cite[p.~46]{Fahr2008}.
The same splitting lemma gives a uniform obstruction.

\begin{theorem}\label{thm:general}
Let \(r\ge3\) be an integer, let \(k\) be a field, and set
\[
 \alpha_r=\frac{r-\sqrt{r^2-4}}2,\qquad
 f_{r,j}=j+\lceil\alpha_r j\rceil,\qquad
 \F_r=\{1\}\cup\{f_{r,j}:j\ge1\}.
\]
No representation \(M\) of \(K_r\), of finite or infinite dimension,
has \(\mu(M)=\F_r\). The finite prefix
\[
 \F_r\cap\{1,\ldots,2r^2+r-1\}
\]
cannot be the length set of a chain of finite indecomposable
representations. Moreover,
\(\mu_{\mathrm{num}}(M)\ne\nu(\F_r)\).
\end{theorem}

\begin{proof}
Write \(\alpha=\alpha_r\) within this proof. Rationalizing gives
\[
 \alpha=\frac{2}{r+\sqrt{r^2-4}},
 \qquad 0<\alpha<\frac12,\qquad \alpha^2-r\alpha+1=0.
\]
The denominator is greater than \(4\), including at \(r=3\), which
justifies the strict upper bound.
Put
\[
 n=2r^2-r-2,\qquad b=2r-1,\qquad L=n+b.
\]
Then \(rb-n=2\) and \(2r-b=1\). The quadratic relation gives
\[
 \alpha^3=(r^2-1)\alpha-r.
\]
Therefore
\begin{align*}
 \alpha^2(1-2\alpha)
 &=r\alpha-1-2\bigl((r^2-1)\alpha-r\bigr)\\
 &=2r-1-(2r^2-r-2)\alpha\\
 &=b-n\alpha.
\end{align*}
Since \(0<\alpha<1/2\), it follows that
\[
 0<b-n\alpha=\alpha^2(1-2\alpha)<\alpha.
\]
Thus \(b-1<n\alpha<b\) and
\(b<(n+1)\alpha<b+1\). We obtain
\begin{equation}\label{eq:ceil}
 \lceil n\alpha\rceil=b,\qquad
 \lceil(n+1)\alpha\rceil=b+1,\qquad
 f_{r,n}=L,\qquad f_{r,n+1}=L+2.
\end{equation}
The sequence \(f_{r,j}\) is strictly increasing, and \(f_{r,1}=2\).
Since \(L+2=2r^2+r-1\), the prefix in the theorem consists of
\(1\) followed by the first \(n+1\) terms \(f_{r,j}\).

Suppose a strict indecomposable chain has this prefix as its length
set. Let \(X\subsetneq Y\) be its terms of lengths \(L\) and \(L+2\).
There are \(n\) nonsimple terms through \(X\). Its source dimension
is at least \(n\), so for an integer \(u\ge0\) write
\[
 \dim X=(n+u,b-u).
\]
Lemma~\ref{lem:elementary}(ii) gives
\[
 n+u\le r(b-u),\qquad (r+1)u\le2.
\]
Because \(r+1\ge4\), \(u=0\), and \(\dim X=(n,b)\).

There are \(n+1\) nonsimple terms through \(Y\), so for an integer
\(v\ge0\) write
\[
 \dim Y=(n+1+v,b+1-v).
\]
The same dimension inequality gives
\[
 (r+1)v\le r+1,
\]
hence \(v=0\) or \(v=1\). If \(v=1\), then
\(\dim Y=(n+2,b)=(rb,b)\).
Lemma~\ref{lem:elementary}(ii) decomposes \(Y\) into \(b>1\)
nonzero summands. Thus \(v=0\), and
\[
 \dim Y=(n+1,b+1),\qquad \dim(Y/X)=(1,1).
\]
The quotient has a nonzero arrow tuple by
Lemma~\ref{lem:elementary}(i).
Proposition~\ref{prop:split} now makes the extension split, contrary
to indecomposability of \(Y\). This proves the finite-prefix
assertion.

Finally, \(\F_r\) is infinite and
\(f_{r,j}/j\to1+\alpha_r>1\); hence its complement in \(\N\) is
infinite. Apply Lemma~\ref{lem:prefix} to the forbidden prefix to
obtain both nonrealization assertions.
\end{proof}

For \(r=3\), \(\alpha_3=2-\varphi\) and
\(\lceil(2-\varphi)j\rceil=2j-\lfloor j\varphi\rfloor\).
Thus Theorem~\ref{thm:general} specializes to
Theorem~\ref{thm:main}, and its terminal length is \(20\).

% END ORIGINAL BODY fahr
\endgroup
\clearpage\part{Chen's question on Gabriel--Roiter maximality (2006)}
\begingroup
\StartPaper{chenmax}
\setlist{itemsep=3pt,topsep=5pt}
\let\theorem\chenmaxtheorem
\let\endtheorem\endchenmaxtheorem
\let\lemma\chenmaxlemma
\let\endlemma\endchenmaxlemma
\let\proposition\chenmaxproposition
\let\endproposition\endchenmaxproposition
\let\corollary\chenmaxcorollary
\let\endcorollary\endchenmaxcorollary
\let\definition\chenmaxdefinition
\let\enddefinition\endchenmaxdefinition
\let\question\chenmaxquestion
\let\endquestion\endchenmaxquestion
\let\example\chenmaxexample
\let\endexample\endchenmaxexample
\let\remark\chenmaxremark
\let\endremark\endchenmaxremark
\let\Hom\chenmaxHom
\let\End\chenmaxEnd
\let\im\chenmaxim
\let\id\chenmaxid
\let\rad\chenmaxrad
\let\supp\chenmaxsupp
\newcommand{\Npos}{\mathbb N_{>0}}
% BEGIN ORIGINAL BODY chenmax
\section{Introduction}\label{sec:intro}

We answer negatively a question of Chen concerning Gabriel--Roiter
maximality and almost split sequences with three indecomposable middle
summands.

The Gabriel--Roiter measure records the lengths occurring in chains of
indecomposable submodules. Its origin lies in the induction used by Roiter
in his proof of the first Brauer--Thrall theorem in 1968
\cite{Roiter68}. Gabriel expressed that induction in terms of a measure
\cite{Gabriel73}; Ringel subsequently developed its applications to general
Artin algebras \cite{Ringel05,RingelFoundation06}. The measure records
information about indecomposable submodules beyond composition length. In particular,
a shorter submodule can have larger measure than a longer submodule of
the same module.

A Gabriel--Roiter submodule of an indecomposable module is a proper
indecomposable submodule whose measure is maximal among the measures
of proper indecomposable submodules. Successively choosing such submodules
gives a Gabriel--Roiter filtration. The factor of a Gabriel--Roiter
inclusion is again indecomposable \cite{Ringel05}. These inclusions
therefore describe certain extensions with indecomposable terms, and their
relation to almost split sequences is a basic question in the subject.

Chen studied this relation for representation-finite hereditary algebras
in his 2006 dissertation \cite{Chen06} and in the subsequent article
\cite{Chen07}. Among his results are the orthogonality of a
Gabriel--Roiter submodule to its factor and a bound of three on the number
of isomorphism classes of Gabriel--Roiter submodules of an indecomposable
module in this setting. Ringel extended the orthogonality statement to
split representation-directed algebras using Hall polynomials
\cite{RingelChen06}. These results concern the submodules of a fixed
indecomposable module. Chen also asked how the possible targets of
Gabriel--Roiter inclusions can be detected from the almost split sequence
starting at their source.

An indecomposable module is called \emph{GR maximal} if it is isomorphic
to a Gabriel--Roiter submodule of no indecomposable module
\cite[Definition~3.1.4]{Chen06}. An algebra is
\emph{representation-directed} if there is no cycle of nonzero
nonisomorphisms between indecomposable modules. Chen's question is the
following.

\begin{question}[Chen, 2006 {\cite[Appendix~2, Question~3, p.~58]{Chen06}}]
\label{q:chen}
Let $A$ be a finite-dimensional representation-directed algebra over an
algebraically closed field, and let
\begin{equation}\label{eq:question}
0\longrightarrow T
 \xrightarrow{(f_1,f_2,f_3)^t}
 X_1\oplus X_2\oplus X_3
 \longrightarrow Y\longrightarrow0
\end{equation}
be an almost split sequence with three indecomposable middle summands.
If $T$ is isomorphic to a Gabriel--Roiter submodule of none of the $X_i$,
is $T$ GR maximal?
\end{question}

The case in which every $f_i$ is an epimorphism has a positive answer
\cite[Lemma~3.1.5]{Chen06}. More generally, Ringel proved that, if
$u:X\longrightarrow Z$ is a Gabriel--Roiter inclusion and
$(a_j):X\longrightarrow\bigoplus_j E_j$ is a minimal left almost split
map with indecomposable $E_j$, then some $a_j$ is a monomorphism and
there is an epimorphism $b:E_j\longrightarrow Z$ such that $ba_j$ is
a monomorphism \cite[Theorem~1.1]{Ringel10}. Thus the target of a
Gabriel--Roiter inclusion can be obtained as a quotient of an
indecomposable middle summand.

Chen's $D_5$ example
\cite[Section~3.4, pp.~42--43]{Chen06} contains an irreducible
monomorphism which is not a Gabriel--Roiter inclusion. In
\cite[Section~5(b)]{RingelNotes06}, Ringel gives an irreducible
monomorphism from a simple module to a module of length five whose
composites with suitable quotient maps are Gabriel--Roiter inclusions.
In each of these displayed examples, the source of the indicated
monomorphism has a single indecomposable middle summand in its almost
split sequence. The construction below realizes the quotient phenomenon
at a source with three indecomposable middle summands.

More recent work describes Gabriel--Roiter filtrations of thin
representations through their supporting subquivers
\cite{Krasula25}. A representation is thin when every vertex space has
dimension at most one. The modules used for our measure comparisons
are thin, and their submodules can be listed explicitly. The additional
point needed for Question~\ref{q:chen} is the determination of the
entire almost split sequence starting at the chosen module.

\begin{theorem}\label{thm:main}
Let $k$ be an algebraically closed field and let $n\geq6$ be an integer.
There is an orientation $Q_n$ of the Dynkin diagram $D_n$ and an
indecomposable projective $kQ_n$-module $T$ of length three such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the almost split sequence starting at $T$ has exactly three
pairwise nonisomorphic indecomposable middle summands;
\item $T$ is isomorphic to a Gabriel--Roiter submodule of none of those
summands;
\item $T$ is a Gabriel--Roiter submodule of an indecomposable module
of length four.
\end{enumerate}
Consequently, Question~\ref{q:chen} has a negative answer.
\end{theorem}

The proof gives explicit matrices for the sequence and verifies both
almost split properties. The measure calculation follows from the
complete submodule lattices of the modules involved.

\section{Conventions and Gabriel--Roiter measures}\label{sec:prelim}

Throughout, $k$ is an algebraically closed field.
All algebras and modules are finite-dimensional over $k$, and modules
are left modules. For a finite acyclic quiver $Q$, paths are multiplied so
that $\beta\alpha$ means first $\alpha$, then $\beta$. Thus a left
$kQ$-module is a representation which assigns a vector space $V_i$ to
each vertex and a linear map $V_\alpha:V_i\to V_j$ to each arrow
$\alpha:i\to j$. A morphism $h:V\to W$ consists of maps
$h_i:V_i\to W_i$ satisfying
\[
 h_jV_\alpha=W_\alpha h_i
 \qquad(\alpha:i\longrightarrow j).
\]
Kernels, cokernels, and exact sequences are computed at the vertices.

Write $\ell(V)$ for composition length and $\supp V=\{i:V_i\neq0\}$
for the support. The simple representation $S_i$ has space $k$ at
$i$ and zero at every other vertex. Since all simple $kQ$-modules
have dimension one,
\begin{equation}\label{eq:length}
 \ell(V)=\sum_i\dim_k V_i.
\end{equation}
Let $P_i=kQe_i$, where $e_i$ is the trivial path at $i$.
At a vertex $j$, the basis of $(P_i)_j$ is the set of paths from
$i$ to $j$. For a path $p$, write $V_p$ for the composite of its
arrow maps; for a trivial path, use the identity map.
A vector $v\in V_i$ determines a unique morphism
$P_i\to V$ by sending each path $p$ to $V_p(v)$. Consequently,
\begin{equation}\label{eq:projective-hom}
 \Hom(P_i,V)\simeq V_i.
\end{equation}
This description also proves that $P_i$ is projective, because
evaluation at a vertex preserves exact sequences.

For distinct finite subsets $I,J\subseteq\Npos$, put
\begin{equation}\label{eq:order}
 I<J\quad\Longleftrightarrow\quad \min(I\mathbin{\triangle}J)\in J,
\end{equation}
where $\triangle$ denotes symmetric difference. This is a total
order; equivalently, compare the indicator functions at their first
different entry, with the set containing that entry being larger.
In particular, a proper subset is smaller than the set containing it.

\begin{definition}\label{def:gr}
The \emph{Gabriel--Roiter measure} $\mu(V)$ of a nonzero module $V$
is the largest, in the order \eqref{eq:order}, of the sets
\[
 \{\ell(V_1),\ldots,\ell(V_r)\}
\]
arising from chains
\[
 0\subsetneq V_1\subsetneq\cdots\subsetneq V_r\subseteq V
\]
of nonzero indecomposable submodules. Set $\mu(0)=\varnothing$.
For indecomposable modules $X,V$, a proper inclusion
$X\subsetneq V$ is a \emph{Gabriel--Roiter inclusion}, or
\emph{GR inclusion}, if
\begin{equation}\label{eq:gr-inclusion}
 \mu(V)=\mu(X)\cup\{\ell(V)\}.
\end{equation}
Its image is a \emph{GR submodule}.
\end{definition}

Every nonzero module of finite length contains a simple submodule,
so the collection of chains is nonempty. The maximum exists because
every set in the definition is a subset of the finite set
$\{1,\ldots,\ell(V)\}$.

\begin{lemma}\label{lem:recursion}
A simple module has measure $\{1\}$. If $V$ is indecomposable and
nonsimple, then
\begin{equation}\label{eq:recursion}
 \mu(V)=
 \left(
 \max_{\substack{0\neq X\subsetneq V\\X\ {\rm indecomposable}}}
 \mu(X)
 \right)\cup\{\ell(V)\}.
\end{equation}
Hence an indecomposable proper submodule is a GR submodule exactly
when its measure is maximal among those of proper indecomposable
submodules.
\end{lemma}

\begin{proof}
The assertion for a simple module follows from its submodule lattice.
For indecomposable $V$, a chain ending in a proper submodule can be
extended by $V$. This strictly increases its set of lengths, since it
adds $\ell(V)$. A maximizing chain therefore ends in $V$.
If $V$ is nonsimple, it contains a simple submodule, and a chain
consisting only of $V$ is smaller than the chain formed by that simple
submodule and $V$. Thus a maximizing chain has a penultimate term
$X$, which is proper and indecomposable.

For any two sets whose entries are smaller than $\ell(V)$, adjoining
$\ell(V)$ to both preserves their order: their symmetric difference
is unchanged. The part of a maximizing chain before $V$ can therefore
be chosen to attain $\mu(X)$. Conversely, any chain attaining
$\mu(X)$ can be extended by $V$. Taking the maximum over $X$ proves
\eqref{eq:recursion}, and then \eqref{eq:gr-inclusion} gives the last
assertion.
\end{proof}

The measure is invariant under isomorphism, since an isomorphism
identifies submodule chains and their lengths. In particular, whether
an embedding $X\to V$ is a GR inclusion depends only on the
isomorphism classes of $X$ and $V$.

We also fix the almost split terminology. A \emph{section} is a map
having a left inverse; a \emph{retraction} is a map having a right
inverse. A map $f:T\to E$ is \emph{left almost split} if it is not
a section and every map from $T$ which is not a section factors
through $f$. It is \emph{left minimal} if $af=f$, for
$a\in\End(E)$, implies that $a$ is invertible. Right almost split
maps and right minimal maps are defined dually. An \emph{almost
split sequence} is a short exact sequence whose first map is
minimal left almost split and whose second map is minimal right
almost split.

\section{The representations}\label{sec:construction}

Fix $n\geq6$. Let $Q_n$ have vertices $0,1,\ldots,n-1$ and arrows
\begin{equation}\label{eq:quiver}
 3\longrightarrow0,\qquad
 0\longrightarrow1,\qquad
 0\longrightarrow2,\qquad
 3\longrightarrow4\longrightarrow5\longrightarrow\cdots
 \longrightarrow n-1.
\end{equation}
The last chain consists of the arrows $j\to j+1$ for
$3\leq j\leq n-2$. The underlying graph has a branching vertex at
$0$, two arms of length one, and one arm of length $n-3$; it is
$D_n$. Set $A=kQ_n$. A Dynkin path algebra is hereditary and
representation-directed
\cite[Section~1.4]{Chen06}\cite[Section~1]{RingelChen06}.

Define
\begin{equation}\label{eq:modules}
 T=P_0,\qquad P=P_3,\qquad U=P_4,\qquad
 L_1=T/S_1,\qquad L_2=T/S_2,\qquad M=P/U.
\end{equation}
The indicated copies of $S_1,S_2$ in $T$ and of $U$ in $P$ are
coordinate subrepresentations. Each representation in
Table~\ref{tab:modules} has space $k$ at every vertex of its support,
zero space elsewhere, and identity maps on arrows joining two
vertices of the support.

\begin{table}[ht]
\centering
\begin{tabular}{@{}ccl@{}}
\toprule
Module & Length & Support\\
\midrule
$T$   & $3$   & $\{0,1,2\}$\\
$P$   & $n$   & $\{0,1,\ldots,n-1\}$\\
$U$   & $n-4$ & $\{4,5,\ldots,n-1\}$\\
$L_1$ & $2$   & $\{0,2\}$\\
$L_2$ & $2$   & $\{0,1\}$\\
$M$   & $4$   & $\{3,0,1,2\}$\\
\bottomrule
\end{tabular}
\caption{The thin representations used in the construction.}
\label{tab:modules}
\end{table}

\begin{lemma}\label{lem:indecomp}
All six representations in Table~\ref{tab:modules} are indecomposable,
with endomorphism ring $k$. The modules $P,L_1,L_2$ are pairwise
nonisomorphic.
\end{lemma}

\begin{proof}
An endomorphism of any of the six representations is given by a
scalar at each vertex in its support. Commutativity along an identity
arrow equates the two endpoint scalars. Each support is connected,
so every scalar is the same. The endomorphism ring is therefore
$k$. A nontrivial direct sum decomposition would give an idempotent
different from $0$ and $1$, which is impossible in a field.
The supports of $P,L_1,L_2$ differ, so those three modules are
pairwise nonisomorphic.
\end{proof}

Let $i:T\hookrightarrow P$ be the natural inclusion, and let
$q_1:T\twoheadrightarrow L_1$ and $q_2:T\twoheadrightarrow L_2$
be the quotient maps. Put
\begin{equation}\label{eq:f}
 E=P\oplus L_1\oplus L_2,\qquad
 f=(i,q_1,q_2)^t:T\longrightarrow E.
\end{equation}

\section{The almost split sequence}\label{sec:ar}

\begin{lemma}\label{lem:hom}
The three summands of $E$ are pairwise Hom-orthogonal, and
\begin{equation}\label{eq:end-e}
 \Hom(E,T)=0,\qquad \End(E)=k\times k\times k.
\end{equation}
The map $f$ is a nonsplit monomorphism. Moreover,
\begin{equation}\label{eq:minimal-strong}
 af=f,\quad a\in\End(E)\qquad\Longrightarrow\qquad a=\id_E.
\end{equation}
\end{lemma}

\begin{proof}
Equation~\eqref{eq:projective-hom} gives
\[
 \Hom(P,T)=\Hom(P,L_1)=\Hom(P,L_2)=0,
\]
because all three targets have zero space at vertex $3$.

For a morphism $L_1\to T$ or $L_1\to P$, commutativity along
$0\to1$ forces the component at $0$ to vanish: the source is zero
at $1$, whereas the target arrow $0\to1$ is the identity.
Commutativity along $0\to2$ then forces the component at $2$ to
vanish. Thus $\Hom(L_1,T)=\Hom(L_1,P)=0$. Interchanging $1$ and
$2$ gives $\Hom(L_2,T)=\Hom(L_2,P)=0$. For a map $L_1\to L_2$,
the arrow $0\to1$ again forces the component at $0$ to vanish,
and the remaining components vanish. The reverse Hom space is
zero by the arrow $0\to2$.

These calculations and Lemma~\ref{lem:indecomp} prove
\eqref{eq:end-e}. The first component $i$ of $f$ is injective,
so $f$ is injective. A left inverse of $f$ would be a nonzero
element of $\Hom(E,T)$; hence $f$ is not a section. Finally,
each endomorphism of $E$ is diagonal, with one scalar on each
summand. All three components of $f$ are nonzero, so $af=f$
forces each scalar to be one. This proves
\eqref{eq:minimal-strong}.
\end{proof}

\begin{proposition}\label{prop:left-as}
The map $f$ is minimal left almost split.
\end{proposition}

\begin{proof}
Let $V$ be any representation of $Q_n$. Denote its relevant
arrow maps by
\[
 B:V_3\longrightarrow V_0,\qquad
 A_1:V_0\longrightarrow V_1,\qquad
 A_2:V_0\longrightarrow V_2.
\]
By \eqref{eq:projective-hom}, a morphism $h:T\to V$ is
determined by the vector $v=h_0(1)\in V_0$. Set
\[
 W=\im B+\ker A_1+\ker A_2\subseteq V_0.
\]
We first prove that
\begin{equation}\label{eq:section-criterion}
 h\text{ is a section}\quad\Longleftrightarrow\quad v\notin W.
\end{equation}

Suppose $v\notin W$. Choose a linear functional
$\lambda:V_0\to k$ with $\lambda(W)=0$ and $\lambda(v)=1$.
Such a functional exists by extending a basis of $W$ with $v$.
Since $\lambda$ vanishes on $\ker A_1$, the formula
$A_1(x)\mapsto\lambda(x)$ defines a linear functional on
$\im A_1$. Extend it to $\lambda_1:V_1\to k$. Similarly,
choose $\lambda_2:V_2\to k$ such that
\[
 \lambda_1A_1=\lambda=\lambda_2A_2.
\]
Use $\lambda,\lambda_1,\lambda_2$ as the components of a map
$r:V\to T$ at $0,1,2$, respectively, and zero at the other
vertices. The displayed equalities verify commutativity along
$0\to1$ and $0\to2$; commutativity along $3\to0$ follows
from $\lambda B=0$. The remaining arrows have zero target
spaces in $T$, so they also commute. Thus $r$ is a morphism.
Its composite with $h$ is the identity at $0,1,2$, since
$\lambda(v)=\lambda_1A_1(v)=\lambda_2A_2(v)=1$.
Hence $rh=\id_T$.

Conversely, if $r:V\to T$ satisfies $rh=\id_T$, put
$\lambda=r_0$. The arrow identities give
\[
 \lambda B=0,\qquad \lambda=r_1A_1=r_2A_2.
\]
Therefore $\lambda$ annihilates $W$, while $\lambda(v)=1$.
It follows that $v\notin W$, proving
\eqref{eq:section-criterion}.

Now suppose that $h$ is not a section. We can write
\[
 v=Bw+u_1+u_2,\qquad
 w\in V_3,\quad u_1\in\ker A_1,\quad u_2\in\ker A_2.
\]
The vector $w$ determines a map $H_P:P\to V$ whose
restriction to $T$ has value $Bw$ at vertex $0$.
The vector $u_1$ determines a map $H_1:L_1\to V$:
at $0$ send $1$ to $u_1$, and at $2$ send $1$ to
$A_2(u_1)$. The condition $A_1(u_1)=0$ verifies the
arrow to the missing vertex $1$. In the same way $u_2$
determines a map $H_2:L_2\to V$. Define
$H:E\to V$ by these three components. At vertex $0$,
\[
 (Hf)_0(1)=Bw+u_1+u_2=v.
\]
Maps from $T=P_0$ are determined by this value, so $Hf=h$.
Every nonsection from $T$ therefore factors through $f$.
Lemma~\ref{lem:hom} supplies the nonsplitting and minimality.
\end{proof}

Define a representation $Y$ by
\[
 Y_0=k^2,\qquad Y_j=k\quad(j\neq0),
\]
with maps
\begin{equation}\label{eq:y}
 Y_{3\to0}=\begin{pmatrix}1\\1\end{pmatrix},\qquad
 Y_{0\to1}=\begin{pmatrix}0&1\end{pmatrix},\qquad
 Y_{0\to2}=\begin{pmatrix}1&0\end{pmatrix},
\end{equation}
and identity maps on the long chain $3\to4\to\cdots\to n-1$.

\begin{lemma}\label{lem:exact}
There is a short exact sequence
\begin{equation}\label{eq:ar}
 0\longrightarrow T\xrightarrow{f}E\xrightarrow{g}Y
 \longrightarrow0.
\end{equation}
The module $Y$ is indecomposable and $\End(Y)=k$.
\end{lemma}

\begin{proof}
At vertex $0$, order the coordinates of $E_0$ according
to $P,L_1,L_2$ and define
\[
 g_0(p,a,b)=(p-a,p-b).
\]
At vertices $1$ and $2$, the coordinates come from
$(P,L_2)$ and $(P,L_1)$, respectively. Set
\[
 g_1(p,b)=p-b,\qquad g_2(p,a)=p-a.
\]
At every vertex $j\geq3$, put $g_j=\id_k$.

The arrow $3\to0$ of $E$ sends $t$ to $(t,0,0)$;
applying $g_0$ gives $(t,t)$, as required by
\eqref{eq:y}. The arrows $0\to1$ and $0\to2$ send
$(p,a,b)$ to $(p,b)$ and $(p,a)$, respectively. Applying
$g_1$ or $g_2$ therefore gives the second or first
coordinate of $g_0(p,a,b)$, respectively. The long-chain
arrows commute because all corresponding maps are
identities. Thus $g$ is a morphism.

At vertex $0$, the kernel of $g_0$ is
$\{(t,t,t):t\in k\}$, which is the image of $f_0$.
At $1$ and $2$, the kernel is the diagonal copy of
$k$ in $k^2$, again the image of the corresponding
component of $f$. At all remaining vertices, the
kernel is zero and $T_j=0$. Each $g_j$ is onto.
This proves \eqref{eq:ar}.

Let an endomorphism of $Y$ have matrix $C$ at $0$
and scalar $c_j$ at each $j\neq0$. The two outgoing
arrows at $0$ imply
\[
 (0\ \ 1)C=c_1(0\ \ 1),\qquad
 (1\ \ 0)C=c_2(1\ \ 0),
\]
so $C=\operatorname{diag}(c_2,c_1)$. The incoming
arrow gives
\[
 C\begin{pmatrix}1\\1\end{pmatrix}
 =c_3\begin{pmatrix}1\\1\end{pmatrix},
\]
hence $c_1=c_2=c_3$. Along the long chain,
$c_3=c_4=\cdots=c_{n-1}$. All endomorphisms are
therefore scalar. The same idempotent argument as in
Lemma~\ref{lem:indecomp} proves indecomposability.
\end{proof}

\begin{proposition}\label{prop:ar}
Sequence~\eqref{eq:ar} is almost split.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:left-as}, $f$ is minimal left
almost split. We prove the two corresponding assertions for $g$.

Let $h:V\to Y$ be a morphism which is not a retraction.
Its pullback along $g$ is the subrepresentation
\[
 F=\{(e,v)\in E\oplus V:g(e)=h(v)\}.
\]
Write $q:F\to E$ and $p:F\to V$ for the projections, and
let $j:T\to F$ be $j(t)=(f(t),0)$. Then
\[
 0\longrightarrow T\xrightarrow{j}F\xrightarrow{p}V
 \longrightarrow0
\]
is exact: $p$ is onto because $g$ is onto, and
$\ker p=\{(f(t),0):t\in T\}$.

Suppose that $j$ is not a section. The left almost
split property of $f$ yields $s:E\to F$ with $sf=j$.
Then $(qs)f=qj=f$, so \eqref{eq:minimal-strong} implies
$qs=\id_E$. Also $psf=pj=0$. Since $g$ is the cokernel
of $f$, there is a morphism $t:Y\to V$ satisfying
$tg=ps$. The pullback identity $gq=hp$ now gives
\[
 htg=hps=gqs=g.
\]
Surjectivity of $g$ implies $ht=\id_Y$, contradicting
the choice of $h$.

Thus $j$ is a section. Choose a left inverse $r:F\to T$.
Every $x\in F$ decomposes as $jr(x)+(x-jr(x))$, with the
second term in $\ker r$. Also $j(T)\cap\ker r=0$, since
$rj=\id_T$. Thus $F=j(T)\oplus\ker r$.
The restriction $p|_{\ker r}:\ker r\to V$ is injective:
an element of its kernel lies in $\ker p=j(T)$ and in $\ker r$.
It is onto: for $v\in V$, choose $x\in F$ with $p(x)=v$;
then $x-jr(x)\in\ker r$ and $p(x-jr(x))=v$.
Its inverse, followed by the inclusion in $F$, defines a morphism
$\sigma:V\to F$ with $p\sigma=\id_V$.
Consequently
\[
 g(q\sigma)=hp\sigma=h,
\]
which is the required factorization through $g$.
The map $g$ itself is not a retraction, since a splitting
of \eqref{eq:ar} would make $f$ a section. Hence $g$
is right almost split.

Finally, if $b\in\End(E)$ satisfies $gb=g$, then
$\im(b-\id_E)\subseteq\ker g=\im f$. There is therefore
a morphism $c:E\to T$ with $b-\id_E=fc$.
Equation~\eqref{eq:end-e} gives $c=0$, so $b=\id_E$.
Thus $g$ is right minimal, completing the proof.
\end{proof}

\section{Submodules and the measure comparison}\label{sec:measures}

A submodule $N$ of a representation $V$ satisfies
$N=\bigoplus_i e_iN$, so it is determined by the
subspaces $N_i\subseteq V_i$ at the vertices.
If $V$ is one of the thin representations in
Table~\ref{tab:modules}, then each $N_i$ is either
$0$ or $k$. Along an identity arrow, a nonzero source
space forces a nonzero target space. Conversely,
every such collection of spaces is a submodule.

\begin{lemma}\label{lem:submodules}
The complete list of nonzero proper indecomposable
submodules of $P$ is
\begin{equation}\label{eq:p-submodules}
 T,\quad S_1,\quad S_2,\quad P_j\quad(4\leq j\leq n-1).
\end{equation}
The complete list of nonzero proper indecomposable
submodules of $M$ is
\begin{equation}\label{eq:m-submodules}
 T,\quad S_1,\quad S_2.
\end{equation}
The copy of $T$ in $M$ is the image of $T\subset P$
under $P\twoheadrightarrow P/U$.
\end{lemma}

\begin{proof}
A submodule of $T$ which is nonzero at $0$ must be
nonzero at $1$ and $2$, and is therefore $T$.
Otherwise the spaces at $1$ and $2$ are independent
choices. Thus the full submodule list of $T$ is
\begin{equation}\label{eq:t-lattice}
 0,\quad S_1,\quad S_2,\quad S_1\oplus S_2,\quad T.
\end{equation}

The submodules of $U$ are
\begin{equation}\label{eq:u-lattice}
 0,\quad P_j\quad(4\leq j\leq n-1).
\end{equation}
Indeed, if $j$ is the first vertex with a nonzero
space, the arrows force every space from $j$ to
$n-1$ to be $k$. These are all the choices.

Every vertex of $P$ is reachable from $3$ by a path
of identity maps. A submodule of $P$ which is nonzero
at $3$ is therefore $P$. A proper submodule has zero
space at $3$. After removing $3$, its support lies
in the two disjoint components $\{0,1,2\}$ and
$\{4,\ldots,n-1\}$, with no arrow between them.
The restrictions to these components are
subrepresentations, and the submodule is their
direct sum. One restriction is a submodule in
\eqref{eq:t-lattice}, and the other is a submodule
in \eqref{eq:u-lattice}. Conversely, every such
direct sum is a proper submodule of $P$.
It is nonzero and indecomposable precisely in the
cases listed in \eqref{eq:p-submodules}.

The supports of $T$ and $U$ are disjoint, so
$T\cap U=0$, and the quotient map embeds $T$ in $M$.
The module $M$ has support $\{3,0,1,2\}$. A submodule
which is nonzero at $3$ propagates to all four
vertices, hence equals $M$. Its proper submodules
are therefore exactly the five submodules in
\eqref{eq:t-lattice}. This proves
\eqref{eq:m-submodules} and the final assertion.
\end{proof}

\begin{proposition}\label{prop:measures}
The measures of the modules in \eqref{eq:modules} are
\begin{align}
 \mu(T)&=\{1,3\},&
 \mu(U)&=\{1,2,\ldots,n-4\},\label{eq:measures-tu}\\
 \mu(P)&=\{1,2,\ldots,n-4,n\},&
 \mu(M)&=\{1,3,4\},\label{eq:measures-pm}\\
 \mu(L_1)&=\{1,2\},&
 \mu(L_2)&=\{1,2\}.\label{eq:measures-l}
\end{align}
The inclusion $T\subset M$ is a GR inclusion, whereas
no embedding of $T$ into $P$ is a GR inclusion.
\end{proposition}

\begin{proof}
The proper nonzero indecomposable submodules of $T$
are $S_1$ and $S_2$, both of measure $\{1\}$.
Since $\ell(T)=3$, Lemma~\ref{lem:recursion} gives
$\mu(T)=\{1,3\}$.

For $4\leq j\leq n-1$, the tail modules $P_s$ with
$j\leq s\leq n-1$ form the nested chain
\[
 0\subsetneq P_{n-1}\subsetneq\cdots
 \subsetneq P_j
\]
and have every length from $1$ to $n-j$. Each is
indecomposable by the connected-support argument
of Lemma~\ref{lem:indecomp}. Thus
\[
 \mu(P_j)=\{1,\ldots,n-j\}
 \qquad(4\leq j\leq n-1):
\]
this chain attains the full set of possible
lengths, and every other chain yields a subset
of that set. Taking $j=4$ gives the formula for $U$.

Because $n\geq6$, the sets $\mu(T)$ and $\mu(U)$
both contain $1$, while $2$ belongs to $\mu(U)$
and does not belong to $\mu(T)$. Consequently,
\begin{equation}\label{eq:key-inequality}
 \min\bigl(\mu(T)\mathbin{\triangle}\mu(U)\bigr)=2,
 \qquad \mu(T)<\mu(U).
\end{equation}
Every shorter tail $P_j$ has measure contained
properly in $\mu(U)$, and the simple submodules
have measure $\{1\}$. The list
\eqref{eq:p-submodules} therefore shows that $U$
has the greatest measure among the proper
indecomposable submodules of $P$. Adjoining
$\ell(P)=n$ proves the formula for $\mu(P)$.
In particular, every image of an embedding
$T\to P$ has measure strictly smaller than
$\mu(U)$, so it is not a GR submodule.

By \eqref{eq:m-submodules}, the only proper
indecomposable submodules of $M$ other than
$T$ are the two simples. Their measures are
smaller than $\{1,3\}$. Since $\ell(M)=4$,
\[
 \mu(M)=\mu(T)\cup\{4\}=\{1,3,4\},
\]
and $T\subset M$ is a GR inclusion. Finally,
$L_1$ has the submodule chain $0\subset S_2
\subset L_1$, and $L_2$ has the chain
$0\subset S_1\subset L_2$. Their measures are
therefore $\{1,2\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The algebra $A=kQ_n$ is representation-directed,
and $T=P_0$ is an indecomposable projective of
length three. Proposition~\ref{prop:ar} and
Lemma~\ref{lem:indecomp} give its almost split
sequence with exactly the three pairwise
nonisomorphic indecomposable middle summands
$P,L_1,L_2$. Proposition~\ref{prop:measures}
shows that $T$ is not isomorphic to a GR
submodule of $P$. Since
\[
 \ell(L_1)=\ell(L_2)=2<3=\ell(T),
\]
neither $L_1$ nor $L_2$ admits a submodule
isomorphic to $T$. On the other hand, $M$ is
indecomposable of length four and $T\subset M$
is a GR inclusion. Thus $T$ is not GR maximal,
which proves all three assertions.
\end{proof}

\begin{example}\label{ex:d6}
For $n=6$, the quiver is
\[
\begin{tikzcd}[column sep=1.8em,row sep=1.3em]
 &1\\
 &0 \arrow[u] \arrow[d]&3\arrow[l]\arrow[r]&4\arrow[r]&5\\
 &2
\end{tikzcd}
\]
and, in the vertex order $(0,1,2,3,4,5)$, the dimension vectors are
\[
 \dim T=(1,1,1,0,0,0),\qquad
 \dim U=(0,0,0,0,1,1),\qquad
 \dim Y=(2,1,1,1,1,1).
\]
Here
\[
 \mu(T)=\{1,3\},\quad
 \mu(U)=\{1,2\},\quad
 \mu(P)=\{1,2,6\},\quad
 \mu(M)=\{1,3,4\}.
\]
The tail module $U$ of length two supplies the entry $2$
which makes $\mu(U)$ larger than $\mu(T)$.
\end{example}

\begin{remark}
Within the construction \eqref{eq:quiver}--\eqref{eq:modules},
the bound $n\geq6$ is exactly the condition
$\ell(U)\geq2$. At $n=5$, the tail $U$ is simple,
$\mu(U)=\{1\}<\{1,3\}=\mu(T)$, and the same
submodule calculation gives $\mu(P)=\{1,3,5\}$.
In that case $T\subset P$ is a GR inclusion.
\end{remark}

% END ORIGINAL BODY chenmax
\endgroup
\clearpage\part{Chen's question on Gabriel--Roiter factors (2006)}
\begingroup
\StartPaper{chenfac}
\AddToHook{cmd/thebibliography/after}{\setlength{\itemsep}{3pt}}
\setlist{itemsep=3pt,topsep=5pt}
\let\theorem\chenfactheorem
\let\endtheorem\endchenfactheorem
\let\lemma\chenfaclemma
\let\endlemma\endchenfaclemma
\let\proposition\chenfacproposition
\let\endproposition\endchenfacproposition
\let\corollary\chenfaccorollary
\let\endcorollary\endchenfaccorollary
\let\definition\chenfacdefinition
\let\enddefinition\endchenfacdefinition
\let\remark\chenfacremark
\let\endremark\endchenfacremark
\let\Hom\chenfacHom
\let\End\chenfacEnd
\let\soc\chenfacsoc
\let\rad\chenfacrad
\let\im\chenfacim
\let\Der\chenfacDer
\let\Inn\chenfacInn
\let\diag\chenfacdiag
\let\ad\chenfacad
% BEGIN ORIGINAL BODY chenfac
\section{Introduction}\label{sec:introduction}

The Gabriel--Roiter measure compares modules through the composition
lengths occurring in chains of indecomposable submodules. Its origin is
the induction in Roiter's proof of the first Brauer--Thrall conjecture.
Gabriel gave the associated measure in his 1973 account
\cite{Gabriel1973}, and Ringel developed its use for general Artin
algebras in \cite{Ringel2005,Ringel2006}.
For an indecomposable module, a Gabriel--Roiter submodule is a proper
indecomposable submodule of maximal Gabriel--Roiter measure.
Its quotient is again indecomposable.
Thus Gabriel--Roiter inclusions produce short exact sequences whose
three nonzero terms are indecomposable.

The position of these quotients in the Auslander--Reiten quiver is a
separate question. For an indecomposable nonprojective module $N$, let
$\alpha(N)$ be the number of indecomposable direct summands, counted with
multiplicity, in the middle term of the almost split sequence ending at
$N$.
The question is motivated by results on irreducible maps.
In dual form, Krause's theorem states that the nonsimple cokernel
of an irreducible monomorphism has $\alpha=1$ if either its domain
or its codomain is indecomposable and the resulting short exact
sequence is not almost split \cite{Krause1994}.
Brenner removed the indecomposability requirement on the domain
and codomain \cite{Brenner2003}.

Chen considered the corresponding assertion for Gabriel--Roiter
inclusions and proved that $\alpha(N)=1$ for every non-injective
Gabriel--Roiter factor over a representation-finite hereditary algebra
\cite[Theorem~B]{ChenThesis}; see also \cite{ChenFinite}.
His examples over representation-directed algebras with zero relations
show that the hereditary hypothesis cannot simply be dropped
\cite[\S4.3]{ChenThesis}. In Appendix~2, Question~7 of his dissertation,
Chen asked whether the conclusion holds for either of the following
classes:
\begin{enumerate}[label=\textup{(\roman*)}]
\item representation-directed algebras admitting a quiver presentation
with only commutativity relations;
\item representation-infinite hereditary algebras.
\end{enumerate}
The field in that question is algebraically closed.

Chen subsequently gave a counterexample in the second class
\cite[Example following Theorem~4.1]{ChenTame}. It occurs for the
path algebra of the quiver
\[
1\longrightarrow2\longrightarrow4,\qquad
1\longrightarrow3\longrightarrow4,
\]
of type $\widetilde A_{2,2}$. A non-injective preinjective module of
dimension vector $(1,1,1,0)$, in the vertex order $(1,2,3,4)$,
is a Gabriel--Roiter factor and has
$\alpha=2$. His broader results show that, over a fixed tame hereditary
algebra, all but finitely many Gabriel--Roiter factors have
indecomposable middle terms. For the types
$\widetilde E_6,\widetilde E_7,\widetilde E_8$, the conclusion holds for
every non-injective Gabriel--Roiter factor
\cite[Theorems~4.1, 4.3 and 4.7]{ChenTame}.

Further work relates Gabriel--Roiter inclusions to irreducible maps and
to the structure of their factors. Ringel proved that, if $X$ is a
Gabriel--Roiter submodule of $Y$, there are an indecomposable module
$Z$, an irreducible monomorphism $X\to Z$, and an epimorphism
$Z\to Y$ whose composition is a Gabriel--Roiter inclusion
\cite[Theorem~A]{Ringel2010}. Krasula studied generalized
Gabriel--Roiter measures and thin representations
\cite{Krasula2025}. In the tame hereditary setting, Sz\'ant\'o proved
that a Gabriel--Roiter inclusion between exceptional modules has an
exceptional factor, apart from the preprojective Kronecker case
\cite{Szanto2025,SzantoCorrection}.
Here an exceptional module is an indecomposable module with no
self-extensions.

We answer the first case of Chen's question.

\begin{theorem}\label{thm:main}
For every algebraically closed field $k$, there is a
fifteen-dimensional representation-directed incidence $k$-algebra $A$,
presented by a six-vertex quiver and two commutativity relations, with
the following property. An indecomposable $A$-module $M$ of length four
has a simple Gabriel--Roiter submodule $U$ such that $N=M/U$ is
non-injective and its almost split sequence has exactly two
nonisomorphic indecomposable middle summands. In particular,
$N$ has length three and $\alpha(N)=2$.
\end{theorem}

Together with Chen's hereditary example, Theorem~\ref{thm:main} gives
negative answers for both classes in Question~7. The construction uses
two commuting squares. Its representation-directedness follows from
the classical criterion for strongly simply connected algebras and an
explicit positive definite Tits form. The Gabriel--Roiter inclusion
is determined by the full submodule structure of $M$. We prove both
almost split factorization properties by writing the required maps
for an arbitrary finite-dimensional module.

\section{Conventions}\label{sec:conventions}

Throughout, $k$ is an algebraically closed field. Algebras and modules
are finite dimensional over $k$, and modules are left modules. Paths
are composed from right to left. Thus an arrow $a:i\to j$ acts as a
linear map from the space at $i$ to the space at $j$.
The simple module at vertex $i$ is denoted by $S_i$.
For the basic algebras used below, every simple module is
one dimensional; consequently the composition length $|V|$ of a
module $V$ is the sum of the entries of its dimension vector.
The socle $\soc V$ is the sum of its simple submodules.

We use the finite-set form of the Gabriel--Roiter measure. For distinct
finite subsets $F,G\subseteq\mathbb N_{>0}$, set $F<G$ if the smallest
element of the symmetric difference $(F\setminus G)\cup(G\setminus F)$
belongs to $G$. For a nonzero module $V$, the measure $\mu(V)$ is the
maximum of $\{|V_1|,\ldots,|V_t|\}$ over chains
$0\ne V_1\subsetneq\cdots\subsetneq V_t\subseteq V$
of indecomposable submodules.
The maximum exists, since all these sets
are contained in $\{1,\ldots,|V|\}$. Put $\mu(0)=\varnothing$.
If $V$ is indecomposable, a proper nonzero indecomposable submodule
$U$ is a \emph{Gabriel--Roiter submodule} if
\[
\mu(V)=\mu(U)\cup\{|V|\}.
\]
The inclusion is a \emph{Gabriel--Roiter inclusion}, and its quotient
is called a \emph{Gabriel--Roiter factor}.

A morphism is a \emph{section} if it has a left inverse and a
\emph{retraction} if it has a right inverse.
A morphism $f$ is \emph{irreducible} if it is neither a section nor
a retraction and every factorization $f=vu$ has $u$ a section
or $v$ a retraction.
A morphism $r:E\to N$ is
\emph{right almost split} if it is not a retraction and every morphism
$W\to N$ which is not a retraction factors through $r$. It is
\emph{right minimal} if every $t\in\End_A(E)$ satisfying $rt=r$
is an automorphism. Dually, $i:K\to E$ is \emph{left almost split}
if it is not a section and every morphism $K\to Y$ which is not a
section factors through $i$. A short exact sequence with left and
right maps of these two kinds is an \emph{almost split sequence}.
These conventions agree with \cite[Chapter~V]{ARS}.

An algebra is \emph{representation-directed} if its category of
indecomposable modules has no cycle of nonzero nonisomorphisms.
This is the meaning of \emph{directed} in Chen's question.

\section{The algebra}\label{sec:algebra}

Let $Q$ have vertices $0,1,2,3,4,5$ and arrows
\begin{equation}\label{eq:arrows}
\begin{gathered}
a:0\to1,\qquad b:1\to2,\qquad c:1\to3,\\
d:0\to4,\qquad e:4\to2,\qquad
f:0\to5,\qquad g:5\to3.
\end{gathered}
\end{equation}
The quiver and its relations are
\[
\begin{tikzpicture}[>=Stealth,baseline=(current bounding box.center),
  every node/.style={inner sep=2pt},scale=0.95]
\node (v0) at (0,2.3) {$0$};
\node (v4) at (-2,1.15) {$4$};
\node (v1) at (0,1.15) {$1$};
\node (v5) at (2,1.15) {$5$};
\node (v2) at (-1.35,0) {$2$};
\node (v3) at (1.35,0) {$3$};
\draw[->] (v0)--node[left]{$d$}(v4);
\draw[->] (v0)--node[right]{$a$}(v1);
\draw[->] (v0)--node[right]{$f$}(v5);
\draw[->] (v4)--node[left]{$e$}(v2);
\draw[->] (v1)--node[right]{$b$}(v2);
\draw[->] (v1)--node[left]{$c$}(v3);
\draw[->] (v5)--node[right]{$g$}(v3);
\end{tikzpicture}
\qquad ba=ed,\quad ca=gf.
\]
Set
\begin{equation}\label{eq:algebra}
A=kQ/(ba-ed,\ ca-gf).
\end{equation}

The only paths of length two are $ba,ed,ca,gf$, and there are no
paths of length three. The relation ideal is therefore the
two-dimensional space spanned by $ba-ed$ and $ca-gf$.
The residue classes of the six vertex paths, the seven arrows,
$ba$ and $ca$ form a basis of $A$, so $\dim_k A=6+7+2=15$.
Both $ba=ed$ and $ca=gf$ remain nonzero in $A$.
The ideal is generated by two differences of nonzero parallel paths,
as required for a presentation with only commutativity relations.

Let $P$ be the poset whose cover relations are the arrows in
\eqref{eq:arrows}. Its minimum is $0$. Besides equality and the
seven cover relations, its only comparable pairs are $0<2$ and
$0<3$. For each $i\le j$, write $p_{ij}$ for the common path class
from $i$ to $j$, and put $p_{ii}=e_i$, the trivial path at $i$.
These elements form a basis and satisfy
\[
p_{j\ell}p_{ij}=p_{i\ell}\quad(i\le j\le\ell);
\]
products with mismatched intermediate vertices are zero.
This identifies $A$ with the incidence algebra of $P$, with the
specified path-composition convention.

\subsection{Derivations of full subcategories}

For a subset $V$ of the vertices, put $e_V=\sum_{i\in V}e_i$.
The algebra $C=e_VAe_V$ has identity $e_V$ and interval basis $p_{ij}$
with $i,j\in V$ and $i\le j$. A full subcategory is called \emph{convex}
if every vertex on a path between two of its vertices also belongs
to it.
The first Hochschild cohomology is
\[
H^1(C,C)=\Der_k(C)/\Inn(C),
\]
where $\Der_k(C)$ denotes the $k$-linear derivations and $\Inn(C)$
the derivations $\ad(h):x\mapsto hx-xh$ for $h\in C$.

\begin{lemma}\label{lem:derivations}
For every full subcategory $C=e_VAe_V$, one has $H^1(C,C)=0$.
\end{lemma}
\begin{proof}
The assertion for $V=\varnothing$ is immediate. Suppose $V\ne\varnothing$
and let $\delta:C\to C$ be a derivation. Set
\[
h=\sum_{i\in V}\delta(e_i)e_i.
\]
Differentiating $e_j^2=e_j$ and $e_je_i=0$ for $i\ne j$ gives
\[
e_j\delta(e_j)e_j=0,\qquad
e_j\delta(e_i)=-\delta(e_j)e_i\quad(i\ne j).
\]
It follows that
\[
he_j=\delta(e_j)e_j,\qquad
e_jh=-\delta(e_j)(e_V-e_j),\qquad
he_j-e_jh=\delta(e_j).
\]
After subtracting the inner derivation $\ad(h)$, we may assume
that $\delta(e_i)=0$ for all $i\in V$.

For $i<j$ in $V$, the space $e_jCe_i$ is one dimensional.
The normalized derivation preserves this space, so
\[
\delta(p_{ij})=\lambda_{ij}p_{ij}
\]
for a scalar $\lambda_{ij}\in k$. Applying the derivation to
$p_{j\ell}p_{ij}=p_{i\ell}$ yields
\begin{equation}\label{eq:lambda}
\lambda_{i\ell}=\lambda_{ij}+\lambda_{j\ell}
\qquad(i<j<\ell,\ i,j,\ell\in V).
\end{equation}
It suffices to find scalars $u_i$ with
$\lambda_{ij}=u_j-u_i$: the derivation will then be
$\ad(\sum_{i\in V}u_ie_i)$.

If $0\in V$, choose $u_0=0$ and $u_i=\lambda_{0i}$ for
$i\ne0$. The element $0$ is below every vertex of $V$.
Equation~\eqref{eq:lambda} gives
$\lambda_{ij}=\lambda_{0j}-\lambda_{0i}=u_j-u_i$
when $i\ne0$, and the pairs starting at $0$ satisfy the same
identity by definition.

If $0\notin V$, the undirected graph of comparable distinct
vertices is a subforest of the path $4-2-1-3-5$.
On each component, assign value zero to one vertex and extend
the values along its edges by the rule
$u_j-u_i=\lambda_{ij}$ for $i<j$. A tree has a unique path
between any two vertices, so these assignments are consistent.
These edges are all the comparable distinct pairs in $V$.
Thus the same identity holds for every interval basis element.
Every derivation is inner.
\end{proof}

\subsection{The Tits form}

The Tits form of a triangular bound-quiver algebra has one
negative term for each arrow and one positive term for each
minimal relation, with the corresponding source and target.
For \eqref{eq:algebra}, writing $x=(x_0,\ldots,x_5)\in\mathbb R^6$, this gives
\begin{equation}\label{eq:tits}
\begin{split}
q_A(x)={}&\sum_{i=0}^5x_i^2
-x_0x_1-x_1x_2-x_1x_3-x_0x_4-x_4x_2-x_0x_5-x_5x_3\\
&+x_0x_2+x_0x_3,
\end{split}
\end{equation}
as in \cite[pp.~103--104]{Skowronski1997}.

\begin{lemma}\label{lem:positive}
The integral form $q_A$ is positive definite over $\mathbb R$.
\end{lemma}
\begin{proof}
In the vertex order $(0,1,2,3,4,5)$, write
$q_A(x)=\frac12x^{\mathsf t}Sx$, where
\[
S=
\begin{pmatrix}
2&-1&1&1&-1&-1\\
-1&2&-1&-1&0&0\\
1&-1&2&0&-1&0\\
1&-1&0&2&0&-1\\
-1&0&-1&0&2&0\\
-1&0&0&-1&0&2
\end{pmatrix}.
\]
The following exact factorization exhibits its positivity:
\[
S=L\Delta L^{\mathsf t},\qquad
\Delta=\diag\left(2,\frac32,\frac43,1,1,\frac34\right),
\]
where
\[
L=
\begin{pmatrix}
1&0&0&0&0&0\\
-\frac12&1&0&0&0&0\\
\frac12&-\frac13&1&0&0&0\\
\frac12&-\frac13&-\frac12&1&0&0\\
-\frac12&-\frac13&-\frac12&0&1&0\\
-\frac12&-\frac13&\frac14&-\frac12&-\frac12&1
\end{pmatrix}.
\]
Multiplication gives the displayed matrix $S$.
The matrix $L$ is invertible and every diagonal entry of $\Delta$ is positive.
Consequently $x^{\mathsf t}Sx>0$ for every nonzero real vector $x$.
\end{proof}

\begin{proposition}\label{prop:directed}
The algebra $A$ is representation-directed.
\end{proposition}
\begin{proof}
The quiver is acyclic, so $A$ is triangular.
Lemma~\ref{lem:derivations} applies in particular to every full
convex subcategory. By \cite[Proposition~2.1]{Skowronski1997},
$A$ is strongly simply connected.
The classical finite-type criterion then applies: a strongly
simply connected algebra is representation-finite if and only if
its Tits form is weakly positive
\cite{Bongartz1983,Bongartz1984}; see also
\cite[p.~105]{Skowronski1997}.
Here weak positivity means positivity on every nonzero vector
with nonnegative integer entries, which follows from
Lemma~\ref{lem:positive}.

For a representation-finite simply connected algebra, the
Auslander--Reiten quiver has no oriented cycle
\cite[p.~100]{Skowronski1997}. In finite type, the strong simple
connectedness just established is the same simple connectedness
used in this statement \cite[pp.~100, 105]{Skowronski1997}.
The duality $\Hom_k(-,k)$ between finite-dimensional left and
right modules reverses the arrows of almost split sequences,
so acyclicity is unchanged by the right-module convention in
that reference.
To pass from the quiver to the module-category definition, let
$T=\bigoplus_{j=1}^{s}T_j$ contain one representative of each
indecomposable module, and set $B=\End_A(T)$ and
$J=\rad B$, the Jacobson radical of $B$.
The finite-dimensional algebra $B$ has $J^m=0$ for some $m$.
Choose lifts of a basis of $J/J^2$, separately in each component
from $T_i$ to $T_j$, and let $H$ be their $k$-span.
These lifts are irreducible maps
\cite[Chapter~V]{ARS}, and $J=H+J^2$.
For each $r\ge1$, expansion of a product of $r$ elements of $J$
gives $J^r=H^r+J^{r+1}$, where $H^r$ denotes the span of products
of $r$ elements of $H$. Iterating and using $J^m=0$ yields
\[
J=H+H^2+\cdots+H^{m-1}.
\]
Every nonzero nonisomorphism between indecomposable modules is
a component of $J$, so it is a sum of compositions of these
irreducible maps. At least one composition is nonzero and
therefore gives an oriented path in the Auslander--Reiten
quiver with the same endpoints. A cycle of nonzero
nonisomorphisms would yield an oriented closed walk in that quiver,
contrary to its acyclicity. Hence $A$ is representation-directed.
\end{proof}

\section{The Gabriel--Roiter factor}\label{sec:factor}

The four modules needed in the construction are given in
Table~\ref{tab:modules}. At a vertex in the support, the space is
$k$; outside the support it is zero. Each arrow whose two endpoints
belong to the support acts as the identity, and all other arrows
act as zero. The module denoted by $I_2$ is the indecomposable
injective $D(e_2A)$, where $D=\Hom_k(-,k)$: its support consists
of the vertices from which there is a path to $2$.
Indeed, $e_2Ae_i$ is one dimensional precisely for
$i\in\{0,1,2,4\}$, and multiplication of the interval basis
gives the stated identity arrow maps after dualizing.

\begin{table}[ht]
\centering
\begin{tabular}{@{}ccl@{}}
\toprule
Module & Support & Dimension vector in the order $(0,1,2,3,4,5)$\\
\midrule
$M$   & $\{0,1,4,5\}$   & $(1,1,0,0,1,1)$\\
$N$   & $\{0,1,4\}$     & $(1,1,0,0,1,0)$\\
$I_2$ & $\{0,1,2,4\}$   & $(1,1,1,0,1,0)$\\
$K$   & $\{0,1,2,4,5\}$ & $(1,1,1,0,1,1)$\\
\bottomrule
\end{tabular}
\caption{The modules in the counterexample.}\label{tab:modules}
\end{table}

For $M$ and $N$, all paths to $2$ or $3$ act as zero.
For $I_2$ and $K$, both paths from $0$ to $2$ act as the
identity and both paths from $0$ to $3$ act as zero.
Thus all four representations satisfy the relations.
Their supports are connected through nonzero arrow maps.
An endomorphism is scalar at each nonzero vertex, and naturality
equates the scalars at the endpoints of each such arrow.
Consequently
\begin{equation}\label{eq:end}
\End_A(M)=\End_A(N)=\End_A(I_2)=\End_A(K)=k.
\end{equation}
Each module is therefore indecomposable.

\begin{proposition}\label{prop:gr}
The submodule $S_5\subset M$ is a Gabriel--Roiter submodule.
Its quotient is $N$, and $N$ is non-injective.
\end{proposition}
\begin{proof}
Let $L\subseteq M$. Since every nonzero vertex space of $M$ is
one dimensional, each $L_i$ is either zero or $k$.
If $L_0=k$, the identity maps on $a,d,f$ force
$L_1=L_4=L_5=k$, so $L=M$. Every proper submodule is
therefore contained in $S_1\oplus S_4\oplus S_5$.
This module is semisimple, with pairwise nonisomorphic simple
summands. The nonzero proper indecomposable submodules of $M$
are precisely $S_1,S_4,S_5$.
The definition of the measure gives
$\mu(M)=\{1,4\}$ and $\mu(S_5)=\{1\}$.
Thus $S_5\subset M$ is a Gabriel--Roiter inclusion.
Taking the quotient removes the space at $5$ and gives $N$.

In $N$, the maps on $a$ and $d$ are injective, while the spaces
at $1$ and $4$ are killed by every outgoing arrow.
Hence $\soc N=S_1\oplus S_4$.
An indecomposable injective over a finite-dimensional basic algebra
is the injective envelope of a simple module and has simple socle.
Since $N$ is indecomposable by \eqref{eq:end}, its two simple socle
summands show that it is not injective.
\end{proof}

\section{The almost split sequence}\label{sec:almostsplit}

Let $p:M\to N$ and $q:I_2\to N$ be the natural quotient maps.
Set $E=M\oplus I_2$ and $r=(p,-q):E\to N$.
Define $i:K\to E$ at the common support vertices $0,1,4$ by
the column $(1,1)^{\mathsf t}$, at $2$ by the identity into the
$I_2$ summand, and at $5$ by the identity into the $M$ summand.

\begin{theorem}\label{thm:sequence}
The sequence
\begin{equation}\label{eq:sequence}
0\longrightarrow K\xrightarrow{i}M\oplus I_2
\xrightarrow{(p,-q)}N\longrightarrow0
\end{equation}
is almost split. In particular, $\alpha(N)=2$.
\end{theorem}
\begin{proof}
\noindent\emph{Exactness.}
At vertices $0,1,4$, the sequence is
\[
0\longrightarrow k
\xrightarrow{\binom11}k^2
\xrightarrow{(1,-1)}k\longrightarrow0.
\]
At $2$ and $5$ it is $0\to k\xrightarrow{1}k\to0$;
at $3$ every space is zero.
The arrows $a,d$ preserve the two common coordinates of $E$,
the arrows $b,e$ project to the second coordinate, and $f$
projects to the first coordinate. They carry the specified
components of $i$ to the required components; $c,g$ have zero
target. The maps $i,r$ are thus module morphisms and the
sequence is exact at every vertex.

\smallskip
\noindent\emph{Non-splitting and minimality.}
The arrow equations give
\begin{equation}\label{eq:homzero}
\Hom_A(N,M)=\Hom_A(N,I_2)=
\Hom_A(M,I_2)=\Hom_A(I_2,M)=0.
\end{equation}
For a map $N\to M$, naturality on $f$ forces its component at
$0$ to vanish, and $a,d$ then force the components at $1,4$
to vanish. For $N\to I_2$, the arrows $b,e$ force the
components at $1,4$ to vanish, and $a$ then forces the
component at $0$ to vanish.
For $M\to I_2$, the arrow $b$ first forces the component at
$1$ to vanish; $a,d$ then force those at $0,4$ to vanish.
For $I_2\to M$, the arrow $f$ first forces the component at
$0$ to vanish; $a,d$ then force those at $1,4$ to vanish.
In each case all other components have zero source or target.
This proves \eqref{eq:homzero}.

In particular $\Hom_A(N,E)=0$, so $r$ has no right inverse.
The sequence does not split, and $N$ is nonprojective.
Equations~\eqref{eq:end} and \eqref{eq:homzero} also imply
$\End_A(E)=k\oplus k$.
If $t\in\End_A(E)$ satisfies $rt=r$, its two scalar components
$\lambda,\eta$ satisfy $\lambda p=p$ and $\eta q=q$.
Both quotient maps are nonzero, so
\begin{equation}\label{eq:strongminimal}
rt=r\quad\Longrightarrow\quad t=1_E.
\end{equation}
Thus $r$ is right minimal.

\smallskip
\noindent\emph{Right almost split property.}
Let $W$ be an arbitrary finite-dimensional $A$-module.
Denote its arrow maps by $a_W,\ldots,g_W$, so that
\[
b_Wa_W=e_Wd_W,\qquad c_Wa_W=g_Wf_W.
\]
Let $h:W\to N$ be a morphism which is not a retraction.
Its only possibly nonzero components are the linear
functionals $h_0,h_1,h_4$, with
\begin{equation}\label{eq:h}
h_1a_W=h_0=h_4d_W.
\end{equation}
We claim that $h_0$ vanishes on
\[
L_W=\ker f_W\cap\ker(b_Wa_W)\subseteq W_0.
\]
Otherwise choose $z\in L_W$ with $h_0(z)=1$.
Define $s:N\to W$ by
\[
s_0(1)=z,\qquad s_1(1)=a_Wz,\qquad s_4(1)=d_Wz,
\]
with all remaining components zero.
Naturality on $a,d$ follows from the definition. On $f,b,e,c$
the required identities are, respectively,
\[
f_Wz=0,\qquad b_Wa_Wz=0,\qquad
e_Wd_Wz=b_Wa_Wz=0,\qquad
c_Wa_Wz=g_Wf_Wz=0.
\]
They follow from $z\in L_W$ and the two relations.
The identity on $g$ is zero on both sides.
Hence $s$ is a module morphism, and \eqref{eq:h} gives
$hs=1_N$, a contradiction.

The linear map
\[
W_0\longrightarrow W_5\oplus W_2,\qquad
z\longmapsto(f_Wz,b_Wa_Wz)
\]
has kernel $L_W$. Since $h_0$ vanishes on that kernel,
it induces a functional on the image. Extend a basis of the
image to a basis of $W_5\oplus W_2$ and extend the functional.
There are consequently functionals
$u\in W_5^*=\Hom_k(W_5,k)$ and $v\in W_2^*=\Hom_k(W_2,k)$
such that
\begin{equation}\label{eq:functionals}
h_0=uf_W+vb_Wa_W.
\end{equation}
Define $x:W\to I_2$ by
\[
x_0=-vb_Wa_W,\qquad x_1=-vb_W,\qquad
x_2=-v,\qquad x_4=-ve_W,
\]
and set its other components to zero.
Its nontrivial arrow equations are
\[
x_1a_W=x_0,\qquad x_2b_W=x_1,\qquad
x_4d_W=x_0,\qquad x_2e_W=x_4.
\]
The third uses $e_Wd_W=b_Wa_W$, and the other three follow
by substitution. Thus $x$ is a module morphism.
Define $m:W\to M$ by
\[
m_0=uf_W,\qquad m_1=h_1-vb_W,\qquad
m_4=h_4-ve_W,\qquad m_5=u,
\]
with its other components zero.
Using \eqref{eq:h}, \eqref{eq:functionals} and the relations,
we obtain
\[
\begin{aligned}
m_1a_W&=h_0-vb_Wa_W=uf_W=m_0,\\
m_4d_W&=h_0-ve_Wd_W=uf_W=m_0,\\
m_5f_W&=uf_W=m_0.
\end{aligned}
\]
These are all its nontrivial arrow equations, so $m$ too is
a module morphism. At vertices $0,1,4$ we have
$m_i-x_i=h_i$, and the other target spaces of $N$ are zero.
It follows that
\[
r\binom{m}{x}=pm-qx=h.
\]
This proves the required factorization for every non-retraction
$h$, and hence proves that $r$ is right almost split.

\smallskip
\noindent\emph{Left almost split property.}
Let $j:K\to Y$ be a morphism which is not a section.
Its pushout along $i$ is the module
\[
E'=(E\oplus Y)/\{(i(w),-j(w)):w\in K\}.
\]
Define $t(e)=[e,0]$, $i'(y)=[0,y]$, and
$r'([e,y])=r(e)$.
The last map is well defined because $ri=0$, and it is surjective.
If $i'(y)=0$, then $(0,y)=(i(w),-j(w))$ for some $w$;
injectivity of $i$ gives $w=0$ and $y=0$.
If $r'([e,y])=0$, write $e=i(w)$; then
$[e,y]=[0,y+j(w)]$ belongs to the image of $i'$.
Thus
\[
0\longrightarrow Y\xrightarrow{i'}E'
\xrightarrow{r'}N\longrightarrow0
\]
is exact, and $ti=i'j$, $r't=r$, $r'i'=0$.
If $r'$ were not a retraction, the right almost split
property of $r$ would give $z:E'\to E$ with $rz=r'$.
Then $rzt=r$, so \eqref{eq:strongminimal} gives $zt=1_E$.
Since $rzi'=0$, the map $zi'$ factors through the kernel
$i:K\to E$: write $zi'=i\beta$ for $\beta:Y\to K$.
It follows that
\[
i\beta j=zi'j=zti=i,
\]
and injectivity of $i$ gives $\beta j=1_K$, a contradiction.
Therefore the pushout sequence splits.
Choose $s':N\to E'$ with $r's'=1_N$.
Since $r'(1_{E'}-s'r')=0$, there is a map $\gamma:E'\to Y$
with $i'\gamma=1_{E'}-s'r'$. Composing with $i'$ and using
its injectivity gives $\gamma i'=1_Y$.
Then $(\gamma t)i=\gamma i'j=j$, so $j$ factors through $i$.
Since \eqref{eq:sequence} does not split, $i$ is not itself
a section. This proves that $i$ is left almost split.

The sequence is therefore almost split.
By \eqref{eq:end}, $M$ and $I_2$ are indecomposable.
Their supports differ, so they are nonisomorphic.
Their direct sum is the domain of the right minimal
right almost split map $r$, and hence $\alpha(N)=2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The algebra \eqref{eq:algebra} has dimension fifteen and only
commutativity relations, and is representation-directed by
Proposition~\ref{prop:directed}.
Proposition~\ref{prop:gr} gives the Gabriel--Roiter inclusion
$U=S_5\subset M$ and its non-injective length-three quotient.
Theorem~\ref{thm:sequence} gives its two indecomposable middle
summands.
\end{proof}

% END ORIGINAL BODY chenfac
\endgroup
\clearpage\part{Local--global uniqueness for quartic functors (2002)}
\begingroup
\StartPaper{drozd}
\let\theorem\drozdtheorem
\let\endtheorem\enddrozdtheorem
\let\lemma\drozdlemma
\let\endlemma\enddrozdlemma
\let\proposition\drozdproposition
\let\endproposition\enddrozdproposition
\let\Nat\drozdNat
\let\End\drozdEnd
\let\im\drozdim
\let\rank\drozdrank
\let\id\drozdid
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\fab}{\mathsf{fab}}
\newcommand{\fgab}{\mathsf{ab}}
\newcommand{\Pol}{\mathcal P}
% BEGIN ORIGINAL BODY drozd
\section{Introduction}\label{sec:introduction}

Let $\fab$ be the category of finitely generated free abelian groups,
and let $\fgab$ be the category of finitely generated abelian groups.
We consider reduced functors $H:\fab\to\fgab$, meaning $H(0)=0$,
with polynomial degree
defined by the vanishing of cross-effects in the sense of
Eilenberg--Mac Lane \cite{EML1954}.
Write $\Pol_d$ for the category of these functors of degree at most $d$,
with natural transformations as morphisms. The cross-effect convention
is recalled in Section~\ref{sec:universal}.

The cross-effects record the parts of a functor's value on a direct sum
that depend on several summands simultaneously. They make it possible
to study nonadditive functors by linear maps between abelian groups.
Passi \cite{Passi1969} studied the polynomial functors obtained from
successive powers of the augmentation ideal of an integral group ring;
the augmentation ideal modulo its $(d+1)$st power has degree $d$
for $d\geq1$.
Baues, Dreckmann, Franjou and Pirashvili \cite{BDFP2001}
gave a description of polynomial functors on free abelian groups by
diagrams of cross-effects and relations between their structure maps,
using nonlinear Mackey functors on finite sets and surjections.

Drozd's classification of finitely generated quadratic modules
\cite{Drozd2001} uses integral orders and matrix problems. His subsequent
work on cubic functors \cite{Drozd2003} shows that their general
classification is wild, while also describing several special classes,
including torsion-free cubic modules. An arithmetic consequence is a
local--global isomorphism theorem.
For a prime $p$, put
\[
 \Z_{(p)}=\{a/b\in\Q:p\nmid b\},
 \qquad H_{(p)}(A)=H(A)\otimes_{\Z}\Z_{(p)}.
\]
Two integral polynomial functors belong to the same \emph{genus}
if their localizations are naturally isomorphic at every prime.
Drozd's Corollary~6.3(1) asserts that each genus in $\Pol_3$
consists of one isomorphism class:
\[
 H\simeq K
 \quad\Longleftrightarrow\quad
 H_{(p)}\simeq K_{(p)}\ \text{for every prime }p.
\]
Immediately after that corollary, he suggests that the analogous
statement fails in degree four. This expectation appears in the
2002 preprint of \cite{Drozd2003}, on page~23.

Hartl, Pirashvili and Vespa \cite{HPV2015} extend the
Mackey-functor description to algebras over set-operads and explain
the universal polynomial construction associated with the augmentation
filtration. Zimmermann \cite{Zimmermann2015} describes the category of
polynomial functors of degree at most a prime $p$ with values in
$p$-adic integer modules by a Green order and copies of the coefficient
ring. The example here uses the integral endomorphism ring of a single
quartic functor.

For $A\in\fab$, let $I_A$ be the augmentation ideal of the integral group
ring $\Z[A]$, and set
\begin{equation}\label{eq:P}
 P(A)=I_A/I_A^5.
\end{equation}

\begin{theorem}\label{thm:main}
There exists a functor $G\in\Pol_4$ such that $P$ and $G$ are
indecomposable projective objects of $\Pol_4$, both of degree exactly four,
and
\begin{equation}\label{eq:local-global}
 P_{(p)}\simeq G_{(p)}\quad\text{for every prime }p,
 \qquad P\not\simeq G.
\end{equation}
All their values are finite free abelian groups. For every $r\geq0$,
\[
 \rank_{\Z}P(\Z^r)=\rank_{\Z}G(\Z^r)=\binom{r+4}{4}-1.
\]
\end{theorem}

For an integer $k$, let
$\psi_k=P(k\,\id)$ be the natural endomorphism induced by scalar
multiplication, and put
\begin{equation}\label{eq:delta}
 \delta=\psi_4-4\psi_3+6\psi_2-4\psi_1.
\end{equation}
Then $G$ is the image of the natural idempotent
\begin{equation}\label{eq:idempotent-intro}
 \begin{pmatrix}
  1-24\delta&-115\delta\\
  5\delta&24\delta
 \end{pmatrix}:P\oplus P\longrightarrow P\oplus P.
\end{equation}
Here $1$ denotes the identity natural transformation.
The obstruction to a global isomorphism is a two-generated module
over $\End(P)$ which is locally free of rank one but is not free.

\section{The universal quartic functor}\label{sec:universal}

For a reduced functor $H$ and a direct sum
$A=A_1\oplus\cdots\oplus A_m$, let $e_S:A\to A$ retain the summands
indexed by $S\subseteq\{1,\ldots,m\}$ and kill the others.
The cross-effect projector is
\begin{equation}\label{eq:cross-effect}
 D_m(H)=
 \sum_{S\subseteq\{1,\ldots,m\}}(-1)^{m-|S|}H(e_S)
 =
 \prod_{i=1}^m
 \bigl(1-H(e_{\{1,\ldots,m\}\setminus\{i\}})\bigr).
\end{equation}
The factors in the product are commuting idempotents, so $D_m(H)$
is idempotent. Its image is the $m$th cross-effect.
The condition $H\in\Pol_d$ means that these images vanish for every
$m>d$ and every choice of the $A_i$.
A reduced functor also sends zero morphisms to zero, since they
factor through the zero object.

Natural transformations commute with the operators
\eqref{eq:cross-effect}. Thus pointwise kernels and cokernels of maps
in $\Pol_d$ again have vanishing cross-effects in degrees greater
than $d$. Their values are finitely generated, since subgroups and
quotients of finitely generated abelian groups are finitely generated.
Finite direct sums also lie in $\Pol_d$. Consequently $\Pol_d$ is
an abelian category with pointwise exact sequences.

Write $[a]\in\Z[A]$ for the element associated with $a\in A$.
Thus $[a][b]=[a+b]$ and $[0]=1$. The augmentation sends each $[a]$
to $1$. A homomorphism $f:A\to B$ induces $[a]\mapsto[f(a)]$,
preserves the augmentation ideals and their powers, and therefore
defines the functor $P$ in \eqref{eq:P}.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:values}
The functor $P$ belongs to $\Pol_4$ and has degree exactly four.
Its values are finite free, with the ranks in
Theorem~\ref{thm:main}.
\end{lemma}

\begin{proof}
For $A=\Z^r$ with basis $a_1,\ldots,a_r$, put $y_i=[a_i]-1$.
The group ring is the Laurent polynomial ring in the $[a_i]$.
Modulo $I_A^5$, the substitution $[a_i]=1+y_i$ gives an isomorphism
\begin{equation}\label{eq:truncated}
 \Z[A]/I_A^5
 \simeq
 \Z[y_1,\ldots,y_r]/(y_1,\ldots,y_r)^5.
\end{equation}
Indeed, $1+y_i$ is invertible in the ring on the right, with inverse
$1-y_i+y_i^2-y_i^3+y_i^4$, so the substitutions in both directions
are defined and inverse.
The monomials of total degree from $1$ to $4$ form an integral basis
of $P(A)$. For $r>0$, their number is
\[
 \sum_{j=1}^4\binom{r+j-1}{j}=\binom{r+4}{4}-1.
\]
For $r=0$, both the value and the stated rank are zero;
in particular, $P$ is reduced.

Choose a basis in each summand of $A_1\oplus\cdots\oplus A_m$.
In \eqref{eq:truncated}, deleting a summand sets all its variables
to zero. The projector \eqref{eq:cross-effect} therefore keeps
exactly the monomials involving a variable from every summand.
Such a monomial has degree at least $m$, so the projector is zero
for $m\geq5$. For $m=4$ and $A_i=\Z$, it keeps the nonzero monomial
$y_1y_2y_3y_4$. This proves the assertion about degree.
\end{proof}

\begin{lemma}\label{lem:universal}
For every $H\in\Pol_4$, evaluation induces an isomorphism of abelian groups
\begin{equation}\label{eq:universal}
 \Nat(P,H)\xrightarrow{\;\sim\;}H(\Z),
 \qquad \eta\longmapsto\eta_{\Z}([1]-1).
\end{equation}
In particular, $P$ is projective in $\Pol_4$.
\end{lemma}

\begin{proof}
Given $x\in H(\Z)$ and $a\in A$, let $f_a:\Z\to A$ send $1$ to $a$.
The elements $[a]-1$, for $a\neq0$, form an additive basis of $I_A$.
Define an additive map
\[
 T_{x,A}:I_A\longrightarrow H(A),
 \qquad T_{x,A}([a]-1)=H(f_a)(x).
\]
The same formula gives zero for $a=0$ because $H$ is reduced.

To show that $T_{x,A}$ kills $I_A^5$, take $a_1,\ldots,a_5\in A$.
Let $d:\Z\to\Z^5$ be the diagonal map and
$g:\Z^5\to A$ send the $i$th basis vector to $a_i$.
The expansion of a product of five augmentation generators gives
\begin{align*}
 T_{x,A}\!\left(\prod_{i=1}^5([a_i]-1)\right)
 &=
 \sum_{S\subseteq\{1,\ldots,5\}}(-1)^{5-|S|}
 H\!\left(f_{\sum_{i\in S}a_i}\right)(x)\\
 &=H(g)\left(
 \sum_{S\subseteq\{1,\ldots,5\}}(-1)^{5-|S|}H(e_S)
 \right)H(d)(x)=0.
\end{align*}
In the first equality, the constant terms cancel because the sum
of the alternating coefficients is zero. The middle operator in
the second line is $D_5(H)$, which vanishes.
These products generate $I_A^5$ additively: each factor in a product
of five elements of $I_A$ is an integral linear combination of the
$[a]-1$. Hence $T_{x,A}$ factors through $P(A)$.

For a homomorphism $h:A\to B$, the identity
$hf_a=f_{h(a)}$ proves that the resulting maps are natural in $A$.
Conversely,
\[
 [a]-1=P(f_a)([1]-1)
\]
in $P(A)$, so naturality determines any map $P\to H$ by its value
on $[1]-1$ at $\Z$. This proves both existence and uniqueness in
\eqref{eq:universal}. The isomorphism is additive and natural in $H$.
Since evaluation at $\Z$ is exact in the pointwise abelian category
$\Pol_4$, the functor $\Nat(P,-)$ is exact. Thus $P$ is projective.
\end{proof}

\begin{proposition}\label{prop:order}
The ring $E=\End(P)$ is isomorphic to the following subring of
$\Gamma=\Z^4$, with coordinatewise multiplication:
\begin{equation}\label{eq:basis}
 E=\Z b_1+\Z b_2+\Z b_3+\Z b_4,
 \quad
 \begin{aligned}
 b_1&=(1,1,1,1),& b_2&=(0,2,6,14),\\
 b_3&=(0,0,6,36),& b_4&=(0,0,0,24).
 \end{aligned}
\end{equation}
Its only idempotents are $0$ and $1$.
Evaluation identifies $P(\Z)$ with the regular $E$-module.
\end{proposition}

\begin{proof}
Put $u=[1]-1\in P(\Z)$.
The scalar operations $\psi_k$ of \eqref{eq:delta} are natural because
scalar multiplication commutes with every homomorphism in $\fab$.
For $1\leq j\leq4$, set
\[
 \beta_j=\sum_{k=0}^j(-1)^{j-k}\binom jk\psi_k,
 \qquad \psi_0=0.
\]
Since $\psi_k(u)=(1+u)^k-1$, the binomial theorem gives
\[
 (\beta_j)_{\Z}(u)
 =\sum_{k=0}^j(-1)^{j-k}\binom jk\bigl((1+u)^k-1\bigr)
 =u^j.
\]
By Lemma~\ref{lem:universal}, the four $\beta_j$ are an integral
basis of $E$, as $u,u^2,u^3,u^4$ are an integral basis of $P(\Z)$.

Over $\Q$, the element
\[
 z=\log(1+u)=u-\frac{u^2}{2}+\frac{u^3}{3}-\frac{u^4}{4}
\]
has $z^i\equiv u^i\pmod{u^{i+1}}$ for $1\leq i\leq4$.
Thus the change of basis is triangular with diagonal entries $1$,
and $z,z^2,z^3,z^4$ form a basis of $P(\Z)\otimes\Q$.
For every integer $k$, the formal identity
$\log((1+u)^k)=k\log(1+u)$ follows by differentiating:
both sides have derivative $k/(1+u)$ and constant term zero.
Reducing modulo $u^5$ shows that scalar substitution sends $z$ to $kz$.
Hence $\psi_k$ acts on $z^i$ by $k^i$ for $1\leq i\leq4$.
Every element of $E$ is a linear combination of the $\beta_j$,
and is therefore diagonal in this rational basis.
The map $E\to\End_{\Z}(P(\Z))$, $\theta\mapsto\theta_{\Z}$,
is injective by Lemma~\ref{lem:universal}.
Consequently composition identifies $E$ with its eigenvalue
lattice in $\Q^4$. The eigenvalue vector of $\beta_j$ has $i$th
coordinate
\[
 \sum_{k=0}^j(-1)^{j-k}\binom jk k^i.
\]
For $j=1,2,3,4$ these vectors are precisely those in \eqref{eq:basis}.
Their triangular matrix has determinant $1\cdot2\cdot6\cdot24=288$,
so $E\otimes\Q=\Q^4$.

For later use, if $x=(x_1,x_2,x_3,x_4)\in\Z^4$, the coefficients
of $x=\sum_{j=1}^4 t_jb_j$ are
\begin{equation}\label{eq:coefficients}
 \begin{aligned}
 t_1&=x_1,&
 t_2&=\frac{x_2-x_1}{2},\\
 t_3&=\frac{x_3-3x_2+2x_1}{6},&
 t_4&=\frac{x_4-6x_3+11x_2-6x_1}{24}.
 \end{aligned}
\end{equation}
Thus $x\in E$ if and only if
\begin{equation}\label{eq:congruences}
 \begin{aligned}
 x_2-x_1&\equiv0\pmod2,\\
 x_3-3x_2+2x_1&\equiv0\pmod6,\\
 x_4-6x_3+11x_2-6x_1&\equiv0\pmod{24}.
 \end{aligned}
\end{equation}
An idempotent in $E\subset\Q^4$ has all coordinates in $\{0,1\}$.
The first congruence forces $x_2=x_1$; the second then forces
$x_3=x_1$; the third forces $x_4=x_1$. Hence it is $0$ or $1$.

Finally, the evaluation isomorphism
$E\to P(\Z)$, $\theta\mapsto\theta_{\Z}(u)$, intertwines
left multiplication by $\alpha\in E$ with $\alpha_{\Z}$.
It is therefore an isomorphism of $E$-modules.
\end{proof}

\section{A locally free module}\label{sec:module}

We use the ring $E\subset\Gamma=\Z^4$ of
Proposition~\ref{prop:order}. All products of vectors in this
section are coordinatewise. Put
\begin{equation}\label{eq:L}
 a=(1,1,1,5),\qquad c=(0,0,0,24)=b_4,
 \qquad L=aE+cE\subset\Q^4.
\end{equation}
This is a finitely generated $E$-module. For a prime $p$, write
$E_{(p)}=E\otimes\Z_{(p)}$ and $L_{(p)}=L\otimes\Z_{(p)}$,
viewed as submodules of $\Q^4$.

\begin{proposition}\label{prop:module}
The module $L$ is projective and satisfies
\begin{equation}\label{eq:local-L}
 L_{(p)}=
 \begin{cases}
 aE_{(p)},&p=2,3,\\
 E_{(p)},&p\neq2,3.
 \end{cases}
\end{equation}
It is not isomorphic to $E$, and multiplication induces a ring
isomorphism $E\simeq\End_E(L)$.
\end{proposition}

\begin{proof}
Direct multiplication gives
\begin{equation}\label{eq:products}
 a^2=1+c,\qquad ac=5c,\qquad c^2=24c,
 \qquad a^2-5ac+c^2=1.
\end{equation}
Here $1=(1,1,1,1)$.
If $L^2$ denotes the $E$-module generated by products of elements
of $L$, the first three identities show that $L^2\subseteq E$,
and the last shows that $1\in L^2$. Hence
\begin{equation}\label{eq:L-square}
 L^2=E.
\end{equation}
Define $E$-linear maps
\begin{equation}\label{eq:split}
 \begin{aligned}
 \pi:E^2&\longrightarrow L,&\pi(r,s)&=ar+cs,\\
 \sigma:L&\longrightarrow E^2,&
 \sigma(x)&=((a-5c)x,cx).
 \end{aligned}
\end{equation}
Both components of $\sigma(x)$ lie in $E$ by \eqref{eq:L-square},
and
\[
 \pi\sigma(x)=\bigl(a(a-5c)+c^2\bigr)x=x.
\]
Thus $L$ is a direct summand of $E^2$ and is projective.

For $p=2,3$, the integer $5$ is invertible in $\Z_{(p)}$ and
$c=a(c/5)$ with $c/5\in E_{(p)}$. This gives the first line of
\eqref{eq:local-L}. Multiplication by $a$ is injective because its
four rational coordinates are nonzero, so $aE_{(p)}\simeq E_{(p)}$.
For $p\neq2,3$, we have
\[
 a=1+c/6\in E_{(p)}.
\]
It follows that $L_{(p)}\subseteq E_{(p)}$. The identity
$1=a(a-5c)+c^2$ expresses $1$ as an $E_{(p)}$-linear combination
of $a,c$, so the reverse inclusion holds as well. This proves
\eqref{eq:local-L} for every prime.

Suppose there were an $E$-module isomorphism $f:E\to L$.
Set $q=f(1)\in L$. Then $f(r)=rq$ for $r\in E$, and surjectivity
gives $L=qE$. Write $\Gamma L$ for the $\Gamma$-submodule of $\Q^4$
generated by $L$. Then
\[
 q\Gamma=\Gamma L
 =\Gamma a+\Gamma c
 =\Z\times\Z\times\Z\times(5\Z+24\Z)=\Gamma.
\]
Consequently each coordinate of $q$ is $1$ or $-1$.

We show that $L$ contains no such sign vector.
Suppose $\varepsilon=(\varepsilon_1,\ldots,\varepsilon_4)\in L$,
where each $\varepsilon_i\in\{1,-1\}$.
By \eqref{eq:L-square}, the vector
$a\varepsilon=(\varepsilon_1,\varepsilon_2,\varepsilon_3,5\varepsilon_4)$
belongs to $E$. The second congruence of \eqref{eq:congruences},
reduced modulo $3$, gives
$\varepsilon_3-\varepsilon_1\equiv0\pmod3$.
Since this difference is $-2$, $0$ or $2$, we obtain
$\varepsilon_3=\varepsilon_1$. The third congruence now reads
\[
 5\varepsilon_4+11\varepsilon_2-12\varepsilon_1
 \equiv0\pmod{24}.
\]
Its reduction modulo $3$ forces $\varepsilon_4=-\varepsilon_2$.
Substitution gives
$6(\varepsilon_2-2\varepsilon_1)\equiv0\pmod{24}$.
This requires the odd integer $\varepsilon_2-2\varepsilon_1$
to be divisible by $4$, a contradiction.
Thus $L\not\simeq E$.

To compute $\End_E(L)$, note that $E\otimes\Q=\Q^4$ and
$L\otimes\Q=\Q^4$; the latter follows from $aE\subset L$ and the
nonzero coordinates of $a$.
An $E$-linear endomorphism of $L$ therefore extends to a
$\Q^4$-linear endomorphism of its regular module, hence to
multiplication by some $q\in\Q^4$. The condition $qL\subseteq L$
and \eqref{eq:L-square} imply
\[
 qE=qL^2\subseteq L^2=E.
\]
In particular $q=q\cdot1\in E$. Conversely, multiplication by
every element of $E$ preserves $L$. These identifications respect
composition, proving the asserted ring isomorphism.
\end{proof}

\section{The two functors}\label{sec:functors}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The commutative ring $E=\End(P)$ acts naturally on every $P(A)$.
We regard this as a right action and define
\begin{equation}\label{eq:G}
 G(A)=P(A)\otimes_E L,\qquad G(h)=P(h)\otimes_E\id_L
\end{equation}
for a homomorphism $h:A\to B$.
The map $P(h)$ is $E$-linear by naturality of the $E$-action, so
\eqref{eq:G} defines a functor.

Tensoring the split maps \eqref{eq:split} with $P(A)$, naturally
in $A$, realizes $G$ as a direct summand of $P\oplus P$.
It is reduced and has degree at most four, because its cross-effect
projectors are restrictions of those for $P\oplus P$.
Its values are direct summands of finite free abelian groups,
and hence are finite free.
Since $L\otimes\Q=\Q^4=E\otimes\Q$, base change in \eqref{eq:G}
gives a natural isomorphism
\[
 G\otimes\Q
 \simeq (P\otimes\Q)\otimes_{\Q^4}\Q^4
 \simeq P\otimes\Q.
\]
The finite-sum cross-effect projectors commute with tensoring by $\Q$.
The fourth cross-effect of $P\otimes\Q$ contains the nonzero class
$y_1y_2y_3y_4$ from Lemma~\ref{lem:values}. Thus $G$ has degree
exactly four, and its values have the same ranks as those of $P$.

For each prime $p$, choose $\lambda_p=a$ if $p=2,3$ and
$\lambda_p=1$ otherwise.
Proposition~\ref{prop:module} gives an isomorphism
$E_{(p)}\to L_{(p)}$, $r\mapsto\lambda_pr$.
Using
\[
 G_{(p)}(A)\simeq P_{(p)}(A)\otimes_{E_{(p)}}L_{(p)},
\]
the maps
\[
 P_{(p)}(A)\longrightarrow G_{(p)}(A),
 \qquad x\longmapsto x\otimes\lambda_p
\]
are isomorphisms, natural in $A$.
Their inverses send $x\otimes(\lambda_pr)$ to $xr$;
the coefficient $r$ is unique because the chosen module map is
an isomorphism.

Suppose that $\eta:P\to G$ were a natural isomorphism over $\Z$.
For every integer $k$, naturality for $k:\Z\to\Z$ gives
\[
 \eta_{\Z}\,(\psi_k)_{\Z}
 =
 \bigl((\psi_k)_{\Z}\otimes\id_L\bigr)\eta_{\Z}.
\]
The operations $\psi_k$ generate $E$ additively, since the
integral basis $\beta_1,\ldots,\beta_4$ in
Proposition~\ref{prop:order} consists of their integer linear
combinations. Hence $\eta_{\Z}$ is $E$-linear.
Evaluation identifies $P(\Z)$ with $E$ and
$G(\Z)=P(\Z)\otimes_E L$ with $L$.
Thus $\eta_{\Z}$ would give $E\simeq L$, contrary to
Proposition~\ref{prop:module}. This proves
\eqref{eq:local-global}.

For the explicit formula, compute the composite of the maps in
\eqref{eq:split}, using column vectors:
\begin{equation}\label{eq:e-module}
 e=\sigma\pi
 =
 \begin{pmatrix}
 a^2-5ac&ac-5c^2\\
 ac&c^2
 \end{pmatrix}
 =
 \begin{pmatrix}
 1-24c&-115c\\
 5c&24c
 \end{pmatrix}.
\end{equation}
Its entries lie in $E$ by \eqref{eq:products}, and
$e^2=\sigma(\pi\sigma)\pi=\sigma\pi=e$.
Under Proposition~\ref{prop:order}, the vector $c=b_4$ corresponds
to $\beta_4=\delta$ from \eqref{eq:delta}.
Under the canonical identification $\End(P\oplus P)=M_2(E)$,
tensoring \eqref{eq:e-module} with $P$ gives
\eqref{eq:idempotent-intro}, with image isomorphic to $G$.

Lemma~\ref{lem:universal} proves that $P$ is projective in $\Pol_4$;
its finite direct sum $P\oplus P$ is projective, so its summand
$G$ is projective as well.
It remains to verify indecomposability.
For any split inclusion $i:G\to P\oplus P$ and retraction
$\rho:P\oplus P\to G$ associated with \eqref{eq:split}, we have
$\rho i=1$ and $i\rho=e$. The assignments
\[
 \theta\longmapsto i\theta\rho,
 \qquad \alpha\longmapsto\rho\alpha i
\]
are inverse ring isomorphisms
\[
 \End(G)\simeq e\,\End(P\oplus P)\,e=eM_2(E)e.
\]
The same assignments applied to the splitting of $L$ in $E^2$
identify this corner ring with $\End_E(L)$.
Therefore Proposition~\ref{prop:module} gives $\End(G)\simeq E$.
Proposition~\ref{prop:order} shows that $E$ has only the idempotents
$0$ and $1$. A decomposition of either $P$ or $G$ into two nonzero
summands would give a different idempotent in its endomorphism ring.
Thus both are indecomposable, completing the proof.
\end{proof}

% END ORIGINAL BODY drozd
\endgroup

\par\medskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup

\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}

\bibitem{ASS06}
I.~Assem, D.~Simson and A.~Skowro\'nski,
\emph{Elements of the Representation Theory of Associative Algebras,
Vol.~1: Techniques of Representation Theory},
London Mathematical Society Student Texts, vol.~65,
Cambridge University Press, Cambridge, 2006.
\href{https://doi.org/10.1017/CBO9780511614309}{doi:10.1017/CBO9780511614309}.

\bibitem{BR20}
P.~Belmans and T.~Raedschelders,
Derived categories of noncommutative quadrics and Hilbert squares,
\emph{Int. Math. Res. Not. IMRN} \textbf{2020} (2020), no.~19, 6042--6069.
\href{https://doi.org/10.1093/imrn/rny192}{doi:10.1093/imrn/rny192}.

\bibitem{BD10}
L.~Bodnarchuk and Y.~Drozd,
One class of wild but brick-tame matrix problems,
\emph{J. Algebra} \textbf{323} (2010), no.~10, 3004--3019.
\href{https://doi.org/10.1016/j.jalgebra.2010.02.030}{doi:10.1016/j.jalgebra.2010.02.030}.
Preprint: \href{https://arxiv.org/abs/0903.4374v2}{arXiv:0903.4374v2} (2009).

\bibitem{BPS11}
T.~Br\"ustle, J.~A.~de la Pe\~na and A.~Skowro\'nski,
Tame algebras and Tits quadratic forms,
\emph{Adv. Math.} \textbf{226} (2011), no.~1, 887--951.
\href{https://doi.org/10.1016/j.aim.2010.07.007}{doi:10.1016/j.aim.2010.07.007}.

\bibitem{CC15}
A.~T.~Carroll and C.~Chindris,
Moduli spaces of modules of Schur-tame algebras,
\emph{Algebr. Represent. Theory} \textbf{18} (2015), 961--976.
\href{https://arxiv.org/abs/1407.7775}{arXiv:1407.7775}.

\bibitem{CKW12v1}
C.~Chindris, R.~Kinser and J.~Weyman,
Module varieties and representation type of finite-dimensional algebras,
\href{https://arxiv.org/abs/1201.6422v1}{arXiv:1201.6422v1} (2012),
\S6, Definition~32 and Conjecture~33(i).

\bibitem{DIJ19}
L.~Demonet, O.~Iyama and G.~Jasso,
$\tau$-tilting finite algebras, bricks, and $g$-vectors,
\emph{Int. Math. Res. Not. IMRN} \textbf{2019} (2019), no.~3, 852--892.
\href{https://doi.org/10.1093/imrn/rnx135}{doi:10.1093/imrn/rnx135}.

\bibitem{Drozd80}
Yu.~A.~Drozd,
Tame and wild matrix problems,
in \emph{Representation Theory II} (V.~Dlab and P.~Gabriel, eds.),
Lecture Notes in Mathematics, vol.~832, Springer, Berlin--Heidelberg,
1980, 242--258.
\href{https://doi.org/10.1007/BFb0088467}{doi:10.1007/BFb0088467}.

\bibitem{GLS20}
C.~Gei\ss, B.~Leclerc and J.~Schr\"oer,
Rigid modules and Schur roots,
\emph{Math. Z.} \textbf{295} (2020), no.~3--4, 1245--1277.
\href{https://doi.org/10.1007/s00209-019-02396-5}{doi:10.1007/s00209-019-02396-5}.

\bibitem{MP25}
K.~Mousavand and C.~Paquette,
Biserial algebras and generic bricks,
\emph{Math. Z.} \textbf{310} (2025), Paper No.~64.
\href{https://doi.org/10.1007/s00209-025-03756-0}{doi:10.1007/s00209-025-03756-0}.
Preprint: \href{https://arxiv.org/abs/2209.05696v2}{arXiv:2209.05696v2}.

\bibitem{MPsurvey25}
K.~Mousavand and C.~Paquette,
On the bricks (Schur representations) of finite dimensional algebras,
\href{https://arxiv.org/abs/2508.11789v1}{arXiv:2508.11789v1} (2025).

\bibitem{Ringel13}
C.~M.~Ringel,
\emph{\href{https://www.math.uni-bielefeld.de/~ringel/opus/wild.pdf}
{Wild Algebras: Two Examples}}, preprint, 2013.

\bibitem{Wang26}
Q.~Wang,
On bricks of one-point extension algebras,
\href{https://arxiv.org/abs/2608.00395v1}{arXiv:2608.00395v1} (2026).

\end{thebibliography}

\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}

\bibitem{BGP1973}
I.~N. Bernstein, I.~M. Gelfand and V.~A. Ponomarev,
\emph{Coxeter functors and Gabriel's theorem},
Russian Math. Surveys \textbf{28} (1973), no.~2, 17--32.
\href{https://www.mathnet.ru/eng/rm4860}{Journal record}.

\bibitem{Bissinger2017}
D. Bissinger,
\emph{Representations of regular trees and wild subcategories for
generalized Kronecker quivers},
Ph.D. thesis, Christian-Albrechts-Universit\"at zu Kiel, 2017.
\href{https://macau.uni-kiel.de/servlets/MCRFileNodeServlet/dissertation_derivate_00007342/DissertationDanielB.pdf}{Dissertation}.

\bibitem{Chen2011}
B. Chen,
\emph{Regular modules with preprojective Gabriel--Roiter submodules
over \(n\)-Kronecker quivers},
J. Pure Appl. Algebra \textbf{215} (2011), no.~12, 3025--3037.
\href{https://arxiv.org/abs/1001.4954}{arXiv:1001.4954}.

\bibitem{Fahr2008}
P. Fahr,
\emph{Infinite Gabriel--Roiter measures for the 3-Kronecker quiver},
Ph.D. thesis, Universit\"at Bielefeld, May 2008.
\href{https://noah.nrw/ubbihs/download/pdf/5119767}{Dissertation}.

\bibitem{Gabriel1973}
P. Gabriel,
\emph{Indecomposable representations II},
Symposia Mathematica \textbf{XI}, Academic Press, London, 1973,
81--104.

\bibitem{Ringel2005}
C.~M. Ringel,
\emph{The Gabriel--Roiter measure},
Bull. Sci. Math. \textbf{129} (2005), no.~9, 726--748.
\href{https://doi.org/10.1016/j.bulsci.2005.04.002}{doi:10.1016/j.bulsci.2005.04.002}.

\bibitem{Ringel2006}
C.~M. Ringel,
\emph{Foundation of the representation theory of Artin algebras,
using the Gabriel--Roiter measure},
in \emph{Trends in Representation Theory of Algebras and Related Topics}
(R. Bautista and J.~A. de la Pe\~na, eds.),
Contemp. Math. \textbf{406}, Amer. Math. Soc.,
Providence, RI, 2006, 105--135.
\href{https://www.math.uni-bielefeld.de/~ringel/opus/mexico.pdf}{Author manuscript}.

\bibitem{Roiter1968}
A.~V. Roiter,
\emph{Unbounded dimensionality of indecomposable representations of
an algebra with an infinite number of indecomposable representations},
Math. USSR-Izv. \textbf{2} (1968), no.~6, 1223--1230.
\href{https://doi.org/10.1070/IM1968v002n06ABEH000727}{doi:10.1070/IM1968v002n06ABEH000727}.

\end{thebibliography}

\begin{thebibliography}{99}

\bibitem{Chen06}
B.~Chen,
\emph{The Gabriel--Roiter Measure for Representation-Finite
Hereditary Algebras},
doctoral dissertation, Universit\"at Bielefeld, 2006.
\href{https://noah.nrw/ubbihs/download/pdf/5120229}{Dissertation}.

\bibitem{Chen07}
B.~Chen,
The Gabriel--Roiter measure for representation-finite hereditary algebras,
\emph{J. Algebra} \textbf{309} (2007), 292--317.
\href{https://doi.org/10.1016/j.jalgebra.2006.08.018}{doi:10.1016/j.jalgebra.2006.08.018}.

\bibitem{Gabriel73}
P.~Gabriel,
Indecomposable representations II,
in \emph{Symposia Mathematica}, Vol.~XI,
Academic Press, London, 1973, 81--104.

\bibitem{Krasula25}
D.~Krasula,
Generalised Gabriel--Roiter measure and thin representations,
\emph{J. Algebra} \textbf{663} (2025), 468--481.
\href{https://doi.org/10.1016/j.jalgebra.2024.09.017}{doi:10.1016/j.jalgebra.2024.09.017}.

\bibitem{Ringel05}
C.~M.~Ringel,
The Gabriel--Roiter measure,
\emph{Bull. Sci. Math.} \textbf{129} (2005), 726--748.
\href{https://doi.org/10.1016/j.bulsci.2005.04.002}{doi:10.1016/j.bulsci.2005.04.002}.

\bibitem{RingelFoundation06}
C.~M.~Ringel,
Foundation of the representation theory of Artin algebras,
using the Gabriel--Roiter measure,
in \emph{Trends in Representation Theory of Algebras and Related Topics},
Contemp. Math., Vol.~406, Amer. Math. Soc.,
Providence, RI, 2006, 105--135.

\bibitem{RingelChen06}
C.~M.~Ringel,
The theorem of Bo Chen and Hall polynomials,
\emph{Nagoya Math. J.} \textbf{183} (2006), 143--160.
\href{https://doi.org/10.1017/S0027763000009284}{doi:10.1017/S0027763000009284}.

\bibitem{RingelNotes06}
C.~M.~Ringel,
\emph{Gabriel--Roiter inclusions and irreducible monomorphisms},
Selected Topics in Representation Theory, CMR8,
Bielefeld, June 14, 2006.
\href{https://www.math.uni-bielefeld.de/~sek/select/irreduc.pdf}{Lecture notes}.

\bibitem{Ringel10}
C.~M.~Ringel,
Gabriel--Roiter inclusions and Auslander--Reiten theory,
\emph{J. Algebra} \textbf{324} (2010), 3579--3590.
\href{https://doi.org/10.1016/j.jalgebra.2010.09.003}{doi:10.1016/j.jalgebra.2010.09.003}.

\bibitem{Roiter68}
A.~V.~Ro\u{\i}ter,
Unbounded dimensionality of indecomposable representations of an
algebra with an infinite number of indecomposable representations,
\emph{Math. USSR-Izv.} \textbf{2} (1968), 1223--1230.
\href{https://doi.org/10.1070/IM1968v002n06ABEH000727}{doi:10.1070/IM1968v002n06ABEH000727}.

\end{thebibliography}

\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}
\bibitem{ARS}
M.~Auslander, I.~Reiten and S.~O.~Smal{\o},
\emph{Representation Theory of Artin Algebras},
Cambridge Studies in Advanced Mathematics \textbf{36},
Cambridge University Press, Cambridge, 1995.
\bibitem{Bongartz1983}
K.~Bongartz, Algebras and quadratic forms,
\emph{J. London Math. Soc.} (2) \textbf{28} (1983), 461--469.
\href{https://doi.org/10.1112/jlms/s2-28.3.461}{doi:10.1112/jlms/s2-28.3.461}.
\bibitem{Bongartz1984}
K.~Bongartz, Critical simply connected algebras,
\emph{Manuscripta Math.} \textbf{46} (1984), 117--136.
\bibitem{Brenner2003}
S.~Brenner, On the kernel of an irreducible map,
\emph{Linear Algebra Appl.} \textbf{365} (2003), 91--97.
\href{https://doi.org/10.1016/S0024-3795(02)00396-8}{doi:10.1016/S0024-3795(02)00396-8}.
\bibitem{ChenThesis}
B.~Chen, \emph{The Gabriel--Roiter Measure for
Representation-Finite Hereditary Algebras},
doctoral dissertation, Universit\"at Bielefeld, 2006.
\href{https://d-nb.info/979949564/34}{Full text}.
\bibitem{ChenFinite}
B.~Chen, The Gabriel--Roiter measure for representation-finite
hereditary algebras,
\emph{J. Algebra} \textbf{309} (2007), 292--317.
\href{https://doi.org/10.1016/j.jalgebra.2006.08.018}{doi:10.1016/j.jalgebra.2006.08.018}.
\bibitem{ChenTame}
B.~Chen, The Auslander--Reiten sequences ending at
Gabriel--Roiter factor modules over tame hereditary algebras,
\emph{J. Algebra Appl.} \textbf{6} (2007), 951--963.
\href{https://doi.org/10.1142/S0219498807002570}{doi:10.1142/S0219498807002570}.
Author manuscript: MPIM preprint 2008-16,
\href{https://archive.mpim-bonn.mpg.de/id/eprint/2676/1/preprint_2008_16.pdf}{pp.~5--6 for the example}.
\bibitem{Gabriel1973}
P.~Gabriel, Indecomposable representations II,
in \emph{Symposia Mathematica}, Vol.~XI,
Academic Press, London, 1973, pp.~81--104.
\bibitem{Krasula2025}
D.~Krasula, Generalised Gabriel--Roiter measure and thin
representations,
\emph{J. Algebra} \textbf{663} (2025), 468--481.
\href{https://doi.org/10.1016/j.jalgebra.2024.09.017}{doi:10.1016/j.jalgebra.2024.09.017}.
\bibitem{Krause1994}
H.~Krause, The kernel of an irreducible map,
\emph{Proc. Amer. Math. Soc.} \textbf{121} (1994), 57--66.
\href{https://doi.org/10.1090/S0002-9939-1994-1181169-8}{doi:10.1090/S0002-9939-1994-1181169-8}.
\bibitem{Ringel2005}
C.~M.~Ringel, The Gabriel--Roiter measure,
\emph{Bull. Sci. Math.} \textbf{129} (2005), 726--748.
\href{https://doi.org/10.1016/j.bulsci.2005.04.002}{doi:10.1016/j.bulsci.2005.04.002}.
\bibitem{Ringel2006}
C.~M.~Ringel, Foundation of the representation theory of Artin
algebras, using the Gabriel--Roiter measure,
in \emph{Trends in Representation Theory of Algebras and Related Topics},
Contemporary Mathematics \textbf{406},
American Mathematical Society, Providence, RI, 2006, pp.~105--135.
\bibitem{Ringel2010}
C.~M.~Ringel, Gabriel--Roiter inclusions and Auslander--Reiten theory,
\emph{J. Algebra} \textbf{324} (2010), 3579--3590.
\href{https://www.math.uni-bielefeld.de/~ringel/opus/gr-ar3.pdf}{Author manuscript}.
\bibitem{Skowronski1997}
A.~Skowro\'nski, Simply connected algebras of polynomial growth,
\emph{Compositio Math.} \textbf{109} (1997), 99--133.
\href{https://doi.org/10.1023/A:1000245728528}{doi:10.1023/A:1000245728528}.
\bibitem{Szanto2025}
C.~Sz\'ant\'o, Factors of Gabriel--Roiter inclusions in tame cases,
\emph{Acta Univ. Sapientiae Math.} \textbf{17} (2025), article 16.
\href{https://doi.org/10.1007/s44426-025-00015-x}{doi:10.1007/s44426-025-00015-x}.
\bibitem{SzantoCorrection}
C.~Sz\'ant\'o, Correction: Factors of Gabriel--Roiter inclusions
in tame cases,
\emph{Acta Univ. Sapientiae Math.} \textbf{17} (2025), article 23.
\href{https://doi.org/10.1007/s44426-025-00022-y}{doi:10.1007/s44426-025-00022-y}.
\end{thebibliography}

\begin{thebibliography}{9}
\small
\setlength{\itemsep}{2pt}

\bibitem{BDFP2001}
H.-J. Baues, W. Dreckmann, V. Franjou and T. Pirashvili,
Foncteurs polynomiaux et foncteurs de Mackey non lin\'eaires,
\emph{Bull. Soc. Math. France} \textbf{129} (2001), no.~2, 237--257.
\href{https://doi.org/10.24033/bsmf.2396}{doi:10.24033/bsmf.2396}.

\bibitem{Drozd2001}
Y. A. Drozd,
Finitely generated quadratic modules,
\emph{Manuscripta Math.} \textbf{104} (2001), no.~2, 239--256.
\href{https://doi.org/10.1007/s002290170041}{doi:10.1007/s002290170041}.

\bibitem{Drozd2003}
Y. A. Drozd,
On cubic functors,
\emph{Comm. Algebra} \textbf{31} (2003), no.~3, 1147--1173.
\href{https://doi.org/10.1081/AGB-120017759}{doi:10.1081/AGB-120017759}.
Preprint (2002): \href{https://arxiv.org/abs/math/0202157}{arXiv:math/0202157}.

\bibitem{EML1954}
S. Eilenberg and S. Mac Lane,
On the groups $H(\Pi,n)$. II. Methods of computation,
\emph{Ann. of Math.} (2) \textbf{60} (1954), 49--139.

\bibitem{HPV2015}
M. Hartl, T. Pirashvili and C. Vespa,
Polynomial functors from algebras over a set-operad and nonlinear Mackey functors,
\emph{Int. Math. Res. Not. IMRN} \textbf{2015} (2015), no.~6, 1461--1554.
\href{https://doi.org/10.1093/imrn/rnt242}{doi:10.1093/imrn/rnt242}.

\bibitem{Passi1969}
I. B. S. Passi,
Polynomial functors,
\emph{Proc. Cambridge Philos. Soc.} \textbf{66} (1969), no.~3, 505--512.
\href{https://doi.org/10.1017/S0305004100045254}{doi:10.1017/S0305004100045254}.

\bibitem{Zimmermann2015}
A. Zimmermann,
The ring of polynomial functors of prime degree,
\emph{Trans. Amer. Math. Soc.} \textbf{367} (2015), no.~10, 7161--7192.
\href{https://doi.org/10.1090/S0002-9947-2014-06265-X}{doi:10.1090/S0002-9947-2014-06265-X}.

\end{thebibliography}
\end{document}